%% file: main.tex
\documentclass[12pt,a4paper]{article}
\usepackage{amsfonts}
\usepackage{curvatureflows}
\usepackage{mathtools,booktabs,caption,enumitem,tabularx,needspace,titlesec,bookmark}
\input{glyphtounicode}
\CFmeta{3}{The MPF atlas in \(\mathbb R^4\)}{30 December 2026 · v4.4}
\hypersetup{pdftitle={An atlas of maximum-principle functions for curvature flows in \unichar{"211D}\unichar{"2074}},
pdfsubject={Both H\unichar{"00B3} and K yield round points, but only H\unichar{"00B3} admits a global test},
pdfkeywords={maximum-principle functions, mean curvature, Gauss curvature, power means, 53E10, 35K55},
pdfauthor={Martin Franzen},bookmarksnumbered=true,bookmarksdepth=2,bookmarksopenlevel=1,
pdflang={en},pdfpagelayout=TwoPageRight,linktoc=all}
\colorlet{slate}{Navy!90!Ink}
\titleformat{\section}{\raggedright\color{Navy}\bfseries\fontsize{17.4}{20.4}\selectfont}{\thesection}{.68em}{}
\titleformat{\subsection}{\color{Navy}\sffamily\bfseries\fontsize{13.5}{16.4}\selectfont}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{4pt}{7pt}
\titlespacing*{\subsection}{0pt}{9pt}{4pt}
\newcommand{\jump}[2]{\hyperref[#1]{#2\enspace p.\,\pageref*{#1}}}
\newcommand{\trail}[1]{\par\addvspace{8pt}{\sml\color{Navy}\textbf{#1}\par}}
\newcommand{\back}[2]{\trail{\jump{#1}{Return to #2\enspace\textperiodcentered}}}
\newcommand{\scopebox}[2]{\begin{tcolorbox}[colback=Note,colframe=Navy,leftrule=1pt]\textbf{#1.} #2\end{tcolorbox}}

\setlist[itemize]{topsep=3pt,itemsep=2pt,leftmargin=1.5em}\setlist[enumerate]{topsep=3pt,itemsep=2pt,leftmargin=2.1em}
\newcommand{\R}{\mathbb R}

\newcommand{\one}{\mathbf 1}
\newcommand{\T}{\mathsf T}
\newcommand{\Atlas}{\mathcal A}
\newcommand{\Fmap}{F_\xi^\sigma}
\newcommand{\Fbar}{\bar F_\xi^\sigma}
\newcommand{\Ga}{\Gamma_+}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dd}{\mathrm d}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\LL}{\mathcal L}
\newcommand{\sph}{\mathbb S^3}
\newcommand{\den}{\mathsf D}
\allowdisplaybreaks[1]
\usetikzlibrary{positioning,backgrounds,patterns,decorations.pathreplacing}

\newcommand{\para}[1]{\par\addvspace{5pt}\noindent{\color{Navy}\sffamily\bfseries #1}\enspace}
\newcommand{\normaltext}{\CFnormal}
\newcommand{\compacttext}{\CFcompact}
\newcommand{\resumetext}[1]{\noindent{\sffamily\color{Navy}#1\par}\smallskip}
\renewcommand{\CFwhere}[1]{\gdef\running{#1}}
\newcommand{\placefig}[4]{\par\addvspace{7pt}\noindent\begin{minipage}{\linewidth}\centering
\CFfigurealt{#2}\includegraphics[width=\linewidth]{figures/#1.pdf}\CFfigureend
\captionof{figure}{#3}\label{#4}\end{minipage}\par}
\newcommand{\route}[2]{\par\smallskip\textbf{\color{Navy}#1.}\enspace #2\par}

\begin{document}
\body\setdisplay
\input{opening}

\clearpage\CFnormal\setlength{\parskip}{4.2pt plus .6pt minus .4pt}
\input{atlas}
\input{test}
\input{obstructions}
\input{slow}
\input{gauss}
\input{mixture}
\input{rational}
\input{small}
\input{round}
\input{paircase}
\input{expansion}
\input{comparison}
\input{contributions}
\appendix
\input{appendices}
\input{checks}
\input{details}
\input{pairproof}
\input{glossary}
\input{notation}
\input{references}
\input{programs}
\end{document}

%% file: opening.tex
\anchorpage{start}{Results at a glance}{Two cubic speeds}
\CFstrap
{\color{Navy}\fontsize{20.5}{22.7}\selectfont\bfseries\raggedright
An atlas of maximum-principle functions\\
for curvature flows in \(\mathbb R^4\)\par}
\CFsubtitle{Both \(H^3\) and \(K\) yield round points, but only \(H^3\) admits a global test}
{\sffamily\bfseries Martin Franzen\quad\mdseries Aalen University\hfill{\sml\href{mailto:martin.franzen@hs-aalen.de}{martin.franzen@hs-aalen.de}}\par}

{\fontsize{11.05}{13.6}\selectfont
\textbf{Abstract.} We test signed powers of Hölder means for global maximum-principle functions (MPFs). The cube of mean curvature admits one, whereas Gauss curvature admits none. Both flows shrink smooth closed connected strictly convex hypersurfaces in \(\R^4\) to round points. A rational correction removes the initial pinching condition for the cubic flow. For \hyperref[pr:pairs]{\(|A|^2\)}, twice the sum of Schnürer’s tests over all three pairs gives a second global test. We classify all signed powers of Gauss curvature and bound the admissible powers of mean curvature. For slow expansion, one formula covers all real orders and leads to sharp decay rates.\par}
\begin{mainresult}{Two columns of the atlas\enspace · \enspace \jump{B}{Theorem B}\quad\jump{C}{Theorem C}}
Let \(0<a\le b\le c\), \(H=a+b+c\), \(K=abc\) and let \(F\) be the inward speed. Use \hyperref[def:mpf]{Definition~\ref*{def:mpf}} on the full cone. For Gauss powers, \(\sigma=3\alpha\ne0\) and
\[
 \sgn(\alpha)K^\alpha\ \text{admits an MPF}
 \iff \alpha\in[-\tfrac12,0)\cup(\tfrac13,\tfrac12].
\]
For \(H^\sigma\) an MPF exists for \(1<\sigma\le3.5\) and is impossible for \(0<\sigma\le1\) or \(\sigma\ge3.7662\). The range \(3.5<\sigma<3.7662\) is unclassified here.
\end{mainresult}

\begin{center}
\CFfigurealt{Contraction. At degree three the Gauss row is excluded and the mean curvature row admits an MPF. Only the mean curvature row has an unclassified interval, between 3.5 and 3.7662.}%
\begin{tikzpicture}[x=2.76cm,y=1.27cm,font=\sml,text=Navy]
\def\noMPF#1#2#3{\fill[Note] (#1,#3-.126) rectangle (#2,#3+.126);
\fill[pattern=north east lines,pattern color=Navy!72] (#1,#3-.126) rectangle (#2,#3+.126);}
\foreach \y/\b/\c in {1.10/1.5/1.5,0.27/3.5/3.7662}{
\noMPF{0}{1}{\y}\noMPF{\c}{4.36}{\y}
\draw[Navy,thin] (0,\y-.126) rectangle (4.36,\y+.126);
\fill[Blue] (1,\y-.126) rectangle (\b,\y+.126);
\filldraw[fill=white,draw=Navy] (0,\y) circle(2.4pt);
\filldraw[fill=white,draw=Navy] (1,\y) circle(2.4pt);
\fill[Navy] (\b,\y) circle(2.5pt);}
\fill[Navy] (3.7662,.27) circle(2.5pt);
\node[left] at (-.07,1.1){\(K^{\sigma/3}\)};
\node[left] at (-.07,.27){\(H^\sigma\)};
\draw[Gold,line width=1.6pt] (3,.04)--(3,1.34);
\draw[Navy,line width=1.5pt] (2.95,1)--(3.05,1.20) (2.95,1.20)--(3.05,1);
\filldraw[fill=Gold,draw=Navy] (3,.27) circle(3.5pt);
\node[above] at (3,1.29){\bfseries \(3\enspace(K)\)};
\node[below] at (3,.105){\bfseries \(H^3\)};
\foreach \x in {0,1,1.5} \node[above] at (\x,1.29){\x};
\node[below left,inner sep=1.4pt] at (3.5,.075){3.5};
\node[below right,inner sep=1.4pt] at (3.7662,.075){3.7662};
\node[above left,inner xsep=0pt] at (4.36,1.29){Degree \(\sigma\)};
\fill[Blue] (-.45,-.66) rectangle (-.19,-.46);
\node[right] at (-.14,-.56){MPF exists};
\noMPF{.98}{1.24}{-.56}
\node[right] at (1.29,-.56){Excluded};
\draw[Navy] (2.33,-.66) rectangle (2.59,-.46);
\node[right] at (2.64,-.56){Unclassified};
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{Contraction at degree three.} Read each atlas column horizontally. The gold line at \(\sigma=3\) meets an exclusion for \(K\) and an existence interval for \(H^3\) (Theorems~\ref{B}--\ref{C}). The marks concern MPFs. Both flows become round. Open ends of blue segments are excluded. Degree zero is outside the domain.}\label{fig:entry}
\end{center}
\route{The geometric conclusion}{The contracting argument requires point extinction in addition to the MPF. In slow expansion, \(-1\le\sigma<0\), every real order admits an MPF. Theorem~\ref{E} gives sharp decay rates in terms of the expanding radius.}
\vfill
\trail{\jump{feature}{MPF atlas}\quad \jump{pr:neg}{Exclusion}\quad \jump{sec:gauss}{Gauss proof}\quad \jump{sec:rational}{Construction}}
\CFstatus{credits}
\clearpage
\input{feature}
\clearpage
\CFwhere{Contents\enspace / \enspace Proof routes}
\phantomsection\label{toc}
\begingroup\makeatletter\setlength{\@tempdima}{1.95em}\renewcommand{\numberline}[1]{\makebox[1.9em][l]{#1}}
\renewcommand{\l@section}[2]{\par\addvspace{2.25pt}\noindent{\color{Navy}\bfseries #1\hfill #2}\par}
\makeatother
\setlength{\parskip}{0pt}\fontsize{11.4}{13.9}\selectfont\CFcontents
\endgroup
\subhead{The five theorems and their proofs}
{\small\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}lXl@{}}
\toprule
Statement & Scope & Proof begins on\\ \midrule
\jump{A}{A} & Slow expansion and universal exclusions & \jump{pr:weak}{§3}, \jump{sl:thm}{§4}\\
\jump{B}{B} & All signed powers of Gauss curvature & \jump{pr:neg}{§3}, \jump{sl:thm}{§4}, \jump{gau:exist}{§5}\\
\jump{C}{C} & Matched bounds for dual speeds & \jump{sec:finite}{§3}, \jump{pr:upper}{Prop.~\ref*{pr:upper}}, \jump{rat:thm}{§7}\\
\jump{D}{D} & Sharp limit for a scalar profile & \jump{sec:mixture}{§6}\\
\jump{E}{E} & Round points and sharp expansion rates & \jump{sec:round}{§9}, \jump{sec:exp}{§10}\\
\bottomrule
\end{tabularx}\par}
\vfill
{\sml \textbf{MSC 2020}\enspace 53E10, 35K55\quad\textbf{Keywords}\enspace Curvature flows, maximum principle, Hölder means, pinching, roundness, polynomial certificates.\par}
\setlength{\parskip}{5pt plus .6pt minus .4pt}
\clearpage
\anchorpage{essayL}{Overview\enspace / \enspace 1 of 2}{The question and what was known}
\phantomsection\label{overview}
\CFessay\tagline{OVERVIEW \quad 1 / 2}
\heading{Two ways to shrink a sphere}
A sphere of radius \(r\) in \(\R^4\) has three principal curvatures, all equal to \(1/r\). Move each point inward at the product of those curvatures and its speed is \(1/r^3\). Use the cube of their sum and the speed is \(27/r^3\). A change of clock makes the two motions identical. At a point with curvatures \((1,1,2)\), however, the speeds are \(2\) and \(64\). Their ratio has changed from \(27\) to \(32\). Even then, both flows bring a smooth closed connected strictly convex hypersurface to a round point.

For the product \(K\), this conclusion follows from Andrews, Guan and Ni~\cite{AGN} together with Brendle, Choi and Daskalopoulos~\cite{BCD}. For the cube \(H^3\), my earlier argument~\cite[Theorem 6.5]{FP} required the largest curvature to be at most twice the smallest. Here we can dispense with that restriction. The difference between the two speeds appears when we look at \emph{how} to prove roundness.

\subhead{A test that detects loss of symmetry}
In my dissertation~\cite{Diss} I asked how much geometric information a maximum-principle function carries. Think of a nonnegative quantity \(w\) that vanishes precisely where all three curvatures agree. If it passes certain derivative tests, its largest value on the hypersurface cannot increase. In contraction, the positive degree of \(w\) makes that bound increasingly restrictive as the curvatures grow.

The earlier argument used the squared differences of the principal radii, weighted by a power of \(H\). Writing \(\lambda=(a,b,c)\), the function was
\[
  \psi=H^6\sum_{i<j}\left(\frac1{\lambda_i}-\frac1{\lambda_j}\right)^2.
\] Take curvatures \((1,3,3)\) and increase the second while decreasing the third at the same rate. Symmetry forces the first variation to vanish. Yet the gradient contribution to the evolution has the wrong sign. That single direction rules out the old function on the full cone.

\subhead{What a counterexample can decide}
A failure in this direction rules out the proposed function. For \(H^3\) a correction reverses that sign. To rule out an entire class for \(K\), we have to derive an inequality that every candidate obeys. Both arguments begin by drawing the shapes that pinching removes.
\vfill\trail{\jump{def:mpf}{The precise test}\qquad \jump{cubicfail}{The calculation at \((1,3,3)\)}}
\clearpage

\anchorpage{essayR}{Overview\enspace / \enspace 2 of 2}{What changes and why it works}
\CFessay\tagline{OVERVIEW \quad 2 / 2}
\heading{The extra direction in the triangle}
Dividing each curvature by their sum leaves two independent ratios. Draw the three resulting numbers as barycentric coordinates in a triangle. The center represents an umbilic point, where all three curvatures agree. The region where the largest curvature is at most twice the smallest fills just one tenth of the triangle. A global function must work arbitrarily close to all three edges.

\subhead{One line can exclude a whole class}
On a median, two curvatures coincide. Symmetry relates two of the three derivatives of any candidate. The remaining freedom can be encoded in one quotient. A gradient test bounds the derivative of that quotient along the median, while homogeneity and the signs of the first derivatives confine it to an interval. For \(K\), the differential inequality forces the quotient out of that interval. For powers of \(H\), an explicit comparison gives the same contradiction from degree \(3.7662\) onwards.

\subhead{Existence takes the entire triangle}
For \(H^3\), we introduce a rational correction to the curvature test. At a critical point the allowed variations usually form a plane. A nonnegative determinant rules out eigenvalues of opposite signs. A strict sign in one direction then fixes the weak sign on the whole plane. We also control the term with three distinct indices. Subdivision reduces the resulting polynomial inequalities to exact integer checks. The construction works through degree \(3.5\). For \(|A|^2\), \hyperref[pr:pairs]{a simpler formula} doubles the sum of Schnürer’s test over the three pairs. We need the whole sum for monotonicity. Just the extreme pair controls the spread.

\subhead{From a bounded quantity to a round point}
There is one more geometric step. For the contracting speeds treated here, we verify collapse to a point separately. The bound on \(w\) then forces the curvature ratios towards one, and regularity estimates give smooth convergence after rescaling. In slow expansion a difference of two means controls all orders. After normalization the first spherical harmonics that can change the differences of the radii have degree two. Their decay sets the sharp rate.
\vfill\trail{\jump{toc}{Proof routes A--E}\qquad \jump{sec:rational}{Construction}\qquad \jump{pr:round}{Point extinction}}

%% file: feature.tex
\anchorpage{feature}{Main results\enspace / \enspace The MPF atlas}{The MPF atlas in R4}
\phantomsection\label{feature}
\begingroup\CFcompact
\heading{The MPF atlas in \(\mathbb R^4\)}
\noindent\begin{minipage}[t][46pt][t]{\linewidth}For positive principal curvatures \(\lambda_1,\lambda_2,\lambda_3\), plot the inward speed
\(F=\mathrm{sgn}(\sigma)f_\xi^\sigma\) at \((\xi,\sigma)\), where \(\sigma\ne0\).
Here \(f_\xi=(\sum_i\lambda_i^\xi)^{1/\xi}\) for \(\xi\ne0\) and \(f_0\) is the geometric mean.
Use \(K=\prod_i\lambda_i\), \(e_2=\sum_{i<j}\lambda_i\lambda_j\) and \(|A|^2=\sum_i\lambda_i^2\). Each blue bar applies at one order.
\end{minipage}\par\smallskip\centering
\def\AtlasSpeeds{\foreach \x/\lab in {-2/{|A^{-1}|^{-1}},-1/{K/e_2},0/{K^{1/3}},1/H,2/{|A|}}\node[above=1pt,text=sea] at (\x,10) {$\lab$};
}
\CFfigurealt{Every order works for slow expansion. At degree three the Gauss order is excluded and integer orders one through six admit a global MPF. Hatched regions exclude an MPF. White regions remain unclassified.}%
\input{atlas-frame}
{\small\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.34}
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
\textbf{Solid bar}\enspace MPF at fixed order & \textbf{Vertical dashes}\enspace No MPF\\
\textbf{Gold dot}\enspace Endpoint included & \textbf{White field}\enspace Unclassified\\
\textbf{Open circle}\enspace Endpoint excluded & \(\triangle\)\enspace Earlier pinching result~\cite{FP}\\
\bottomrule
\end{tabular*}}\par
\medskip
\begin{minipage}{\linewidth}\small\captionsetup{hypcap=false}
\captionof{figure}{\textbf{The proved regions.} At degree three the triangles lie on different marks. At order zero the speed is \(K\) and a global MPF is impossible. At order one the speed is \(H^3\) and a global MPF exists. At \((2,2)\) the speed is \(|A|^2\). Table~\ref{tab:duals} gives the bounds. Hatching marks exclusion. The curved edge uses \eqref{eq:displaybound}. \CFprog{3}}\label{fig:cert}
\end{minipage}\par
\endgroup

%% file: atlas-frame.tex
\colorlet{navy}{Navy}\colorlet{sea}{Navy}\colorlet{gold}{Gold}
\colorlet{sky}{Pale}\colorlet{sand}{Note!72!white}
\begin{tikzpicture}[x=37.45bp,y=18.3bp,line join=round,font=\small]
\path[use as bounding box] (-4.46,-12.16) rectangle (6.92,11.06);
\def\xa{-3.35}\def\xb{6.35}
\begin{scope}
\clip (\xa,-10) rectangle (\xb,10);
\input{atlas-regions}
\foreach \x in {-3,...,6}\draw[navy!28,densely dotted,line width=.36bp] (\x,-10)--(\x,10);
\foreach \y in {-8,-6,-4,-2,2,4,6,8}\draw[navy!30,opacity=.39,densely dotted,line width=.32bp] (\xa,\y)--(\xb,\y);
\input{atlas-edges}
\draw[gold,line width=1.45bp,dashed] (0,1)--(\xb,1);
\draw[sea!55!white,dash pattern=on 4bp off 3bp,line width=1.6bp] (\xa,\xa)--(0,0) (1,1)--(\xb,\xb);
\draw[white,dash pattern=on 4bp off 3bp,line width=1bp] (\xa,\xa)--(0,0) (1,1)--(\xb,\xb);
\draw[white,line width=2.3bp] (\xa,0)--(\xb,0);
\draw[navy,line width=.38bp] (\xa,0)--(\xb,0);
\end{scope}
\draw[navy] (\xa,-10) rectangle (\xb,10);
\AtlasSpeeds
\node[above=2pt,text=sea,font=\footnotesize] at (4.4,10) {trace powers on $\xi=\sigma$};
\foreach \x in {-3,...,6} \draw[navy] (\x,-10)--++(0,-.12) node[below,inner sep=2pt] {$\x$};
\foreach \y in {-10,-8,-6,-4,-2,-1,0,1,2,4,6,8,10} \draw[navy] (\xa,\y)--++(-.055,0) node[left,inner sep=2pt,font=\footnotesize] {$\y$};
\node[rotate=90] at (-4.2,0) {signed degree $\sigma$};
\node at (1.5,-11.55) {order $\xi$ of the H\"older mean};
\node[rotate=90,sea,font=\sffamily\small] at (6.67,5.4) {contraction};
\node[rotate=90,sea,font=\sffamily\small] at (6.67,-5.4) {expansion};
\foreach \x/\y in {-1.8/7.35,4.2/-5.8} \node[navy,fill=sand,inner sep=2pt,font=\sffamily\bfseries\large] at (\x,\y) {\(\times\) No MPF};
\node[navy,fill=sand,inner sep=1pt,font=\footnotesize] at (4.7,.50) {$0<\sigma\le1$};
\input{atlas-marks}
\end{tikzpicture}\CFfigureend\par
\vspace{4pt}
{\sml\tikz[baseline=-2pt]\fill[sea] (0,0) rectangle (10pt,7pt);\enspace MPF exists\quad
\tikz[baseline=-2pt]\draw[draw=Navy,fill=sand,line width=.35pt,path picture={\begin{scope}[x=1bp,y=1bp]\foreach \offset in {-5,2,9}{\draw[color=Navy!43!sand,line width=.5bp] (\offset,0)--++(8,8);}\end{scope}}] (0,0) rectangle (10pt,7pt);\enspace No MPF\quad
\tikz[baseline=0pt]\draw[sea,dashed,line width=.9pt] (0,1.5pt)--(16pt,1.5pt);\enspace Trace powers\enspace $\xi=\sigma$}\par

%% file: atlas-regions.tex
\tikzset{noarea/.style={fill=sand,path picture={\begin{scope}[x=1bp,y=1bp]\foreach \offset in {-320,-313,...,429}{\draw[color=Navy!33!sand,line width=.46bp] (\offset,0)++(-190,-190)--++(380,380);}\end{scope}}}}
\path[noarea] (\xa,0)--(\xb,0)--(\xb,1)--(0,1)--(0,10)--(\xa,10)--cycle;
\path[noarea] (0,-10) rectangle (\xb,-1);
\input{atlas-bound}
\fill[sea] (\xa,-1) rectangle (\xb,0);

%% file: atlas-bound.tex
\path[noarea] (0,1.500000)--(0.01,1.535922)--(0.02,1.566078)--(0.03,1.594468)--(0.04,1.621874)--(0.05,1.648649)--(0.06,1.674993)--(0.07,1.701033)--(0.08,1.726856)--(0.09,1.752446)--(0.1,1.777547)--(0.11,1.802493)--(0.12,1.827315)--(0.13,1.852037)--(0.14,1.876680)--(0.15,1.901260)--(0.16,1.925791)--(0.17,1.950286)--(0.18,1.974755)--(0.19,1.999207)--(0.2,2.023649)--(0.21,2.048088)--(0.22,2.072531)--(0.23,2.096982)--(0.24,2.121447)--(0.25,2.145928)--(0.26,2.170430)--(0.27,2.194956)--(0.28,2.219509)--(0.29,2.244091)--(0.3,2.268704)--(0.31,2.293350)--(0.32,2.318032)--(0.33,2.342749)--(0.34,2.367505)--(0.35,2.392299)--(0.36,2.417133)--(0.37,2.442008)--(0.38,2.466924)--(0.39,2.491882)--(0.4,2.516883)--(0.41,2.541927)--(0.42,2.567013)--(0.43,2.592144)--(0.44,2.617318)--(0.45,2.642535)--(0.46,2.667797)--(0.47,2.693102)--(0.48,2.718452)--(0.49,2.743844)--(0.5,2.769281)--(0.51,2.794761)--(0.52,2.820284)--(0.53,2.845850)--(0.54,2.871459)--(0.55,2.896598)--(0.56,2.921498)--(0.57,2.946420)--(0.58,2.971364)--(0.59,2.996329)--(0.6,3.021316)--(0.61,3.046325)--(0.62,3.071355)--(0.63,3.096406)--(0.64,3.121478)--(0.65,3.146572)--(0.66,3.171687)--(0.67,3.196822)--(0.68,3.221979)--(0.69,3.247155)--(0.7,3.272352)--(0.71,3.297570)--(0.72,3.322807)--(0.73,3.348065)--(0.74,3.373341)--(0.75,3.398638)--(0.76,3.423954)--(0.77,3.449288)--(0.78,3.474642)--(0.79,3.500014)--(0.8,3.525405)--(0.81,3.550814)--(0.82,3.576241)--(0.83,3.601686)--(0.84,3.627149)--(0.85,3.652629)--(0.86,3.678126)--(0.87,3.703640)--(0.88,3.729171)--(0.89,3.754719)--(0.9,3.780283)--(0.91,3.805863)--(0.92,3.831459)--(0.93,3.857071)--(0.94,3.882699)--(0.95,3.908342)--(0.96,3.934000)--(0.97,3.959673)--(0.98,3.985361)--(0.99,4.011063)--(1,4.036780)--(1.01,4.062511)--(1.02,4.088256)--(1.03,4.114015)--(1.04,4.139788)--(1.05,4.165574)--(1.06,4.191373)--(1.07,4.217185)--(1.08,4.243011)--(1.09,4.268849)--(1.1,4.294699)--(1.11,4.320563)--(1.12,4.346438)--(1.13,4.372325)--(1.14,4.398225)--(1.15,4.424136)--(1.16,4.450059)--(1.17,4.475993)--(1.18,4.501938)--(1.19,4.527895)--(1.2,4.553863)--(1.21,4.579841)--(1.22,4.605830)--(1.23,4.631830)--(1.24,4.657840)--(1.25,4.683861)--(1.26,4.709891)--(1.27,4.735932)--(1.28,4.761983)--(1.29,4.788043)--(1.3,4.814113)--(1.31,4.840192)--(1.32,4.866281)--(1.33,4.892379)--(1.34,4.918486)--(1.35,4.944602)--(1.36,4.970727)--(1.37,4.996860)--(1.38,5.023003)--(1.39,5.049153)--(1.4,5.075313)--(1.41,5.101480)--(1.42,5.127656)--(1.43,5.153840)--(1.44,5.180032)--(1.45,5.206232)--(1.46,5.232439)--(1.47,5.258654)--(1.48,5.284877)--(1.49,5.311108)--(1.5,5.337345)--(1.51,5.363590)--(1.52,5.389843)--(1.53,5.416102)--(1.54,5.442368)--(1.55,5.468642)--(1.56,5.494922)--(1.57,5.521209)--(1.58,5.547503)--(1.59,5.573803)--(1.6,5.600110)--(1.61,5.626423)--(1.62,5.652743)--(1.63,5.679068)--(1.64,5.705401)--(1.65,5.731739)--(1.66,5.758083)--(1.67,5.784433)--(1.68,5.810789)--(1.69,5.837151)--(1.7,5.863519)--(1.71,5.889893)--(1.72,5.916272)--(1.73,5.942656)--(1.74,5.969047)--(1.75,5.995442)--(1.76,6.021843)--(1.77,6.048249)--(1.78,6.074661)--(1.79,6.101078)--(1.8,6.127499)--(1.81,6.153926)--(1.82,6.180358)--(1.83,6.206795)--(1.84,6.233237)--(1.85,6.259683)--(1.86,6.286135)--(1.87,6.312591)--(1.88,6.339051)--(1.89,6.365517)--(1.9,6.391986)--(1.91,6.418461)--(1.92,6.444940)--(1.93,6.471423)--(1.94,6.497910)--(1.95,6.524402)--(1.96,6.550898)--(1.97,6.577399)--(1.98,6.603903)--(1.99,6.630412)--(2,6.656925)--(2.01,6.683442)--(2.02,6.709962)--(2.03,6.736487)--(2.04,6.763016)--(2.05,6.789548)--(2.06,6.816084)--(2.07,6.842624)--(2.08,6.869168)--(2.09,6.895716)--(2.1,6.922267)--(2.11,6.948822)--(2.12,6.975380)--(2.13,7.001942)--(2.14,7.028507)--(2.15,7.055076)--(2.16,7.081648)--(2.17,7.108224)--(2.18,7.134803)--(2.19,7.161385)--(2.2,7.187971)--(2.21,7.214560)--(2.22,7.241152)--(2.23,7.267747)--(2.24,7.294346)--(2.25,7.320947)--(2.26,7.347552)--(2.27,7.374160)--(2.28,7.400771)--(2.29,7.427384)--(2.3,7.454001)--(2.31,7.480621)--(2.32,7.507244)--(2.33,7.533869)--(2.34,7.560497)--(2.35,7.587128)--(2.36,7.613762)--(2.37,7.640399)--(2.38,7.667039)--(2.39,7.693681)--(2.4,7.720326)--(2.41,7.746973)--(2.42,7.773623)--(2.43,7.800276)--(2.44,7.826932)--(2.45,7.853589)--(2.46,7.880250)--(2.47,7.906913)--(2.48,7.933578)--(2.49,7.960246)--(2.5,7.986917)--(2.51,8.013589)--(2.52,8.040265)--(2.53,8.066942)--(2.54,8.093622)--(2.55,8.120304)--(2.56,8.146989)--(2.57,8.173676)--(2.58,8.200365)--(2.59,8.227056)--(2.6,8.253750)--(2.61,8.280446)--(2.62,8.307144)--(2.63,8.333844)--(2.64,8.360546)--(2.65,8.387250)--(2.66,8.413957)--(2.67,8.440665)--(2.68,8.467376)--(2.69,8.494089)--(2.7,8.520803)--(2.71,8.547520)--(2.72,8.574239)--(2.73,8.600960)--(2.74,8.627682)--(2.75,8.654407)--(2.76,8.681133)--(2.77,8.707862)--(2.78,8.734592)--(2.79,8.761324)--(2.8,8.788058)--(2.81,8.814727)--(2.82,8.841183)--(2.83,8.867641)--(2.84,8.894100)--(2.85,8.920560)--(2.86,8.947022)--(2.87,8.973485)--(2.88,8.999949)--(2.89,9.026414)--(2.9,9.052881)--(2.91,9.079349)--(2.92,9.105818)--(2.93,9.132289)--(2.94,9.158760)--(2.95,9.185233)--(2.96,9.211707)--(2.97,9.238183)--(2.98,9.264659)--(2.99,9.291137)--(3,9.317615)--(3.01,9.344095)--(3.02,9.370577)--(3.03,9.397059)--(3.04,9.423542)--(3.05,9.450027)--(3.06,9.476512)--(3.07,9.502999)--(3.08,9.529487)--(3.09,9.555975)--(3.1,9.582465)--(3.11,9.608956)--(3.12,9.635448)--(3.13,9.661941)--(3.14,9.688435)--(3.15,9.714930)--(3.16,9.741427)--(3.17,9.767924)--(3.18,9.794422)--(3.19,9.820921)--(3.2,9.847421)--(3.21,9.873922)--(3.22,9.900424)--(3.23,9.926927)--(3.24,9.953431)--(3.25,9.979936)--(3.26,10.006442)--(3.27,10.032948)--(3.28,10.059456)--(3.29,10.085965)--(3.3,10.112474)--(3.31,10.138985)--(3.32,10.165496)--(3.33,10.192008)--(3.34,10.218521)--(3.35,10.245035)--(3.36,10.271550)--(3.37,10.298066)--(3.38,10.324582)--(3.39,10.351099)--(3.4,10.377618)--(3.41,10.404137)--(3.42,10.430656)--(3.43,10.457177)--(3.44,10.483699)--(3.45,10.510221)--(3.46,10.536744)--(3.47,10.563268)--(3.48,10.589792)--(3.49,10.616318)--(3.5,10.642844)--(3.51,10.669371)--(3.52,10.695899)--(3.53,10.722427)--(3.54,10.748957)--(3.55,10.775487)--(3.56,10.802018)--(3.57,10.828549)--(3.58,10.855081)--(3.59,10.881614)--(3.6,10.908148)--(3.61,10.934682)--(3.62,10.961217)--(3.63,10.987753)--(3.64,11.014290)--(3.65,11.040827)--(3.66,11.067365)--(3.67,11.093903)--(3.68,11.120443)--(3.69,11.146983)--(3.7,11.173523)--(3.71,11.200064)--(3.72,11.226606)--(3.73,11.253149)--(3.74,11.279692)--(3.75,11.306236)--(3.76,11.332781)--(3.77,11.359326)--(3.78,11.385872)--(3.79,11.412418)--(3.8,11.438965)--(3.81,11.465513)--(3.82,11.492061)--(3.83,11.518610)--(3.84,11.545159)--(3.85,11.571710)--(3.86,11.598260)--(3.87,11.624812)--(3.88,11.651363)--(3.89,11.677916)--(3.9,11.704469)--(3.91,11.731023)--(3.92,11.757577)--(3.93,11.784132)--(3.94,11.810687)--(3.95,11.837243)--(3.96,11.863799)--(3.97,11.890356)--(3.98,11.916914)--(3.99,11.943472)--(4,11.970031)--(4,14)--(0,14)--cycle;
\path[noarea] (0,-1.500000)--(-0.01,-1.535922)--(-0.02,-1.566078)--(-0.03,-1.594468)--(-0.04,-1.621874)--(-0.05,-1.648649)--(-0.06,-1.674993)--(-0.07,-1.701033)--(-0.08,-1.726856)--(-0.09,-1.752446)--(-0.1,-1.777547)--(-0.11,-1.802493)--(-0.12,-1.827315)--(-0.13,-1.852037)--(-0.14,-1.876680)--(-0.15,-1.901260)--(-0.16,-1.925791)--(-0.17,-1.950286)--(-0.18,-1.974755)--(-0.19,-1.999207)--(-0.2,-2.023649)--(-0.21,-2.048088)--(-0.22,-2.072531)--(-0.23,-2.096982)--(-0.24,-2.121447)--(-0.25,-2.145928)--(-0.26,-2.170430)--(-0.27,-2.194956)--(-0.28,-2.219509)--(-0.29,-2.244091)--(-0.3,-2.268704)--(-0.31,-2.293350)--(-0.32,-2.318032)--(-0.33,-2.342749)--(-0.34,-2.367505)--(-0.35,-2.392299)--(-0.36,-2.417133)--(-0.37,-2.442008)--(-0.38,-2.466924)--(-0.39,-2.491882)--(-0.4,-2.516883)--(-0.41,-2.541927)--(-0.42,-2.567013)--(-0.43,-2.592144)--(-0.44,-2.617318)--(-0.45,-2.642535)--(-0.46,-2.667797)--(-0.47,-2.693102)--(-0.48,-2.718452)--(-0.49,-2.743844)--(-0.5,-2.769281)--(-0.51,-2.794761)--(-0.52,-2.820284)--(-0.53,-2.845850)--(-0.54,-2.871459)--(-0.55,-2.896598)--(-0.56,-2.921498)--(-0.57,-2.946420)--(-0.58,-2.971364)--(-0.59,-2.996329)--(-0.6,-3.021316)--(-0.61,-3.046325)--(-0.62,-3.071355)--(-0.63,-3.096406)--(-0.64,-3.121478)--(-0.65,-3.146572)--(-0.66,-3.171687)--(-0.67,-3.196822)--(-0.68,-3.221979)--(-0.69,-3.247155)--(-0.7,-3.272352)--(-0.71,-3.297570)--(-0.72,-3.322807)--(-0.73,-3.348065)--(-0.74,-3.373341)--(-0.75,-3.398638)--(-0.76,-3.423954)--(-0.77,-3.449288)--(-0.78,-3.474642)--(-0.79,-3.500014)--(-0.8,-3.525405)--(-0.81,-3.550814)--(-0.82,-3.576241)--(-0.83,-3.601686)--(-0.84,-3.627149)--(-0.85,-3.652629)--(-0.86,-3.678126)--(-0.87,-3.703640)--(-0.88,-3.729171)--(-0.89,-3.754719)--(-0.9,-3.780283)--(-0.91,-3.805863)--(-0.92,-3.831459)--(-0.93,-3.857071)--(-0.94,-3.882699)--(-0.95,-3.908342)--(-0.96,-3.934000)--(-0.97,-3.959673)--(-0.98,-3.985361)--(-0.99,-4.011063)--(-1,-4.036780)--(-1.01,-4.062511)--(-1.02,-4.088256)--(-1.03,-4.114015)--(-1.04,-4.139788)--(-1.05,-4.165574)--(-1.06,-4.191373)--(-1.07,-4.217185)--(-1.08,-4.243011)--(-1.09,-4.268849)--(-1.1,-4.294699)--(-1.11,-4.320563)--(-1.12,-4.346438)--(-1.13,-4.372325)--(-1.14,-4.398225)--(-1.15,-4.424136)--(-1.16,-4.450059)--(-1.17,-4.475993)--(-1.18,-4.501938)--(-1.19,-4.527895)--(-1.2,-4.553863)--(-1.21,-4.579841)--(-1.22,-4.605830)--(-1.23,-4.631830)--(-1.24,-4.657840)--(-1.25,-4.683861)--(-1.26,-4.709891)--(-1.27,-4.735932)--(-1.28,-4.761983)--(-1.29,-4.788043)--(-1.3,-4.814113)--(-1.31,-4.840192)--(-1.32,-4.866281)--(-1.33,-4.892379)--(-1.34,-4.918486)--(-1.35,-4.944602)--(-1.36,-4.970727)--(-1.37,-4.996860)--(-1.38,-5.023003)--(-1.39,-5.049153)--(-1.4,-5.075313)--(-1.41,-5.101480)--(-1.42,-5.127656)--(-1.43,-5.153840)--(-1.44,-5.180032)--(-1.45,-5.206232)--(-1.46,-5.232439)--(-1.47,-5.258654)--(-1.48,-5.284877)--(-1.49,-5.311108)--(-1.5,-5.337345)--(-1.51,-5.363590)--(-1.52,-5.389843)--(-1.53,-5.416102)--(-1.54,-5.442368)--(-1.55,-5.468642)--(-1.56,-5.494922)--(-1.57,-5.521209)--(-1.58,-5.547503)--(-1.59,-5.573803)--(-1.6,-5.600110)--(-1.61,-5.626423)--(-1.62,-5.652743)--(-1.63,-5.679068)--(-1.64,-5.705401)--(-1.65,-5.731739)--(-1.66,-5.758083)--(-1.67,-5.784433)--(-1.68,-5.810789)--(-1.69,-5.837151)--(-1.7,-5.863519)--(-1.71,-5.889893)--(-1.72,-5.916272)--(-1.73,-5.942656)--(-1.74,-5.969047)--(-1.75,-5.995442)--(-1.76,-6.021843)--(-1.77,-6.048249)--(-1.78,-6.074661)--(-1.79,-6.101078)--(-1.8,-6.127499)--(-1.81,-6.153926)--(-1.82,-6.180358)--(-1.83,-6.206795)--(-1.84,-6.233237)--(-1.85,-6.259683)--(-1.86,-6.286135)--(-1.87,-6.312591)--(-1.88,-6.339051)--(-1.89,-6.365517)--(-1.9,-6.391986)--(-1.91,-6.418461)--(-1.92,-6.444940)--(-1.93,-6.471423)--(-1.94,-6.497910)--(-1.95,-6.524402)--(-1.96,-6.550898)--(-1.97,-6.577399)--(-1.98,-6.603903)--(-1.99,-6.630412)--(-2,-6.656925)--(-2.01,-6.683442)--(-2.02,-6.709962)--(-2.03,-6.736487)--(-2.04,-6.763016)--(-2.05,-6.789548)--(-2.06,-6.816084)--(-2.07,-6.842624)--(-2.08,-6.869168)--(-2.09,-6.895716)--(-2.1,-6.922267)--(-2.11,-6.948822)--(-2.12,-6.975380)--(-2.13,-7.001942)--(-2.14,-7.028507)--(-2.15,-7.055076)--(-2.16,-7.081648)--(-2.17,-7.108224)--(-2.18,-7.134803)--(-2.19,-7.161385)--(-2.2,-7.187971)--(-2.21,-7.214560)--(-2.22,-7.241152)--(-2.23,-7.267747)--(-2.24,-7.294346)--(-2.25,-7.320947)--(-2.26,-7.347552)--(-2.27,-7.374160)--(-2.28,-7.400771)--(-2.29,-7.427384)--(-2.3,-7.454001)--(-2.31,-7.480621)--(-2.32,-7.507244)--(-2.33,-7.533869)--(-2.34,-7.560497)--(-2.35,-7.587128)--(-2.36,-7.613762)--(-2.37,-7.640399)--(-2.38,-7.667039)--(-2.39,-7.693681)--(-2.4,-7.720326)--(-2.41,-7.746973)--(-2.42,-7.773623)--(-2.43,-7.800276)--(-2.44,-7.826932)--(-2.45,-7.853589)--(-2.46,-7.880250)--(-2.47,-7.906913)--(-2.48,-7.933578)--(-2.49,-7.960246)--(-2.5,-7.986917)--(-2.51,-8.013589)--(-2.52,-8.040265)--(-2.53,-8.066942)--(-2.54,-8.093622)--(-2.55,-8.120304)--(-2.56,-8.146989)--(-2.57,-8.173676)--(-2.58,-8.200365)--(-2.59,-8.227056)--(-2.6,-8.253750)--(-2.61,-8.280446)--(-2.62,-8.307144)--(-2.63,-8.333844)--(-2.64,-8.360546)--(-2.65,-8.387250)--(-2.66,-8.413957)--(-2.67,-8.440665)--(-2.68,-8.467376)--(-2.69,-8.494089)--(-2.7,-8.520803)--(-2.71,-8.547520)--(-2.72,-8.574239)--(-2.73,-8.600960)--(-2.74,-8.627682)--(-2.75,-8.654407)--(-2.76,-8.681133)--(-2.77,-8.707862)--(-2.78,-8.734592)--(-2.79,-8.761324)--(-2.8,-8.788058)--(-2.81,-8.814727)--(-2.82,-8.841183)--(-2.83,-8.867641)--(-2.84,-8.894100)--(-2.85,-8.920560)--(-2.86,-8.947022)--(-2.87,-8.973485)--(-2.88,-8.999949)--(-2.89,-9.026414)--(-2.9,-9.052881)--(-2.91,-9.079349)--(-2.92,-9.105818)--(-2.93,-9.132289)--(-2.94,-9.158760)--(-2.95,-9.185233)--(-2.96,-9.211707)--(-2.97,-9.238183)--(-2.98,-9.264659)--(-2.99,-9.291137)--(-3,-9.317615)--(-3.01,-9.344095)--(-3.02,-9.370577)--(-3.03,-9.397059)--(-3.04,-9.423542)--(-3.05,-9.450027)--(-3.06,-9.476512)--(-3.07,-9.502999)--(-3.08,-9.529487)--(-3.09,-9.555975)--(-3.1,-9.582465)--(-3.11,-9.608956)--(-3.12,-9.635448)--(-3.13,-9.661941)--(-3.14,-9.688435)--(-3.15,-9.714930)--(-3.16,-9.741427)--(-3.17,-9.767924)--(-3.18,-9.794422)--(-3.19,-9.820921)--(-3.2,-9.847421)--(-3.21,-9.873922)--(-3.22,-9.900424)--(-3.23,-9.926927)--(-3.24,-9.953431)--(-3.25,-9.979936)--(-3.26,-10.006442)--(-3.27,-10.032948)--(-3.28,-10.059456)--(-3.29,-10.085965)--(-3.3,-10.112474)--(-3.31,-10.138985)--(-3.32,-10.165496)--(-3.33,-10.192008)--(-3.34,-10.218521)--(-3.35,-10.245035)--(-3.36,-10.271550)--(-3.37,-10.298066)--(-3.38,-10.324582)--(-3.39,-10.351099)--(-3.4,-10.377618)--(-3.41,-10.404137)--(-3.42,-10.430656)--(-3.43,-10.457177)--(-3.44,-10.483699)--(-3.45,-10.510221)--(-3.46,-10.536744)--(-3.47,-10.563268)--(-3.48,-10.589792)--(-3.49,-10.616318)--(-3.5,-10.642844)--(-3.51,-10.669371)--(-3.52,-10.695899)--(-3.53,-10.722427)--(-3.54,-10.748957)--(-3.55,-10.775487)--(-3.56,-10.802018)--(-3.57,-10.828549)--(-3.58,-10.855081)--(-3.59,-10.881614)--(-3.6,-10.908148)--(-3.61,-10.934682)--(-3.62,-10.961217)--(-3.63,-10.987753)--(-3.64,-11.014290)--(-3.65,-11.040827)--(-3.66,-11.067365)--(-3.67,-11.093903)--(-3.68,-11.120443)--(-3.69,-11.146983)--(-3.7,-11.173523)--(-3.71,-11.200064)--(-3.72,-11.226606)--(-3.73,-11.253149)--(-3.74,-11.279692)--(-3.75,-11.306236)--(-3.76,-11.332781)--(-3.77,-11.359326)--(-3.78,-11.385872)--(-3.79,-11.412418)--(-3.8,-11.438965)--(-3.81,-11.465513)--(-3.82,-11.492061)--(-3.83,-11.518610)--(-3.84,-11.545159)--(-3.85,-11.571710)--(-3.86,-11.598260)--(-3.87,-11.624812)--(-3.88,-11.651363)--(-3.89,-11.677916)--(-3.9,-11.704469)--(-3.91,-11.731023)--(-3.92,-11.757577)--(-3.93,-11.784132)--(-3.94,-11.810687)--(-3.95,-11.837243)--(-3.96,-11.863799)--(-3.97,-11.890356)--(-3.98,-11.916914)--(-3.99,-11.943472)--(-4,-11.970031)--(-4,-14)--(0,-14)--cycle;

%% file: atlas-edges.tex
\draw[gold,line width=1.6bp,preaction={draw=Navy,line width=2.2bp}] (\xa,-1)--(\xb,-1);

%% file: atlas-marks.tex
\begin{scope}
\clip (\xa,-10) rectangle (\xb,10);
\tikzset{excluded/.style={draw=sea,densely dashed,line width=1.25bp},
number/.style={fill=white,text=navy,inner sep=1pt,font=\footnotesize}}
\draw[excluded] (0,1.5)--(0,10) (0,-1.5)--(0,-10);
\foreach \x/\y in {1/3.7662,-1/-3.7662,2/6.66,3/9.3,-2/-6.66,-3/-9.3}{
  \draw[excluded] (\x,\y)--(\x,{sign(\x)*10.5});
  \draw[navy,line width=1.2bp] ({\x-.07},\y)--({\x+.07},\y);}
\foreach \x/\y in {0/1.5,1/3.5,2/4.3,3/4.3,4/4.3,5/4.3,6/4.3,0/-1.5,-1/-3.5,-2/-4.3,-3/-4.3}{
\draw[sea,line width=4.4bp] (\x,{sign(\y)})--(\x,\y);
\filldraw[fill=gold,draw=navy,line width=.9bp] (\x,\y) circle[radius=2.9bp];
\ifdim\y pt>0pt\draw[navy,line width=.9bp,fill=white] (\x,1) circle[radius=2.25bp];\fi}
\foreach \x/\y in {0/3,1/3,2/2}
 \draw[navy,fill=white,line width=1.15bp] (\x,\y)++(0,5bp)--++(4.5bp,-8bp)--++(-9bp,0bp)--cycle;
\node[white,fill=sea,inner sep=.3pt,font=\sffamily\bfseries\small] at (1.95,-.50) {MPF exists for every order\qquad $-1\le\sigma<0$};
\node[sea,font=\sffamily\bfseries\large] at (4.72,8.1) {Unclassified};
\node[number,anchor=west] at (2.095,6.65) {$6.66$};
\node[number,anchor=west] at (3.095,9.3) {$9.30$};
\node[number,anchor=west] at (-1.9,-6.66) {$-6.66$};
\node[number,anchor=west] at (-2.9,-9.3) {$-9.30$};
\node[number,anchor=east,fill=sand] at (-.11,1.58) {$1.5$};
\node[number,anchor=east] at (.86,3.54) {$3.5$};
\node[number] at (3.4,4.91) {$4.3$};
\node[number,anchor=east] at (-.10,-1.65) {$-1.5$};
\node[number,anchor=west] at (-.89,-3.45) {$-3.5$};
\node[number] at (-2,-4.95) {$-4.3$};
\draw[navy,line width=.55bp] (1.07,3.7662)--(1.22,5.02);
\node[number,anchor=west] at (1.1,5.3) {$3.7662$};
\draw[navy,line width=.55bp] (-.93,-3.7662)--(.12,-4.65);
\node[number,anchor=west,fill=sand] at (.12,-4.65) {$-3.7662$};
\end{scope}

%% file: atlas.tex
\clearpage
\CFwhere{1\enspace / \enspace Coordinates and Theorem A}
\normaltext
\section{The map in four dimensions}\label{sec:intro}\label{sec:setup}
Let $0<a\le b\le c$ be the principal curvatures, $H=a+b+c$, $e_2=ab+bc+ca$, $K=abc$ and
$|A|=\sqrt{a^2+b^2+c^2}$. For order $\xi\in\R$ and signed degree $\sigma\ne0$
we take the inward normal speed
\begin{equation}\label{eq:atlas}
 \Fmap=\sgn(\sigma) f_\xi^\sigma,\qquad
 f_\xi=(a^\xi+b^\xi+c^\xi)^{1/\xi}\quad(\xi\ne0),\qquad f_0=K^{1/3}.
\end{equation}
Write $s=|\sigma|$. The signed degree is $\sigma=s$ in contraction and $\sigma=-s$
in expansion. Let $\Atlas$ consist of the points $(\xi,\sigma)$ at which $\Fmap$
admits a global MPF (Definition~\ref{def:mpf}).
For estimates in time we normalize at $\one=(1,1,1)$,
\begin{equation}\label{eq:normalized}
 M_\xi=3^{-1/\xi} f_\xi\quad(\xi\ne0),\qquad M_0=f_0,\qquad
 \Fbar=\sgn(\sigma) M_\xi^\sigma .
\end{equation}
This changes only the time scale. It leaves $\Atlas$ unchanged and makes $M_\xi$ continuous at $\xi=0$.

\begin{CFmain}{\hyperref[cf:guide:A]{The two strips next to the axis}}\label{A}\label{cf:item:1}
\CFhyp{For three positive principal curvatures $\lambda_i$, write $H=\sum_i\lambda_i$ and $M_\xi=(\sum_i\lambda_i^\xi/3)^{1/\xi}$, with the geometric mean at $\xi=0$. Let $\sigma\ne0$, $s=\lvert \sigma\rvert$, $\Fbar=\sgn(\sigma)M_\xi^\sigma$ and $\LL_F$ be time derivative minus linearized diffusion. Membership of $(\xi,\sigma)$ in $\Atlas$ means a global maximum-principle function (MPF) on the positive octant, as in \CFuse{def:mpf}{Definition~\ref*{def:mpf}}.}
\CFcon For these speeds, every point with $-1\le\sigma<0$ belongs to $\Atlas$. None with $0<\sigma\le1$ does.
For $\xi>0$ no MPF exists when $\sigma<-1$. For $\xi<0$ no contraction admits one. In the expanding strip a global MPF is
\begin{equation}\label{eq:introslow}
 w=\frac{\sum_i\lambda_i^\sigma-3M_\xi^\sigma}{\xi-\sigma},\qquad
 w\big|_{\xi=\sigma}=\sum_i\lambda_i^\sigma\log\frac{M_\sigma}{\lambda_i},
 \qquad\lambda=(a,b,c).
\end{equation}
For $F=\Fbar$ it satisfies $\LL_F w\le-s^2 M_\xi^{1-s}w$ pointwise.
For $|\xi|\le1$ we can also use
\[
  w_{\rm fix}=H^2\left(\sum_{i<j}(\lambda_i-\lambda_j)^2\right)
                      \left(\sum_i\lambda_i^{-1}\right)^5 .
\]
For a fixed \(w\) the orders it can cover are bounded, even as the degree varies.
\end{CFmain}
{\sml\color{Navy}\textbf{Proof}\enspace · \enspace \jump{pr:weak}{§3 exclusions}\quad \jump{sl:thm}{§4 construction}\quad\jump{pr:uniform}{Fixed profile}\par}

\route{Two time scales}{At \(\xi=1\), \(f_1=H\) and \(M_1=H/3\).
A sphere of radius \(r\) moves inward at speed \(27/r^3\) for \(H^3\) and
at \(1/r^3\) for \(M_1^3\). Multiplying \(F\) by a positive constant
multiplies each sign test by that constant. The same \(w\) works in either clock.}

\route{Two kinds of uniformity}{In \eqref{eq:introslow} the formula covers every order, but the resulting function depends on \(\xi\). On \([-1,1]\) the function \(w_{\rm fix}\) itself is unchanged as both parameters vary.}

\clearpage
\CFwhere{1\enspace / \enspace Theorems B and C}
\normaltext
\subsection{The Gauss line and the paired bounds}
\begin{CFmain}{\hyperref[cf:guide:B]{The Gauss line}}\label{B}\label{cf:item:2}
\CFhyp{Let $K=abc$ for principal curvatures $a,b,c>0$. Take $\alpha\ne0$, $\sigma=3\alpha$ and order $\xi=0$. A global MPF is a symmetric $C^2$ test $w$ on $(0,\infty)^3$ of homogeneity degree $\chi$ with $\chi\sigma>0$, zero at $a=b=c$ and positive elsewhere. Require $w_1<0<w_3$ for $a\le b\le c$ with $a<c$. On the whole octant require $C,E\le0$ and $G_k(v)\le0$ for $k=1,2,3$ and $v\in\R^3$ with $Dw\cdot v=0$ (reaction, mixed term and gradient forms in \CFuse{def:mpf}{Definition~\ref*{def:mpf}}).}
\CFcon The speed $F_0^\sigma=\sgn(\alpha)K^\alpha$ admits a global MPF if and only if
\[
 -\tfrac12\le\alpha<0\qquad\text{or}\qquad \tfrac13<\alpha\le\tfrac12 .
\]
\end{CFmain}
{\sml\color{Navy}\textbf{Proof}\enspace · \enspace \jump{pr:neg}{§3 necessity}\quad\jump{sl:thm}{Slow strip}\quad\jump{gau:exist}{§5 Gauss profile}\par}
\begin{CFmain}{\hyperref[cf:guide:C]{Dual speeds}}\label{C}\label{cf:item:3}
\CFhyp{For principal curvatures $\lambda_1,\lambda_2,\lambda_3>0$ and $m,s>0$, take $(\xi,\sigma)=(m,s)$ or $(-m,-s)$ and $F=\sgn(\sigma)(\sum_i\lambda_i^\xi)^{\sigma/\xi}$. Membership in $\Atlas$ means that $F$ admits a global MPF on the positive octant. The symmetric $C^2$ test $w$ has degree $\chi$ with $\chi\sigma>0$ and is positive except at equal curvatures, where it vanishes. For $\lambda_1\le\lambda_2\le\lambda_3$ with $\lambda_1<\lambda_3$ require $w_1<0<w_3$. Require $C,E\le0$ and $G_k(v)\le0$ for every $k=1,2,3$ and $v\perp Dw$ throughout the octant (\CFuse{def:mpf}{Definition~\ref*{def:mpf}}).}
\CFcon Both points belong to $\Atlas$ for $1<s\le7/2$ if $m=1$, and for $1<s\le43/10$ if
$m\in\{2,3,4,5,6\}$. For $m=1$ neither belongs to $\Atlas$ when $s\ge3.7662$.
For every $m>0$ the admissible magnitudes are bounded above.
\end{CFmain}
{\sml\color{Navy}\textbf{Proof}\enspace · \enspace \jump{sec:finite}{§3 bounds}\quad\jump{pr:upper}{3.7662}\quad \jump{rat:thm}{§7 construction}\par}
\begin{center}\fontsize{10.4}{13}\selectfont
\captionof{table}{\textbf{Bounds for dual speeds.} Each row concerns $s>1$.
The existence endpoints are included. A dash indicates no bound of this type here.}\label{tab:duals}
\renewcommand{\arraystretch}{1.11}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}cllcr@{}}
\toprule
$m$ & Contraction & Expansion & Existence through & Excluded $s$\\
\midrule
0 & $K^{s/3}$ & $-K^{-s/3}$ & $1.5$ & $>1.5$\\
$1/2$ & $(\sqrt a+\sqrt b+\sqrt c)^{2s}$ & $-(\sum_i1/\sqrt{\lambda_i})^{2s}$ & --- & $\ge 2.77$\\
1 & $H^s$ & $-(\sum_i1/\lambda_i)^s$ & $3.5$ & $\ge3.7662$\\
2 & $|A|^s$ & $-|A^{-1}|^s$ & $4.3$ & $\ge6.66$\\
3 & $f_3^s$ & $-f_{-3}^{-s}$ & $4.3$ & $\ge9.30$\\
4 & $f_4^s$ & $-f_{-4}^{-s}$ & $4.3$ & $\ge11.96$\\
5 & $f_5^s$ & $-f_{-5}^{-s}$ & $4.3$ & $\ge14.62$\\
6 & $f_6^s$ & $-f_{-6}^{-s}$ & $4.3$ & $\ge17.28$\\
\bottomrule
\end{tabular*}
\end{center}
At degree three in Figure~\ref{fig:entry}, $H^3$ and $|A|^3$ admit a global MPF, while $K$ does not. Three is the last admissible positive integer power of $H$ (see also §\ref{sec:small}).
\scopebox{Converting the Gauss row}{Here $s=3|\alpha|$. At $s=1.5$ both signs are included. At $s=1$ only expansion is included by Theorem~\ref{A}.}

\clearpage
\CFwhere{1\enspace / \enspace Theorems D and E}
\normaltext
\subsection{The limit of a single curvature coordinate}
\begin{CFmain}{\hyperref[cf:proof:4]{A sharp profile bound}}\label{D}\label{cf:item:4}
\CFhyp{For three positive principal curvatures $\lambda_i$, let $H=\sum_i\lambda_i$ and $\lvert A\rvert^2=\sum_i\lambda_i^2$. Test the whole octant, with MPF meaning a maximum-principle function in \CFuse{def:mpf}{Definition~\ref*{def:mpf}}. For $F=(\gamma |A|^2+\eta H^2)^{\sigma/2}$, $\gamma,\eta\ge0$,
$\gamma+\eta>0$ and $\sigma>0$, set $\mathcal P=H\sum_i\lambda_i^{-1}$.}
\CFcon $(F/H)^3\mathcal P(\mathcal P-9)^2$ is a global MPF exactly for
\[
 1<\sigma\le \sigma_{\rm prof}:=1+\frac{3+\sqrt{105}}{12}.
\]
Within the class $[(F/H)f(\mathcal P)]^\ell$, $\ell>0$, $f>0$ of class $C^2$ on
$(9,\infty)$, no larger exponent is possible.
\end{CFmain}
{\sml\color{Navy}\textbf{Proof}\enspace · \enspace \jump{sec:mixture}{§6 profile test}\quad\jump{app:mix}{Appendix D}\par}

\subsection{The geometric conclusions}
\begin{CFmain}{\hyperref[cf:guide:E]{Round points and sharp decay}}\label{E}\label{cf:item:5}
\CFhyp{For the three principal curvatures $\lambda_i>0$ in $\R^4$ define the normalized power mean by
\[
  M_\xi=\Bigl(\tfrac13\sum_{i=1}^3\lambda_i^\xi\Bigr)^{1/\xi}
  \quad(\xi\in\R\setminus\{0\}),\qquad M_0=(\lambda_1\lambda_2\lambda_3)^{1/3}.
\]
Thus $M_\xi(1,1,1)=1$. The contracting cases are $(\prod_i\lambda_i)^\alpha$ for $1/3<\alpha\le1/2$, $(\sum_i\lambda_i^m)^{\sigma/m}$ for $m=1$, $1<\sigma\le7/2$ or $m\in\{2,\ldots,6\}$, $1<\sigma\le43/10$, and
$(\gamma\sum_i\lambda_i^2+\eta(\sum_i\lambda_i)^2)^{\sigma/2}$ for $\gamma,\eta\ge0$, $\gamma+\eta>0$, $1<\sigma\le1+(3+\sqrt{105})/12$. In expansion use $\Fbar=-M_\xi^{-s}$ on $\Sigma_\tau$ at time $\tau$, with $0<s=-\sigma\le1$. Write $w=(\sum_i\lambda_i^\sigma-3M_\xi^\sigma)/(\xi-\sigma)$, extended by continuity at $\xi=\sigma$.}
\CFcon For these contracting speeds, every smooth closed connected strictly convex initial hypersurface
shrinks to a point and converges smoothly to a sphere after rescaling.
For the same class of initial data and $F=\Fbar$, $0<s=-\sigma\le1$, let
$R'=R^s$, $R(0)=1$. The solution stays smooth and strictly convex for all positive time, with
\[
 \max_{\Sigma_\tau}\log(\lambda_{\max}/\lambda_{\min})=O(R^{-1-5s/3}),\qquad
 \max_{\Sigma_\tau}w=O(R^{-2-7s/3})
\]
for $w$ in \eqref{eq:introslow}. Both rates are optimal over initial data for each fixed speed.
\end{CFmain}
{\sml\color{Navy}\textbf{Proof}\enspace · \enspace \jump{sec:round}{§9 point extinction}\quad\jump{sec:exp}{§10 sharp rates}\par}
The first spherical harmonics that change the differences of the radii have degree two.
They determine the first rate. The function $w$ is quadratic in that deformation and
carries a factor $R^s$, which gives $s-2(1+5s/3)=-2-7s/3$.

\scopebox{Where the hypotheses enter}{Theorem~\ref{D} optimizes only over the stated profile class. For example, \(H^3\) exceeds this bound but falls under Theorem~\ref{C}. For contraction, Proposition~\ref{pr:round} assumes finite-time extinction at a point. Section~\ref{sec:round} verifies this separately for the contracting speeds in Theorem~\ref{E}.}

\clearpage
\CFwhere{1\enspace / \enspace The two parameter spaces}
\normaltext
\subhead{How the five theorems fit together}
\phantomsection\label{cf:guide:A}
\CFresume{A}{Theorem A\enspace ·\enspace Proof strategy}
To classify a whole strip, we need a construction for every order and exclusions outside it. A single formula also lets us ask which orders one fixed test can cover.
\CFplan{Steps 1 and 2 are independent. Step 3 concerns the additional restriction of fixing the function.}{%
1 & degree and order & \CFuse{pr:weak}{Weak contraction} and \CFuse{pr:neg}{the reflected order} exclude the stated regions.\\
2 & negative degree & \CFuse{sl:thm}{Difference of means} covers the entire strip, including its lower edge.\\
3 & one fixed test & \CFuse{pr:uniform}{Construction} and \CFuse{pr:ties}{repeated curvatures} give the two fixed-test assertions.\\
}
\phantomsection\label{cf:guide:B}
\CFresume{B}{Theorem B\enspace ·\enspace Proof strategy}
At order zero both directions reduce to signed powers of the product. Translate the degree thresholds by dividing by three.
\CFplan{Read Step 1 for necessity and Steps 2 and 3 for sufficiency.}{%
1 & order zero & \CFuse{pr:weak}{Weak contraction} and \CFuse{pr:neg}{the order-zero bound} exclude all other exponents.\\
2 & $-1\le\sigma<0$ & \CFuse{sl:thm}{The slow strip} includes the geometric mean.\\
3 & $1<|\sigma|\le3/2$ & \CFuse{gau:exist}{The product profile} supplies both signs, including the endpoints.\\
}
\phantomsection\label{cf:guide:C}
\CFresume{C}{Theorem C\enspace ·\enspace Proof strategy}
In the paired problem a common rational test supplies lower bounds. A scalar differential inequality supplies upper bounds.
\CFplan{The three results refer to different ranges. No equality of the upper and lower bounds is used.}{%
1 & six orders & \CFuse{rat:thm}{The rational construction} gives both inclusions.\\
2 & order one & \CFuse{pr:upper}{The barrier} excludes the endpoint $3.7662$ and all larger magnitudes.\\
3 & any positive order & \CFuse{pr:finite}{The integral bound} proves finiteness.\\
}
\clearpage\CFwhere{1\enspace / \enspace From the map to the flow}
\CFresume{D}{Theorem D\enspace ·\enspace Proof strategy}
A single coordinate can identify two different curvature triples. For $\mathcal P=H\sum_i1/\lambda_i$ and $0<r<1$, compare
\[
  \mathcal P(r,1,1)=(r+2)(1/r+2)
  =5+2(r+1/r)=\mathcal P(r,r,1).
\]
At $r=1/2$ each value is ten. Yet the first triple has a repeated maximum and the second a repeated minimum. The reaction test on one triple and a gradient test on the other now constrain the \emph{same} profile at the \emph{same} argument. This is the source of the sharp bound in \CFuse{cf:step:mixture:130}{§6, Step 4}. Theorem~\ref{C} can go beyond it for $H^3$ because its construction retains more information.

\phantomsection\label{cf:guide:E}
\CFresume{E}{Theorem E\enspace ·\enspace Proof strategy}
A successful curvature test does not by itself identify the extinction set. For contractions we check the latter separately. For expansion we remove changes in radius and center before measuring decay.
\CFplan{Steps 1 and 2 concern contraction. Steps 3 and 4 concern expansion.}{%
1 & contracting speeds & \CFuse{ptcheck}{Point extinction} is checked for each family.\\
2 & 1 and B--D & \CFuse{pr:round}{The roundness criterion} gives smooth convergence.\\
3 & A and comparison & \CFuse{sec:exp}{Global expansion} and the \CFuse{supportcoords}{support equation} give both decay estimates.\\
4 & 3 and perturbation & \CFuse{attain}{Degree two} realizes both rates.\\
}

\subhead{Reading the two atlases together}
The coordinates on page~\pageref{feature} agree with Paper~2 \cite[Theorem~A]{CF2}. Fix the degree at four. The order decides which speed we use, while the ambient dimension decides how many curvatures enter the formula.

\begin{center}\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
\textbf{Point}&\textbf{Speed}&\textbf{Global MPF in \(\R^3\)}&\textbf{Global MPF in \(\R^4\)}\\
\midrule
$(1,4)$ & $(\sum_i\lambda_i)^4$ & Yes & No\\
$(4,4)$ & $\sum_i\lambda_i^4$ & Yes & Yes\\
\bottomrule
\end{tabular*}
\end{center}
For surfaces use the order-one threshold in \cite[Theorem~B]{CF2} and the trace powers in \cite[Remark~4.2]{CF2}. For the hypersurface column use Theorem~\ref{C}, since \(3.7662<4<4.3\). A negative entry excludes the specified test on the full cone. It carries no conclusion about roundness.

\clearpage\CFwhere{1\enspace / \enspace The two parameter spaces}
\subsection{The question behind the map}
The argument for $H^3$ in \cite[Theorem 6.5]{FP} applies under $2$-pinching.
At $(1,3,3)$, in the direction that
separates the two largest curvatures, the function $\psi=H^6\sum_{i<j}(1/\lambda_i-1/\lambda_j)^2$ of \cite{FP}
gives $G_3^{F,\psi}(0,1,-1)=24\cdot7^8/81>0$. Section~\ref{cubicfail} derives this number and constructs a replacement. For $K$ the obstruction
in Proposition~\ref{pr:neg} rules out \emph{every} global MPF. Yet both
flows contract to round points.

In my dissertation \cite[Sections 1.4.2--1.4.3, pp.~xii--xiii]{Diss}
I asked whether the existence of an MPF suffices to prove convergence
to a round point under contraction or to a sphere at infinity under expansion.
My work as a digital learning manager at Aalen University prompted me
to revisit the argument with AI assistance.
Proposition~\ref{pr:round} gives a conditional answer for contraction.
The additional input is extinction at a point. We verify it for
the contracting speeds in Theorem~\ref{E}.
\subsection{How to read the map}\label{sec:read}
Fix the order and write $\Atlas_\xi=\{\sigma:(\xi,\sigma)\in\Atlas\}$.
Following the two vertical lines through the examples above, we obtain
\[
 \Atlas_0=[-3/2,0)\cup(1,3/2],\qquad
 [-1,0)\cup(1,3.5]\ \subseteq\ \Atlas_1\
           \subseteq\ [-1,0)\cup(1,3.7662).
\]
Thus $(1,3)$ is on a proved segment, $(1,4)$ is excluded, and
$(1,3.6)$ lies in the interval between the two bounds.

\para{Two domains.}
Each point in Figure~\ref{fig:cert} specifies a speed. Verifying membership
requires a function that passes the tests on an entire second domain,
the triangle of curvature ratios in Figure~\ref{fig:triangle}.
The cone $c/a\le2$ covers only a tenth of its area.
This explains the open triangle at $(0,3)$, where only a restricted result holds.

\para{Dual points.}
Use the same sign to reflect both coordinates,
\begin{equation}\label{eq:coordinates}
 \delta=\sgn(\sigma),\qquad s=|\sigma|,\qquad
 \zeta=\delta\xi,\qquad (\xi,\sigma)=(\delta\zeta,\delta s).
\end{equation}
For example, \((1,-2)\) gives \(\zeta=-1\). For $\zeta\ge0$ write $m=\zeta$. Then $(m,s)$ and $(-m,-s)$ share
a row of bounds in Table~\ref{tab:duals} whenever $m$ is listed.
Their gradient tests agree after reciprocation. The reactions differ,
so the table gives shared bounds without identifying the two sets.

\clearpage
\CFwhere{1\enspace / \enspace Analytic and finite proofs}
\normaltext
\subsection{The role of exact computation}
The proof of \eqref{eq:introslow} in Section~\ref{sec:slow} is analytic.
The additional fixed profile in Section~\ref{sl:uniform} uses a separate integer check.
In Sections~\ref{sec:obstructions}, \ref{sec:gauss}--\ref{sec:small}
we reduce particular inequalities to finite lists of integer or rational
signs. The text gives the polynomials, changes of variables and sign
criteria. The ancillary programs implement the finite parts of these
computer-assisted proofs. In particular the Gauss check compares
two constructions of the power coefficients. None of the five theorems
uses a numerical integration or a floating-point sign decision.

Run \texttt{python3 anc/verify.py} from the source directory to reproduce
the exact checks. The accompanying \texttt{anc/README.yaml} describes the
individual verifiers and the separate experiments of
Section~\ref{sec:explore}. These computations do not constitute a formal
verification of the analytic arguments.

\subsection{From two curvatures to three}
Schn\"urer \cite{Sn1} used a computer search to find a monotone
quantity for the $|A|^2$ flow of surfaces. Section~\ref{sec:pairs} uses twice the sum of this quantity over all pairs. The obstruction for $K^\alpha$
with $\alpha>1$ in \cite{FK} addresses the corresponding surface problem.
In two variables, \cite[Definition 4.2(5) and Theorem 5.8]{Fr} treats the
derivative quotient at the boundary as part of the MPF hypotheses and
obtains the necessary expansion threshold $\sigma\ge-1$ for positive
orders. Our exclusion follows from interior inequalities. The two-variable version of \eqref{eq:introslow},
using two in place of three, gives $(a-b)^2/(2ab(a+b))$ at $(1,-1)$.
This is the first test of Schn\"urer \cite[Theorem 10.8]{Sn2}.

For hypersurfaces in $\R^4$ the critical-point decomposition appears
in \cite[Lemma 4.4]{FP}. Theorem 6.5 there concerns $H^3$ under
$2$-pinching. Lemmas 7.1 and 8.1 discuss $|A|^2$ and $K$ on restricted
cones. Section 10 of that paper describes Monte Carlo tests.
Here the open triangles of Figure~\ref{fig:cert} provide historical comparisons
only. A second restriction occurs in the axially symmetric theorem of
Li, Wang and Wu \cite{LW2}. Section~\ref{sec:small} identifies a gradient
direction that the symmetry removes.

\route{The extra gradient terms}{With two distinct principal curvatures, \(Dw\cdot v=0\) cuts the variation space down to a line. Each gradient test then has one scalar coefficient. With three curvatures the critical space off the diagonal is a plane. There are three quadratic forms on it and a separate coefficient for the component with three distinct indices. Definition~\ref{def:mpf} retains the signs at the two extreme curvatures and imposes no sign on the middle derivative.}

\clearpage
\CFwhere{1\enspace / \enspace Geometric precedents}
\compacttext
\subsection{Roundness, extinction and self-similarity}
Already in degree one there is a gap between the geometric question
and the MPF test. Huisken \cite{Hu} for $H$ and Chow \cite{Ch} for
$K^{1/3}$ prove convergence to a round point from strictly convex
initial data. Proposition~\ref{pr:weak} rules out a global MPF for both.

For $H^k$, Schulze \cite[Theorems 1.1 and 1.2]{Sz2} separates point
extinction from roundness under pinching. The result with Schn\"urer
in Appendix A for $1<k\le5$ concerns surfaces. Here Han's extinction
theory \cite{Han,AMZ} and the estimates of Andrews and McCoy \cite{AM}
supply distinct steps in dimension three. The rigidity theorem of
Gao, Li and Wang \cite[Theorem 1.6]{GLW} applies to self-similar solutions.
To use such a theorem for a general flow one would still have to obtain
a smooth self-similar limit.

For $K^\alpha$, the soliton convergence of Andrews, Guan and Ni
\cite[Theorem 6.2]{AGN} and the roundness theorem of Brendle, Choi
and Daskalopoulos \cite[Theorem 1]{BCD} put Theorem~\ref{B} in perspective.
For $\alpha=1$ the flow is round at extinction although a global MPF
is impossible. Another nearby result is the roundness theorem of Luo,
Wei, Zhang and Zhou \cite[Theorem 1.1]{LWZZ} for the $\sigma_2$ flow.
Its speed $(H^2-|A|^2)/2$ has a negative $|A|^2$ coefficient and lies
outside Theorem~\ref{D}.

\subsection{Inverse speeds}
The estimates of Li, Wang and Wei \cite[(1.4)]{LW1} and Wei
\cite[Theorem 1.2]{W} control degree-zero ratios. Wei explicitly
includes power means. At $s=1$ the trace of a tensor identity of Urbas
\cite{U1} recovers a scalar estimate for our MPF. Section~\ref{sec:exp}
compares the rates and treats $s<1$ as well.
For $s>1$, Kr\"oner and Scheuer \cite[Section 4]{KS} discuss loss of
convexity for inverse powers of $H$ on surfaces. The obstruction in
Theorem~\ref{A} concerns a pointwise inequality and requires no example
of a flow losing convexity.

\subhead{How the arguments fit together}
\begin{center}
\CFfigurealt{From the MPF tests, a median gives exclusions, a whole-domain check gives constructions. For contraction one also needs point extinction. Expansion uses the spectral gap.}%
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\sml,text=Navy,align=center,inner sep=5pt},
b/.style={fill=Result,draw=Navy,text width=3.83cm},arr/.style={-Stealth,thick,Navy}]
\node[b] (root) at (0,0){\hyperref[sec:test]{§2\enspace The global test}};
\node[b,fill=Note] (l) at (-4.65,-1.2){\hyperref[sec:obstructions]{§3\enspace A median}\\Necessary bounds};
\node[b] (m) at (0,-1.2){\hyperref[sec:slow]{§4\enspace All orders}\\Slow expansion};
\node[b] (r) at (4.65,-1.2){\hyperref[sec:gauss]{§§5--8\enspace Profiles}\\Full cone};
\node[b] (m2) at (0,-2.62){\hyperref[sec:exp]{§10\enspace Spectral gap}\\Sharp rates};
\node[b] (r2) at (4.65,-2.62){\hyperref[sec:round]{§9\enspace Point extinction}\\Round contraction};
\draw[arr](root)--(m);\draw[arr](root.west)-|(l);\draw[arr](root.east)-|(r);
\draw[arr](m)--(m2);\draw[arr](r)--(r2);
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{Proof routes.} Exclusion ends at a necessary condition. The lower two boxes use additional geometric information.}\label{fig:routes}
\end{center}

%% file: test.tex
\clearpage
\CFwhere{2\enspace / \enspace The global test}
\compacttext
\section{The sign conditions and the curvature triangle}\label{sec:test}
Let a smooth closed connected strictly convex hypersurface
$\Sigma_\tau=X(\Sigma,\tau)\subset\R^4$ move by $\partial_\tau X=-F\nu$,
where $\tau$ is time and $\nu$ the outer unit normal.
Write $\lambda=(a,b,c)$, ordered when comparing the extreme curvatures,
and $\Ga=(0,\infty)^3$.
Let $F$ be a symmetric $C^2$ function on $\Ga$, homogeneous of degree
$\sigma\ne0$, with $F_i>0$. By Euler's identity $\sigma F>0$.
\begin{CFdefinition}{Global maximum-principle function}\label{def:mpf}\label{cf:item:6}
\CFdata{Here $\lambda=(a,b,c)\in\Ga=(0,\infty)^3$ lists the principal curvatures. The symmetric $C^2$ speed $F$ has $F_i>0$ and degree $\sigma\ne0$, i.e., $F(t\lambda)=t^\sigma F(\lambda)$ for $t>0$. The test $w$ has degree $\chi$. Subscripts denote partial derivatives. $Dw$ is the gradient in curvature space and $v\in\R^3$ a direction. The reaction $C$, mixed coefficient $E$ and quadratic gradient blocks $G_k$ are given by \eqref{def:C}--\eqref{def:G}.}
A symmetric $C^2$ function $w$ on $\Ga$ is a \emph{global MPF} for $F$ if
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $w\ge0$, with equality exactly at $a=b=c$,
\item $w$ is homogeneous of degree $\chi$ with $\chi\sigma>0$,
\item $w_1<0<w_3$ whenever $a\le b\le c$ and $a<c$,
\item $C\le0$, $E\le0$ and $G_k(v)\le0$ for every $k=1,2,3$ and every
$v$ such that $Dw\cdot v=0$.
\end{enumerate}
For any symmetric $C^2$ function $f$ define
\[
 f[i,j]=\frac{f_i-f_j}{\lambda_i-\lambda_j}\quad(\lambda_i\ne\lambda_j),
 \qquad f[i,j]=f_{ii}-f_{ij}\quad(\lambda_i=\lambda_j,\ i\ne j).
\]
With $i,j,k\in\{1,2,3\}$, define
\begin{align}
 C^{F,w}&=\chi w\sum_i F_i\lambda_i^2+(1-\sigma)F\sum_i w_i\lambda_i^2,
 \label{def:C}\\
 E^{F,w}&=2\sum_{i<j}\big(w_k F[i,j]-F_k w[i,j]\big),
 \qquad \{i,j,k\}=\{1,2,3\},\label{def:E}\\
 G_k^{F,w}(v)&=w_k D^2F[v,v]-F_kD^2w[v,v]
 +2\sum_{i\ne k}(w_k F[i,k]-F_k w[i,k])v_i^2 .\label{def:G}
\end{align}
Here $f_i=\partial_i f$, $f_{ij}=\partial_i\partial_j f$ and $D^2$ acts on the three eigenvalues. For fixed $F$ we also write $C_w,E_w,G_{w,k}$, or simply $C,E,G_k$ when $w$ is clear. For distinct entries the expression in parentheses in \eqref{def:G} is
$(F_iw_k-F_kw_i)/(\lambda_i-\lambda_k)$.

\end{CFdefinition}
To see continuity of the divided differences, vary $(\lambda_i,\lambda_j)$ along $(u+t,u-t)$.
At $t=0$ the numerator vanishes by symmetry, and its derivative is
$2(f_{ii}-f_{ij})$. Integrating the derivative also gives continuity as
the remaining variables change.

At an umbilic $Dw=0$ and $D^2w\ge0$. In particular $w[i,j]\ge0$
there, by testing $\mathbf e_i-\mathbf e_j$, so (4) holds automatically. Off the
diagonal, replacing $w$ by a positive power $w^\ell$ multiplies $C,E$
and the restricted $G_k$ by $\ell w^{\ell-1}$. The extra Hessian term
is a multiple of $(Dw\cdot v)^2$. When using this observation one
must still check the regularity of the final function at umbilics.

\clearpage
\CFwhere{2\enspace / \enspace Evolution and splitting}
\normaltext
\subsection{Evolution at an arbitrary point}\label{evl}
Write $\widehat f(A)=f(\lambda(A))$, and let dots denote matrix derivatives.
In an orthonormal eigenframe, for any symmetric $Z$,
\begin{align}
 D\widehat f[Z]&=\sum_i f_i Z_{ii},\nonumber\\
 D^2\widehat f[Z,Z]&=D^2 f[(Z_{ii})_i,(Z_{ii})_i]+
                      2\sum_{i<j}f[i,j] Z_{ij}^2 .\label{eq:spectral}
\end{align}
Indeed differentiation of the simple eigenvalue equation of $A+tZ$
gives $\lambda_i'=Z_{ii}$ and $\mathbf e_i'\cdot\mathbf e_j=Z_{ij}/(\lambda_i-\lambda_j)$
for $j\ne i$. Thus $\lambda_i''=2\sum_{j\ne i}Z_{ij}^2/(\lambda_i-\lambda_j)$.
The chain rule gives \eqref{eq:spectral}. For completeness, on any compact
box inside the cone approximate $f$ in $C^2$ by symmetric polynomials,
using tensor product Bernstein polynomials on a permutation-invariant
box. The first and second derivative formulas for Bernstein polynomials
use first and second finite differences, hence converge uniformly by
uniform continuity of the derivatives. The lifts of symmetric polynomials
are polynomials in the entries of $A$. The integral formula for $f[i,j]$
bounds the error in that quotient by twice the $C^2$ error. Thus the
matrix derivatives through order two converge uniformly by the displayed
identities at simple spectra and density, proving the formulas also at
coincidences.

Let $h_\Sigma$ denote the second fundamental form. Set $h_{ij}=\langle D_i\nu,X_j\rangle$, $A_i{}^j=g^{jk}h_{ik}$,
$T_{ijk}=\nabla_k h_{ij}$ and $T_k=(T_{ijk})_{ij}$. By Codazzi, $T$
is fully symmetric. Put $v^{(k)}=(T_{iik})_i$ and
$\LL_F=\partial_\tau-\dot F^{ij}\nabla_i\nabla_j$.
\begin{CFproposition}{\hyperref[cf:proof:7]{The reaction and the four gradient terms}}\label{pr:split}\label{cf:item:7}
\CFhyp{Let $F$ be the homogeneous elliptic speed, $w$ a symmetric homogeneous test, $T$ the covariant derivative of the second fundamental form and $\LL_F$ the linearized parabolic operator above.}
\CFcon At every point along the flow,
\begin{align}
 \LL_F w&=C^{F,w}+\mathcal Q^{F,w}(T),\nonumber\\
 \mathcal Q^{F,w}(T)
 &=\sum_k\big(w_kD^2\widehat F[T_k,T_k]-F_k D^2\widehat w[T_k,T_k]\big)
 =\sum_kG_k^{F,w}(v^{(k)})+E^{F,w}T_{123}^2 .\label{eq:split}
\end{align}
Consequently $\max_{\Sigma_\tau}w$ is nonincreasing for every global MPF.
\end{CFproposition}

\clearpage
\CFwhere{2\enspace / \enspace Proof of the splitting}
\normaltext
\resumetext{We separate the contribution from powers of the shape operator from the terms involving its first derivatives. The target is \eqref{eq:split}.}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:7}
\CFproofhead{cf:item:7}{Proposition~\ref*{cf:item:7}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:test:96}
Codazzi symmetry groups the repeated indices into three blocks. A tensor component with three distinct indices leaves one additional square.
\begingroup
Differentiating $g_{ij}$, $\langle\nu,X_i\rangle=0$ and $h_{ij}$
gives
\[
 g_{ij,\tau}=-2Fh_{ij},\quad \nu_\tau=\nabla F,\quad
 h_{ij,\tau}=\nabla_i\nabla_j F-Fh_i{}^l h_{lj},\quad
 \partial_\tau A_i{}^j=\nabla_i\nabla^j F+F(A^2)_i{}^j .
\]
In the last identity, raising the index contributes the term $2F(A^2)_i{}^j$.
The Gauss equation $R(U,V)W=h(V,W)AU-h(U,W)AV$ and Codazzi give,
for fixed $i,k$ in a normal frame diagonalizing $A$ at the point,
\[
 \nabla_i\nabla_i h_{kk}-\nabla_k\nabla_k h_{ii}
 =([\nabla_i,\nabla_k]h)_{ik}
 =\lambda_i\lambda_k(\lambda_k-\lambda_i).
\]
After applying the chain rule, the terms without first derivatives
of $h$ are therefore
\[
 F\sum_i w_i\lambda_i^2+
 \sum_{i,k}w_iF_k\lambda_i\lambda_k(\lambda_k-\lambda_i)
 = C^{F,w}.
\]
The remaining terms are the first sum in \eqref{eq:split}.
Each component $T_{iik}$ for $i\ne k$ occurs on the diagonal of
$T_k$ and off the diagonal of $T_i$. Formula \eqref{eq:spectral} gives
exactly \eqref{def:G}. The three remaining off-diagonal contributions
use three distinct indices, giving \eqref{def:E}. At a spatial maximum
$0=\nabla_k w=Dw\cdot v^{(k)}$ for every $k$. The maximum principle
now applies on each compact smooth time interval.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\vfill\back{def:mpf}{the four conditions}

\clearpage
\CFwhere{2\enspace / \enspace Reciprocal coordinates}
\normaltext
\subsection{Reciprocation}\label{sec:inversion}
For a speed $F$ and a test function $w$ set
$F^*(\lambda)=-F(\lambda^{-1})$ and $w^*(\lambda)=w(\lambda^{-1})$,
where inversion is componentwise. Since $f_\xi(\lambda^{-1})=1/f_{-\xi}(\lambda)$,
we have $(\Fmap)^*=F_{-\xi}^{-\sigma}$. The same identity holds for
\eqref{eq:normalized}. We can therefore write both tests in one set of variables,
\[
 x_i=\lambda_i^\delta,\quad S(x)=\delta F(\lambda),\quad
 u(x)=w(\lambda),\quad d=\deg u=|\chi| .
\]
Thus $x$ is the curvature triple in contraction and the radii triple
in expansion. For $F=\Fbar$ we have $S=M_\zeta(x)^s$. A positive constant in the speed multiplies every sign test in (4) by that constant.
In these variables write $\mathcal U_j(x)=\sum_i x_i^j$ for the power sums.
The extremal derivative signs are identical after sorting $x$,
because inversion reverses both the ordering and the derivative sign.
The two reactions in the $x$ variables are
\begin{align}
 C_+&=d\,u\sum_i S_i x_i^2+(1-s)S\sum_i u_i x_i^2,\label{eq:plus}\\
 C_-&=-d\,u\sum_i S_i+(s+1)S\sum_i u_i.\label{eq:minus}
\end{align}
Indeed $F_i=x_i^2 S_i$ and $w_i=-x_i^2u_i$ for expansion.
\begin{CFlemma}{\hyperref[cf:proof:8]{Gradient tests under reciprocation}}\label{lem:inv}\label{cf:item:8}
\CFhyp{For an expanding flow write $x_i=1/\lambda_i$, $S=-F$, $u=w$ in radius variables. The tensor $T$ is fully symmetric.}
\CFcon In expansion, with $\widetilde T_{ijk}=x_ix_jx_k T_{ijk}$,
\[
 \mathcal Q^{F,w}(T)=\mathcal Q^{S,u}(\widetilde T),\quad
 G_k^{F,w}(v)=x_k^2 G_k^{S,u}((x_i^2v_i)_i),\quad
 E^{F,w}=(x_1x_2x_3)^2 E^{S,u}.
\]
The critical planes correspond under $v_i\mapsto x_i^2v_i$.
\end{CFlemma}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:8}
\CFproofhead{cf:item:8}{Lemma~\ref*{cf:item:8}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:test:163}
When passing to the radii, the second derivative of the reciprocal contributes to the transformed quadratic form. We keep that term until the restriction to the critical plane.
\begingroup
For $B=A^{-1}$ the derivatives of $(A+tZ)^{-1}$ are $-BZB$ and
$2BZBZB$ at zero. Inserting these in \eqref{eq:split}, the Hessian
terms give the desired transformed sum since $\widetilde T_k=x_kBT_kB$.
The remaining terms are
$2\sum_{ijk}(u_k S_i-S_k u_i)x_k^2x_i^2x_j T_{ijk}^2$.
They cancel in pairs under $i\leftrightarrow k$. Isolating $T_{123}$ and
each group of $T_{iik}$ gives the block identities. The first derivative
formulas prove the last assertion.
\unskip\nobreak\hfill\(\square\)\par\endgroup
Thus a single proof of the gradient inequalities can serve two speeds.
The two reactions must be checked separately.

\clearpage
\CFwhere{2\enspace / \enspace The curvature triangle}
\compacttext
\subsection{The triangle of curvature ratios}\label{shapes}
Homogeneity allows us to set $H=1$. The triple $\lambda/H$ gives
barycentric coordinates in an open triangle. Each point occurs on
a genuine hypersurface. At the north pole of
$\sum_{i=1}^3 \lambda_i X_i^2+X_4^2=1$ the upper graph has Hessian
$-\diag(\lambda_i)$ and horizontal tangent space.

In the chamber $a\le b\le c$ the vertices of the closed triangle
are $O=\one/3$, $U_0=(0,1,1)/2$ and $V_0=(0,0,1)$.
A ratio bound $c/a\le r$, $r>1$, cuts the two rays from $O$ at
$(1,r,r)/(1+2r)$ and $(1,1,r)/(2+r)$.
The fractions of the two lengths are $2(r-1)/(2r+1)$ and
$(r-1)/(r+2)$. Consequently the area fraction in the full triangle is
\[
  \frac{2(r-1)^2}{(2r+1)(r+2)}.
\]
It equals $1/10$ at $r=2$ and $8/35$ at $r=3$.
These are Euclidean areas of parameter sets in this normalization.

There are two independent ratios. A natural scalar coordinate is
\begin{equation}\label{eq:P}
 \mathcal P=H\sum_i\lambda_i^{-1},\qquad
 \mathcal P-9=\sum_{i<j}\frac{(\lambda_i-\lambda_j)^2}{\lambda_i\lambda_j}.
\end{equation}
The identity follows by expanding the product. It shows $\mathcal P\ge9$,
with equality only at $O$. On $(1,1,t)$ it gives $\mathcal P=5+2(t+t^{-1})$.
Thus the two branches $t<1$ and $t>1$ take the same values.
This degeneracy is responsible for the upper bound in Theorem~\ref{D}.
On $(1-t,1-t,1+2t)$, $0\le t<1$, the normalized data are
$|A|^2/H^2=(1+2t^2)/3$ and $27K/H^3=(1-t)^2(1+2t)$.

\placefig{triangle}{The ordered chamber occupies one sixth of the curvature triangle. Pinching by two covers one tenth of the full triangle. Two distinct shapes have the same scalar coordinate.}{\textbf{Two independent curvature ratios.}\enspace Each hexagon bounds $c/a$ after sorting. The highlighted chamber
contains one representative of each unordered triple. The points
$U=(5,5,1)/11$ and $V=(1,1,5)/7$ have $\mathcal P=77/5$.
The two ratios respond differently on the median shown at right. \CFprog{19}}{fig:triangle}

%% file: obstructions.tex
\clearpage
\CFwhere{3\enspace / \enspace Exclusion by the reaction}
\normaltext
\section{Obstructions to the existence of an MPF}\label{sec:obstructions}
The hatched regions and vertical dashes in Figure~\ref{fig:cert} mark exclusions.
The reaction rules out the strip $0<\sigma\le1$. Beyond $|\sigma|=1$,
one critical direction at two equal curvatures gives further bounds.

\begin{CFproposition}{\hyperref[cf:proof:9]{The reaction excludes low positive degrees}}\label{pr:weak}\label{cf:item:9}
\CFhyp{Use the full positive curvature octant and the conditions in \CFuse{def:mpf}{the MPF definition}.}
\CFcon For $0<\sigma\le1$ no global MPF exists for any elliptic positive
homogeneous speed of degree $\sigma$. In fact, conditions (1), (2)
and the reaction inequality alone are incompatible, in any dimension
$n\ge2$.
\end{CFproposition}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:9}
\CFproofhead{cf:item:9}{Proposition~\ref*{cf:item:9}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:obstructions:15}
Positivity off the diagonal fixes the sign needed when we use Euler's identity in the reaction term.
\begingroup
The reaction formula \eqref{def:C} is unchanged with $n$ summands.
If $\sigma=1$ the first term is positive off the diagonal and the
second is zero. For $0<\sigma<1$, $C\le0$ would force
$\sum_i w_i\lambda_i^2<0$ off the diagonal. Fix positive radii
$\rho_i$ which are not all equal and consider the parallel hypersurfaces
obtained by adding $v\ge0$ to each radius. Along the resulting curve
\[
 \lambda_i(v)=(\rho_i+v)^{-1},\qquad
 \frac{\dd}{\dd v}w(\lambda(v))=-\sum_i w_i\lambda_i(v)^2>0 .
\]
But $v\lambda(v)\to\one$ and $\chi>0$, so
$w(\lambda(v))=v^{-\chi}w(v\lambda(v))\to0$. This contradicts
strict increase from a positive value.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\route{The borderline degree}{At \(\sigma=1\) the second term of \(C\) in \eqref{def:C} vanishes. Away from the diagonal the remaining term is positive since \(\chi>0\), \(w>0\) and \(F_i>0\). This already excludes the mean curvature speed although Huisken's theorem~\cite{Hu} gives smooth round convergence.}

\vfill\back{A}{Theorem A}

\clearpage
\CFwhere{3\enspace / \enspace The median inequality}
\compacttext
\subsection{A differential inequality with no boundary data}
With $\sigma=\delta s$ and $\zeta=\delta\xi$ we have $S=M_\zeta(x)^s$
in both directions by Section~\ref{sec:inversion}. On the median
$x=(r,r,1)$, $0<r<1$, put
\[
 \ell=\log r,\quad t=r^\zeta,\quad q=-2ru_1/u_3,\quad v=(r,r,q).
\]
The two extremal derivatives are nonzero and $d\,u=u_3(1-q)$, so
$0<q<1$. Also $Du\cdot v=0$. Since
$v=qx+(1-q)r(1,1,0)$ and $D^2u[x,v]=(d-1)Du\cdot v=0$,
differentiation of $Du(x)\cdot v=0$ gives
\[
 D^2u[v,v]/u_3=-(1-q)r(2u_1/u_3+q_r)=(1-q)(q-q_\ell).
\]
Writing $Y=\mathcal U_\zeta(x)=\sum_i x_i^\zeta$ gives $S_i=sSx_i^{\zeta-1}/Y$ and
\[
 S_{ij}=\frac{sS}{Y}\left((\zeta-1)x_i^{\zeta-2}\delta_{ij}
                  +\frac{s-\zeta}{Y}x_i^{\zeta-1}x_j^{\zeta-1}\right).
\]
These identities include $\zeta=0$. In particular
\begin{align*}
 \frac{D^2S[v,v]}{S_3}
 &=(\zeta-1)(2t+q^2)+(s-\zeta)\frac{(2t+q)^2}{1+2t},\\
 2\sum_{i=1}^2\left(\frac{S_i}{S_3}-\frac{u_i}{u_3}\right)
                 \frac{r^2}{r-1}&=-\frac{2r}{1-r}(2t+q).
\end{align*}
Dividing $G_3^{S,u}(v)\le0$ by $S_3u_3>0$ therefore yields
\begin{equation}\label{eq:ode}
 (1-q)q_\ell\le q-\zeta q^2-2t(\zeta-1)
   -(s-\zeta)\frac{(2t+q)^2}{1+2t}+\frac{2r(2t+q)}{1-r}.
\end{equation}

\begin{CFproposition}{\hyperref[cf:proof:10]{The nonpositive reflected orders}}\label{pr:neg}\label{cf:item:10}
\CFhyp{Write $\zeta=\sgn(\sigma)\xi$ for the reflected order and $s=\lvert \sigma\rvert$ for the degree magnitude in \eqref{eq:atlas}.}
\CFcon For $\zeta<0$ a global MPF requires $s\le1$. For $\zeta=0$ it requires
$s\le3/2$.
\end{CFproposition}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:10}
\CFproofhead{cf:item:10}{Proposition~\ref*{cf:item:10}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:obstructions:74}
Apply the necessary differential inequality before passing to the two limiting orders.
\begingroup
For $\zeta<0$, $t\to\infty$ as $\ell\to-\infty$. The right side divided by $t$
tends uniformly on $0\le q\le1$ to $2(1-s)$.
For $\zeta=0$ the right side itself tends uniformly to
$(2+q)(1-s(2+q)/3)$. In each excluded range the right side is at most
$-\epsilon$ on a left half-line. Then $q_\ell\le-\epsilon$, contradicting
boundedness after integration towards $-\infty$.
\unskip\nobreak\hfill\(\square\)\par\endgroup
Together with Proposition~\ref{pr:weak} this proves the parameter exclusions in
Theorems~\ref{A} and \ref{B}. On the Gauss line $\xi=0$ the same upper
bound $s\le3/2$ applies in both directions. The reaction excludes the
part $0<\sigma\le1$ on the contracting side.

\clearpage
\CFwhere{3\enspace / \enspace Finite bounds for positive orders}
\normaltext
\subsection{A finite obstruction at every positive reflected order}\label{sec:finite}

For $\zeta>0$ write $m=\zeta$. A single argument bounds the degree
$s$ at the paired points $(m,s)$ and $(-m,-s)$ of the atlas.

\begin{CFproposition}{\hyperref[cf:proof:11]{A finite upper bound at every positive order}}\label{pr:finite}\label{cf:item:11}
\CFhyp{Take the signed mean speeds \eqref{eq:atlas} with reflected order $m$ and degree magnitude $s$. Let $m>0$.}
\CFcon If a global MPF exists in either direction of the flow
with effective parameters $m,s$, then for every $0<b<1$,
\begin{equation}\label{sl:finitebound}
 s<m+\frac{b^{1-m}}{2(1-b)^2}
       \left(\int_0^b\frac{\dd r}{(1-r)^2(1+2r^m)}\right)^{-1}
   \le m+\frac{1+1/(2b^m)}{1-b}.
\end{equation}
The additional comparison \eqref{eq:elementary} holds as well.
\end{CFproposition}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:11}
\CFproofhead{cf:item:11}{Proposition~\ref*{cf:item:11}}
Positive order removes the simple tail obstruction. Finite-interval integration still gives a ceiling on admissible magnitudes.
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:obstructions:105}
\CFstep{1}{Scalar restriction}
A repeated curvature reduces the number of free first derivatives. This leaves a scalar comparison on the median.
\begingroup
In \eqref{eq:ode} put $J=(1+r)/(1-r)$. The right side of the
inequality for $(1-q)q_\ell$ can be written as
\[
 (2t+q)J-\frac{2mt(1-q)^2}{1+2t}
          -\frac{s(2t+q)^2}{1+2t},
\]
since $(2t+q^2)(1+2t)-(2t+q)^2=2t(1-q)^2$.
Put $z=(1-q)/(2t+q)$, $Z=1/(2t)$ and $\Phi(v)=v-\log(1+v)$.
Then $0<z<Z$. Substitution of
\[
 q=\frac{1-2tz}{1+z},\qquad
 q_\ell=-\frac{1+2t}{(1+z)^2}z_\ell-\frac{2mtz}{1+z}
\]
cancels the explicit terms containing $m$ and yields
\[
 (1+2t)\partial_\ell\Phi(z)\ge s-(1+z)J.
\]
\emph{A pointwise comparison.}
Before integrating, we record a second consequence of this inequality.
If at some $\ell_0$ one had $s\ge(1+Z(\ell_0))J(\ell_0)$, then
$\varepsilon=s-(1+z(\ell_0))J(\ell_0)>0$. Towards smaller $\ell$, both
$z$ and $J$ decrease as long as this difference remains positive.
Thus it stays at least $\varepsilon$ on the whole left half-line.
There $\partial_\ell\Phi(z)\ge\varepsilon/(1+2t(\ell_0))$, contradicting
$\Phi\ge0$. Since the comparison function diverges at both ends of
$(0,1)$, the minimum is attained and we get the strict bound
\begin{equation}\label{eq:elementary}
 s<\overline s(m):=\min_{0<r<1}
 \frac{1+r}{1-r}\left(1+\frac1{2r^m}\right).
\end{equation}
The derivative vanishes precisely when
$2r(1+2r^m)=m(1-r^2)$. The two sides are strictly increasing and
strictly decreasing, respectively. In particular
$\overline s(1)=(5+2\sqrt6)/2$ and $\overline s(2)=9$.

\clearpage
\CFwhere{3\enspace / \enspace From an integral to a finite sum}
\normaltext
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:obstructions:144}
\CFstep{2}{Integrate}
Integrating the comparison while the profile stays positive gives the finite upper bound. The rational examples are checked by \CFprog{3}.
Recall \(t=r^m\), \(J=(1+r)/(1-r)\), \(Z=1/(2t)\) and \(0<z=(1-q)/(2t+q)<Z\). The previous inequality controls \(\Phi(z)\) with \(\Phi(v)=v-\log(1+v)\). We add a logarithm so the derivative produces the constant \(m\).

Set $L=\log(1+Z)+\Phi(z)$. Since $\Phi$ increases on $(0,\infty)$,
$0<L<Z$. Moreover $\Phi'(v)=v/(1+v)\le1/(1+2t)$ on $[z,Z]$, so
\[
 Z-L=\Phi(Z)-\Phi(z)\le\frac{Z-z}{1+2t},\qquad
 L\ge\frac{1+z}{1+2t}.
\]
Using $\partial_\ell\log(1+Z)=-m/(1+2t)$ gives
$L_\ell+JL\ge(s-m)/(1+2t)$. The integrating factor
$\mu=r/(1-r)^2$ satisfies $\mu_\ell=J\mu$.
Integrating on $a\le r\le b$ and discarding the positive term
$\mu(a)L(a)$ gives
\[
 (s-m)\int_a^b\frac{\dd r}{(1-r)^2(1+2r^m)}
 \le \mu(b)L(b)<\mu(b)Z(b).
\]
The middle quantity is independent of $a$, so strictness survives as
$a\downarrow0$, without prescribing any boundary expansion of the MPF.
Finally the integral from zero is at least $b/((1-b)(1+2b^m))$.
\unskip\nobreak\hfill\(\square\)\par\endgroup

Taking $b=m/(1+m)$ in the last bound of \eqref{sl:finitebound}
gives $s<B(m)$, where
\[
 B(m)=1+2m+\frac{1+m}{2}\left(1+\frac1m\right)^m.
\]
Expanding $\exp(m\log(1+1/m))$ at $m\downarrow0$ and using its
limit at infinity yields
\[
 B(m)=\frac32+\frac{m}{2}\log(1/m)+O(m)\quad(m\downarrow0),
 \qquad
 \lim_{m\to\infty}\frac{B(m)}m=2+\frac e2.
\]
These asymptotics concern the explicit upper bound alone.

\route{Checking the small-order limit}{Write \(L_m=m\log(1+1/m)=m\log(1/m)+O(m^2)\). Since \(L_m^2=o(m)\), the exponential satisfies \(e^{L_m}=1+m\log(1/m)+o(m)\). Inserting this into \(B(m)\) yields the coefficient \(1/2\) above.}

\clearpage
\CFwhere{3\enspace / \enspace The upper bounds in the atlas}
\normaltext
For a sharper finite calculation put $r_j=jb/(N(1-b)+jb)$,
$j=0,\ldots,N$. The intervals $[r_{j-1},r_j]$ have equal mass
$b/(N(1-b))$ for the measure $\dd r/(1-r)^2$. Replacing
$1/(1+2r^m)$ on each interval by its value at the right endpoint
gives
\[
 s<U_N(m,b):=m+\frac{N}{2b^m(1-b)}
       \left(\sum_{j=1}^N\frac{1}{1+2r_j^m}\right)^{-1}.
\]
The following strict upper bounds use $N=16$. All entries follow by
substitution of rational numbers and clearing positive denominators.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
 \toprule
 $m$ &1&2&3&4&5&6\\
 $100b$ &39&59&69&75&79&82\\
 Upper bound for $U_{16}(m,b)$ &4.04&6.66&9.30&11.96&14.62&17.28\\
 \bottomrule
\end{tabular}
\end{center}

At order $m=1/2$ the same finite calculation gives the useful
nonintegral example
\begin{equation}\label{eq:half}
 s<U_{16}(1/2,1/5)<277/100 .
\end{equation}
Here $r_j=j/(64+j)$. To check the second inequality using only
integers put $D=10^5$, $R(x)=\lfloor D\sqrt{x}\rfloor/D$.
In the denominator outside the sum replace $\sqrt{1/5}$ by $R(1/5)$.
In each summand replace $\sqrt{r_j}$ by $R(r_j)+1/D$.
Both changes increase the bound, and clearing denominators yields
the claimed comparison. The script \texttt{anc/explore/bounds.py}
performs these steps and the six checks above.

For the curved boundary in Figure~\ref{fig:cert} we use the continuous
upper bound on $m>0$ given by
\begin{equation}\label{eq:displaybound}
 B_{16}(m)=\min_{c\in\{5/4,\,3/2,\,2,\,3\}}
              U_{16}\big(m,m/(m+c)\big).
\end{equation}
Every entry of the minimum is a strict upper bound. Each tends to
$3/2$ as $m\downarrow0$, since $b^m,r_j^m\to1$ and $b\to0$.
The plot samples the formula at intervals of $0.01$.
The exact inequalities specify the region between samples.

\vfill\back{tab:duals}{the dual bounds}

\clearpage
\CFwhere{3\enspace / \enspace Order one and the comparison curve}
\normaltext
\subsection{The order-one barrier}\label{orderone}
At $(\xi,\sigma)=(1,s)$ and $(-1,-s)$ we have $m=\zeta=1$.
After rescaling time, $S(y)=(\sum_i y_i)^s$.
Here $x$ is the scalar parameter on $y=(x,x,1-2x)$, $0<x<1/3$. Set
$D=1-3x$, $J_0=2(u_3-u_1)$, $\beta=u_3/J_0$ and $k=s-1$.
Then $d\,u=J_0(\beta-x)$ and $x<\beta<1/2$. For the critical vector
$v=(\beta,\beta,1-2\beta)=y+(\beta-x)y'$, Euler's identity gives
$D^2u[v,v]=(\beta-x)D^2u[y',v]=J_0(\beta-x)\beta'$.
Here $Du\cdot v'=-J_0\beta'$.
As $S_i=s$, $D^2 S[v,v]=s(s-1)$ and $u[1,3]=J_0/(2D)$, the test
$G_3^{S,u}(v)\le0$ reads
\begin{equation}\label{eq:beta}
 \beta'\ge f_k(x,\beta),\qquad
 f_k(x,b)=\frac{kb-2b^2/D}{b-x}
 =k-\frac{2(b+x)}D+\frac{x(k-2x/D)}{b-x}.
\end{equation}
Fix $x_*\in(0,1/3)$ and $k_0$ with $k_0(1-3x_*)>2x_*$. On $0<x\le x_*$ and $b>x$,
$f_{k_0}$ decreases in $b$ and $f_k$ increases in $k$. Take $\phi\in C([0,x_*])\cap C^1((0,x_*])$.
If $\phi(0)=0$ and, for $0<x\le x_*$, $\phi>x$ and $\phi'<f_{k_0}(x,\phi)$, then
$\beta\ge\phi$ for $k\ge k_0$. Indeed on any component where
$\beta<\phi$ the difference would be strictly increasing from a
nonnegative lower limit, including if the left endpoint is zero.

\begin{CFproposition}{\hyperref[cf:proof:12]{Exclusion from degree 3.7662 at order one}}\label{pr:upper}\label{cf:item:12}
\CFhyp{Take the trace and its dual, with positive reflected order $m$ and degree magnitude $s$.}
\CFcon For $m=1$ there is no global MPF for $s\ge18831/5000=3.7662$.
\end{CFproposition}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:12}
\CFproofhead{cf:item:12}{Proposition~\ref*{cf:item:12}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:obstructions:265}
At degree \(3.7662\) the restricted inequality and the polynomial signs in \CFprog{2} already force incompatible endpoint bounds.
\begingroup
With $t=x/x_*$ put $\phi=tP(t)$. A direct subtraction gives
\[
 D(\phi-x)(f_{k_0}(x,\phi)-\phi')=t A(t),\quad
 A=k_0 D P-2tP^2-\frac{D}{x_*}(P-x_*)(P+tP').
\]
Here primes on $\phi$ and $P$ are taken in $x$ and $t$, respectively.
For a short proof when $s\ge4$, take $k_0=3$, $x_*=1/5$,
$P=(8-2t-t^2)/10$. Then $P>x_*$ and
\[
 100A/t=12(1-t)^4+88t(1-t)^3+130t^2(1-t)^2+
                 51t^3(1-t)+4t^4>0 .
\]
This forces $\beta(x_*)\ge1/2$.

\clearpage
\CFwhere{3\enspace / \enspace The order-one contradiction}
\compacttext
For the stated bound take $x_*=133/625$, $k_0=13831/5000$.
In ascending order the coefficients of $10^7P$ are
\[
\begin{gathered}
8014451,\ -1966448,\ -597581,\ -198911,\ -378596,\ 1301184,\\
-4511648,\ 10161489,\ -15877233,\ 16745960,\ -11461860,\ 4598734,\ -829533 .
\end{gathered}
\]
For $B(t)=\sum_{i=0}^n B_i t^i$ compute the $n+1$ integers or rationals
$\sum_{i\le j}\binom{n-i}{j-i}B_i$. They are the coefficients of
$(1+z)^n B(z/(1+z))$. For $P-x_*$ and $A$ the pairs (degree, minimum) computed by \texttt{anc/barrier.py} are
\[
  (12,359001/1250000),\qquad (25,522981351/296875000000000).
\] This proves positivity on $[0,1]$, including
the endpoint by the leading coefficient. But
$\beta(x_*)\ge\phi(x_*)=625001/1250000>1/2$.
\unskip\nobreak\hfill\(\square\)\par\endgroup

For the mean curvature speed the positive integral powers above one
can therefore be decided entirely. The existence results below give
$2$ and $3$, while the short barrier already excludes $4,5,\ldots$.
The same reasoning applies to the reciprocal speed.

\placefig{barriers}{The two order-one comparison functions force incompatible bounds for the derivative quotient.}{\textbf{The two barriers for order one.}\enspace An admissible $\beta$ must lie above its comparison curve and below
$1/2$. The shorter polynomial reaches the forbidden value at $1/5$.
The degree-thirteen polynomial exceeds it at $133/625$. Its excess
$1/1\,250\,000$ is resolved by the exact calculation. \CFprog{19}}{fig:barriers}

\vfill\back{C}{Theorem C}

\clearpage
\CFwhere{3\enspace / \enspace Repeated curvatures}
\normaltext
\subsection{A fixed function has bounded orders}\label{sec:ties}
Fix $-1\le\sigma<0$. Along this horizontal line Theorem~\ref{A} supplies
an MPF at every $\xi$. The choice of function must depend on the order somewhere along this line.
To see the obstruction, split two equal curvatures.

\begin{CFproposition}{\hyperref[cf:proof:13]{Splitting a repeated curvature}}\label{pr:ties}\label{cf:item:13}
\CFhyp{Work on the positive octant and split the two equal entries at $(a,b,b)$.}
\CFcon If $w$ is a global MPF for \eqref{eq:atlas}, then at $(a,b,b)$ with $a\ne b$,
\begin{equation}\label{eq:tie}
 (\xi-1)w_2\le b(w_{22}-w_{23}).
\end{equation}
For fixed $w$, the possible orders belong to a bounded interval,
even if $\sigma$ is allowed to vary.
\end{CFproposition}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:13}
\CFproofhead{cf:item:13}{Proposition~\ref*{cf:item:13}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:obstructions:329}
At the tie we may separate the equal curvatures in opposite directions. The corresponding block gives a necessary sign for this variation.
\begingroup
At such a triple $v=(0,1,-1)$ is critical. Symmetry gives
$D^2w[v,v]=2(w_{22}-w_{23})$ and similarly for $F$. The identity
$F_i=\sigma F\lambda_i^{\xi-1}/\sum_j\lambda_j^\xi$ implies
$F[2,3]=(\xi-1)F_2/b$, including at $\xi=0$. Hence
\[
 G_2(v)=4F_2\left(\frac{\xi-1}b w_2-(w_{22}-w_{23})\right).
\]
Since $F_2>0$, the sign condition proves \eqref{eq:tie}.
At $(1,2,2)$ we have $w_2>0$ and obtain an upper bound on $\xi$.
At $(2,1,1)$ we have $w_2<0$ and obtain a lower bound. Both depend
only on $w$.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\begin{CFexample}{Bounds for the profile \(V/K\)}\label{ex:tie}\label{cf:item:14}
\CFhyp{Let $K$ denote the product of the three principal curvatures.}
\CFcon Put $V=\sum_{i<j}(\lambda_i-\lambda_j)^2$ and $w=V/K$.
Writing $\rho=a/b$ at $(a,b,b)$, we find
\[
  \frac{bw_2}w=\frac{\rho}{1-\rho},\qquad
  \frac{b^2(w_{22}-w_{23})}w=\frac3{(1-\rho)^2}+1 .
\]
Indeed $V=2(b-a)^2$, $V_2=2(b-a)$ and $V_{22}-V_{23}=6$.
Thus \eqref{eq:tie} says $\xi\le f(\rho)$ when $0<\rho<1$ and
$\xi\ge f(\rho)$ when $\rho>1$, where $f(\rho)=(4-\rho)/(\rho(1-\rho))$.
The derivative has numerator $-\rho^2+8\rho-4$. Evaluating at
$4\mp2\sqrt3$ gives the necessary bounds
\[
         7-4\sqrt3\le\xi\le7+4\sqrt3.
\]
\end{CFexample}

\clearpage
\CFwhere{3\enspace / \enspace A stronger lower bound}
\normaltext
\resumetext{Keep \(w=V/K\) from Example~\ref{ex:tie}. The repeated-curvature test gave two necessary bounds. A path with three different curvatures sharpens the lower one.}
For this particular function the lower bound can be strengthened at
$\sigma=-1$. We show that $\xi\ge1$ is necessary. It remains to rule
out $0<\xi<1$. Set $\lambda=(t^2,t,1)$, $r=t^\xi$ and let $t\downarrow0$,
so $t=o(r)$. Use
\[
 \omega_i=\lambda_i w_i/w,\quad
 \theta=(r^2,r,1)/(1+r+r^2),\quad v_i=\lambda_i y_i,\qquad
 y=\left(-\frac{2\omega_2+\omega_3}{\omega_1},2,1\right).
\]
The vector is critical, $\omega=(-1,-1,1)+O(t)$ and $y_1=-1+O(t)$.
To see the last two estimates and compute the Hessian, factor
$w=2\lambda_3/(\lambda_1\lambda_2)$ times
$1-r_1-r_2+r_1^2-r_1r_2+r_2^2$ with $r_1=\lambda_1/\lambda_3$ and
$r_2=\lambda_2/\lambda_3$. The derivatives of the second factor in
the log variables, through order two, are $O(t)$. Thus
\[
 \frac{D^2 w[v,v]}{w}=-\sum_i\omega_i y_i^2+O(t)=4+O(t).
\]
Write $\mu_1=\sum\theta_i y_i=1+r+O(r^2)$ and
$\mu_2=\sum\theta_i y_i^2=1+3r+O(r^2)$. Differentiating $F_i$ gives
\[
 \frac{w_2D^2F[v,v]}{wF_2}
 =\frac{\omega_2}{\theta_2}
       \big((\xi-1)\mu_2-(1+\xi)\mu_1^2\big)
 =\frac2r+7-\xi+o(1).
\]
In $G_2/(F_2w)$ the divided differences have terms
\[
 2\left(\omega_2\frac{\theta_i}{\theta_2}-\omega_i\right)
   \frac{\lambda_i}{\lambda_i-\lambda_2}y_i^2 .
\]
For $i=1$ this is $O(t)$, and for $i=3$ it is $-2/r-2+o(1)$.
The total tends to $1-\xi>0$. This computation gives an obstruction
only, with no assertion of sufficiency for the remaining orders.

\vfill\back{A}{the fixed-function assertion}

%% file: slow.tex
\clearpage
\CFwhere{4\enspace / \enspace Difference of means}
\normaltext
\section{A difference of means for slow expansion}\label{sec:slow}
\CFplan{For \CFuse{sl:thm}{the slow strip}, check the two parts of the evolution separately before integrating.}{%
1 & power means & Smooth extension and the derivative signs.\\
2 & 1 and homogeneity & \CFuse{sl:reaction}{Reaction bound}.\\
3 & 1 and second derivatives & \CFuse{sl:G}{Gradient blocks} and \CFuse{sl:E}{mixed coefficient}.\\
4 & 2 and 3 & \CFuse{sl:decay}{Pointwise control} and decay of the maximum.\\}

The horizontal strip $-1\le\sigma<0$ in Figure~\ref{fig:cert} extends
across every order $\xi$. To find one formula for the whole strip, set
$s=-\sigma\in(0,1]$, $\zeta=\delta\xi=-\xi$, $x_i=1/\lambda_i$ and $M=M_\zeta(x)$.
For the normalized speed $F=\bar F_\xi^\sigma$ in \eqref{eq:normalized}
we have $S=-F=M^s$, so a sphere of radius $r$ expands at speed $r^s$.
Write $\mathcal U_s=\sum_i x_i^s$ and $\varepsilon=s-\zeta=\xi-\sigma$.

\begin{CFtheorem}{\hyperref[cf:proof:15]{One difference of means for the entire strip}}\label{sl:thm}\label{cf:item:15}
\CFhyp{Let $x_i=1/\lambda_i$ be the principal radii, $\sigma=-s$ with $0<s\le1$ and $\zeta=-\xi$. Use $S=M_\zeta(x)^s$, the $s$th power of the normalized power mean, and $\mathcal U_s=\sum_i x_i^s$.}
\CFcon For every real order $\xi$ the function $w(\lambda)=u(x)$ defined by
\begin{equation}\label{sl:profile}
 u(x)=
 \begin{cases}
  \displaystyle\frac{\mathcal U_s-3S}{s-\zeta}
      =3\,\frac{M_s(x)^s-M_\zeta(x)^s}{s-\zeta},&\zeta\ne s,\\[6pt]
  \displaystyle\sum_i x_i^s\log\frac{x_i}{M_s(x)},&\zeta=s
 \end{cases}
\end{equation}
is a global MPF of degree $-s$ in the curvatures. In fact all three
gradient forms are negative definite on $\R^3$ and the coefficient of
$T_{123}^2$ is strictly negative. Every smooth strictly convex solution
satisfies
\begin{equation}\label{sl:pointwise}
 \mathcal L_F w\le -s^2 M^{s-1}w
\end{equation}
at every point, with strict inequality wherever $\nabla h_\Sigma\ne0$.
On a closed solution set $W(\tau)=\max_{\Sigma_\tau}w$ and
$M_+(\tau)=\max_{\Sigma_\tau}M$. For $\tau_0\le\tau$ in the smooth
strictly convex interval of existence,
\begin{equation}\label{sl:decay}
 W(\tau)\le W(\tau_0)\exp\left(-s^2\int_{\tau_0}^{\tau} M_+(r)^{s-1}\,\dd r\right).
\end{equation}
In particular $W(\tau)\le e^{-(\tau-\tau_0)}W(\tau_0)$ when $s=1$.
\end{CFtheorem}

Two properties of the speed explain the choice of correction in
\eqref{sl:profile}. First, $3S$ agrees with $\mathcal U_s$ on the diagonal.
Second, the gradient terms are linear in the test function and vanish
when that function is $S$ itself. The subtraction therefore leaves
only the gradient terms for $\mathcal U_s$, divided by $\varepsilon$. We show that
the sign change at $\varepsilon=0$ cancels exactly.

\vfill\trail{\jump{sl:reaction}{Reaction}\qquad \jump{sl:G}{Gradient blocks}\qquad \jump{sl:E}{Mixed term}}

\clearpage
\CFwhere{4\enspace / \enspace The continuous extension}
\normaltext
\subsection{Smooth extension and derivatives}\label{slowext}
Let $z_i=\log x_i$. Define
\[
 L(q)=\log\left(\frac13\sum_i e^{qz_i}\right),\qquad
 \theta_i(q)=\frac{e^{qz_i}}{\sum_j e^{qz_j}},\qquad
 \ell(q)=\log M_q(x).
\]
Since $\theta_i'=\theta_i(z_i-\sum_j\theta_j z_j)$, we have
\begin{equation}\label{sl:var}
 L'(q)=\sum_i\theta_i(q)z_i,\qquad
 L''(q)=\sum_{i<j}\theta_i(q)\theta_j(q)(z_i-z_j)^2.
\end{equation}
In particular $L$ is strictly convex for unequal radii. From $L(0)=0$
we obtain, also at $q=0$,
\begin{equation}\label{sl:ell}
 \ell(q)=\int_0^1 L'(tq)\,\dd t,\qquad
 \ell'(q)=\int_0^1 tL''(tq)\,\dd t .
\end{equation}
This gives the geometric mean at zero and the strict ordering of
the means off the diagonal. Applying the fundamental theorem of calculus
once more, with $q_t=\zeta+t(s-\zeta)$, gives
\begin{equation}\label{sl:int}
 u=3s\int_0^1 M_{q_t}(x)^s\ell'(q_t)\,\dd t .
\end{equation}
All derivatives of the integrands are bounded on compact subsets of
the parameter space and the positive cone. These formulas yield a
smooth extension through $\zeta=0$ and $\zeta=s$, positive away from the
diagonal and zero on it. At $\zeta=s$ its value is
\[
 3sM_s^s\ell'(s)=3M_s^s\big(L'(s)-\ell(s)\big)
             =\sum_i x_i^s\log(x_i/M_s).
\]
In each case $u$ is symmetric and homogeneous of degree $d=s$ in $x$.

\route{Two removable singularities}{At \(q=0\) formula \eqref{sl:ell} gives \(\ell(0)=(z_1+z_2+z_3)/3\). Exponentiation gives \((x_1x_2x_3)^{1/3}\). At \(\zeta=s\), differentiating \(s\ell(s)=L(s)\) gives \(s\ell'(s)=L'(s)-\ell(s)\). Thus the logarithmic expression at coincident orders is the value of the same smooth family.}

\clearpage
\CFwhere{4\enspace / \enspace First and second derivatives}
\normaltext
\resumetext{We now differentiate the difference of means. The integral representation \eqref{sl:int} lets the two orders coincide.}
To keep the formulas regular at $\varepsilon=0$ and at repeated radii, set
\begin{align*}
 R_\varepsilon(t)&=\int_1^t r^{\varepsilon-1}\,\dd r
 =\begin{cases}(t^\varepsilon-1)/\varepsilon,&\varepsilon\ne0,\\ \log t,&\varepsilon=0,\end{cases}\\
 \mathcal D_\varepsilon(A,B)&=\int_0^1\big((1-t)B+tA\big)^{\varepsilon-1}\,\dd t>0.
\end{align*}
Thus $\mathcal D_\varepsilon$ is the divided difference of $R_\varepsilon$
with value $A^{\varepsilon-1}$ at $A=B$. With
\[
 Y_i=x_i^\zeta,\quad Y=\sum_iY_i=3M^\zeta,\quad
 \rho=\frac{sS}{Y}=\frac s3 M^\varepsilon,\quad \eta_i=\frac{v_i}{x_i},
\]
we have $\partial_i\log M=x_i^{\zeta-1}/Y$, including $\zeta=0$.
Differentiating $S$ and \eqref{sl:profile} yields
\begin{equation}\label{sl:first}
 S_i=\rho x_i^{\zeta-1},\qquad
 \partial_j\rho=\varepsilon\rho\,\frac{x_j^{\zeta-1}}{Y},\qquad
 u_i=s x_i^{\zeta-1}\big(R_\varepsilon(x_i)-R_\varepsilon(M)\big).
\end{equation}
Indeed, for $\varepsilon\ne0$ the difference in parentheses is
$(x_i^\varepsilon-M^\varepsilon)/\varepsilon$, and \eqref{sl:int} justifies
passage to $\varepsilon=0$. Since $M$ lies strictly between the extreme
radii whenever they differ, $u_i$ is negative at a minimum radius and
positive at a maximum radius. In the original ordering
$\lambda_1\le\lambda_2\le\lambda_3$ with $\lambda_1<\lambda_3$,
$w_i=-x_i^2u_i$ gives $w_1<0<w_3$.

The Hessians that enter the calculation are
\begin{align}
 D^2S[v,v]&=\rho\left((\zeta-1)\sum_iY_i\eta_i^2+
       \frac{\varepsilon}{Y}\left(\sum_iY_i\eta_i\right)^2\right),
       \label{sl:hessS}\\
 D^2\mathcal U_s[v,v]&=s(s-1)\sum_i Y_i x_i^\varepsilon\eta_i^2 .
       \label{sl:hessP}
\end{align}
Indeed $S_{ij}=\rho((\zeta-1)x_i^{\zeta-2}\delta_{ij}
+\varepsilon x_i^{\zeta-1}x_j^{\zeta-1}/Y)$. At $x=r\one$ the derivative
of the factor $x_i^{\zeta-1}$ in $u_i$ contributes zero and
$\partial_j M=1/3$. Thus $u_{ij}=s r^{s-2}(\delta_{ij}-1/3)$ there.
For $\bar v=\tfrac13\sum_i v_i$ and a small increment $v\in\R^3$,
Taylor's formula gives
\begin{equation}\label{sl:taylor}
 u(r\one+v)=\frac s2 r^{s-2}\sum_i(v_i-\bar v)^2+O(|v|^3).
\end{equation}
The remainder is uniform for $r$ in compact subintervals of $(0,\infty)$
at fixed $\zeta,s$. In particular the quadratic term is independent of the order.

\clearpage
\CFwhere{4\enspace / \enspace Reaction estimate}
\normaltext
\subsection{The reaction estimate}
\begin{CFlemma}{\hyperref[cf:proof:16]{Strict reaction decay off the diagonal}}\label{sl:reaction}\label{cf:item:16}
\CFhyp{Use the radius profile, degree $0<s\le1$ and mean $M=M_\zeta(x)$ of \CFuse{sl:thm}{the slow strip theorem}.}
\CFcon In the notation of \eqref{sl:profile},
\[
 C_-=-s u\sum_i S_i+(s+1)S\sum_i u_i\le -s^2M^{s-1}u .
\]
\end{CFlemma}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:16}
\CFproofhead{cf:item:16}{Lemma~\ref*{cf:item:16}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:slow:150}
The sign of the difference of the means is the input that turns the homogeneous reaction into a decay estimate for \(u\).
\begingroup
For $r,q\in\R$ let $[r,q]_L=\int_0^1 L'((1-t)r+tq)\,\dd t$.
By \eqref{sl:var} this secant slope is nondecreasing in each endpoint,
also when they coincide. Since $\zeta-1\le \zeta$ and $s-1\le0$,
\[
 [\zeta-1,s-1]_L\le[\zeta,0]_L=\log M .
\]
For $\varepsilon\ne0$ it follows that
\begin{align*}
 \sum_i u_i
 &=\frac{3s}{\varepsilon}\left(e^{L(s-1)}-M^\varepsilon e^{L(\zeta-1)}\right)\\
 &=3s M^\varepsilon e^{L(\zeta-1)}
       \frac{\exp\!\big(\varepsilon([\zeta-1,s-1]_L-\log M)\big)-1}{\varepsilon}\le0 .
\end{align*}
This works for both signs of $\varepsilon$, and at $\varepsilon=0$ the quotient
has limit $L'(s-1)-\log M_s\le0$.

Write $y_i=x_i/M$ and $D=\tfrac13\sum_i y_i^{\zeta-1}$. Then
$M_\zeta(y)=1$ and $\sum_i S_i=sM^{s-1}D$. If $\zeta<1$, the order of the
means gives $M_{\zeta-1}(y)\le1$ and hence $D\ge1$. At $\zeta=1$ we have $D=1$.
This proves the claim for $\zeta\le1$.

Suppose $\zeta>1$ and the radii are unequal. The same ordering gives
\[
 D\le1,\qquad A_0=\tfrac13\sum_i y_i^s<1,\qquad
 B_0=\tfrac13\sum_i y_i^{s-1}\ge1 .
\]
Here $B_0=1$ at $s=1$. Equations \eqref{sl:profile} and \eqref{sl:first}
give $u=3M^s(1-A_0)/(\zeta-s)$ and
$\sum_i u_i=3s M^{s-1}(D-B_0)/(\zeta-s)$. Consequently
\[
 -\frac{C_-}{uM^{s-1}}
   =s^2 D+s(s+1)\frac{B_0-D}{1-A_0}
   \ge s^2 D+s(s+1)(1-D)\ge s^2 .
\]
On the diagonal $u=0$ and $Du=0$.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\clearpage
\CFwhere{4\enspace / \enspace The three gradient blocks}
\normaltext
\subsection{Three negative definite quadratic forms}
For the unnormalized weighted variance put
\[
 V_Y(\eta)=\sum_iY_i\eta_i^2-\frac1Y\left(\sum_iY_i\eta_i\right)^2
    =\frac1Y\sum_{i<j}Y_iY_j(\eta_i-\eta_j)^2 .
\]
\begin{CFlemma}{\hyperref[cf:proof:17]{Negative definiteness in each gradient block}}\label{sl:G}\label{cf:item:17}
\CFhyp{Use the power-mean profile on positive radii and the divided differences of the preceding calculation.}
\CFcon For each $k$ and every $v\in\R^3$,
\begin{equation}\label{sl:Gid}
 -\frac{G_k^{S,u}(v)}{sS_k}
 =x_k^\varepsilon V_Y(\eta)
 +\sum_{i\ne k}Y_i\mathcal D_\varepsilon(x_i,x_k)
       \big((1+s)x_i+(1-s)x_k\big)\eta_i^2 .
\end{equation}
The right side is positive whenever $v\ne0$.
\end{CFlemma}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:17}
\CFproofhead{cf:item:17}{Lemma~\ref*{cf:item:17}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:slow:207}
The radius profile makes it possible to test each repeated-index block on a nonzero vector before summing the contributions.
\begingroup
First suppose $\varepsilon\ne0$ and all radii are distinct. Linearity and
$G_k^{S,S}=0$ give $G_k^{S,u}=G_k^{S,\mathcal U_s}/\varepsilon$.
By \eqref{sl:hessS} and \eqref{sl:hessP}, the contribution of the
Hessians to $G_k^{S,u}/(sS_k)$ is
\begin{align*}
 \frac{(\mathcal U_s)_kD^2S[v,v]-S_kD^2\mathcal U_s[v,v]}{\varepsilon sS_k}
 &=\frac{x_k^\varepsilon}{Y}\left(\sum_iY_i\eta_i\right)^2\\
 &\quad+\sum_iY_i\,\frac{(\zeta-1)x_k^\varepsilon-(s-1)x_i^\varepsilon}{\varepsilon}\eta_i^2\\
 &=-x_k^\varepsilon V_Y(\eta)
 -(s-1)\sum_iY_i\frac{x_i^\varepsilon-x_k^\varepsilon}{\varepsilon}\eta_i^2 ,
\end{align*}
where $\zeta-1=s-1-\varepsilon$. For $i\ne k$ the corresponding divided
difference term is
\[
 \frac{2(S_i(\mathcal U_s)_k-S_k(\mathcal U_s)_i)v_i^2}{\varepsilon sS_k(x_i-x_k)}
 =-2Y_i\frac{x_i^\varepsilon-x_k^\varepsilon}{\varepsilon}
                  \frac{x_i}{x_i-x_k}\eta_i^2 .
\]
Adding and using $(s-1)(x_i-x_k)+2x_i=(1+s)x_i+(1-s)x_k$
gives \eqref{sl:Gid}. Both exceptional cases $\varepsilon=0$ and $x_i=x_k$
are covered by the continuous integral formula for $\mathcal D_\varepsilon$.
At $x_i=x_k$ the divided difference times the linear factor equals
$2x_k^\varepsilon$.

The variance vanishes only when all $\eta_i$ agree. Every coefficient in
the sum over $i\ne k$ is positive, even at $s=1$. Equality forces
$\eta_i=0$ for $i\ne k$ and then $\eta_k=0$ as well.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\clearpage
\CFwhere{4\enspace / \enspace The mixed sign and decay}
\normaltext
\subsection{The coefficient with three distinct indices}
Relabel the radii as $A\le B\le C$ in this calculation. Let
$J(t)=t^{1-\zeta}$ and abbreviate $R=R_\varepsilon$.
\begin{CFlemma}{\hyperref[cf:proof:18]{The mixed term stays negative at ties}}\label{sl:E}\label{cf:item:18}
\CFhyp{Order the three positive radii as in the mixed-term calculation. Let $s$ be the degree magnitude and $\zeta$ the reflected order.}
\CFcon For $0<s\le1$ and every $\zeta\in\R$, including all repeated radii,
\begin{equation}\label{sl:Ebound}
 E^{S,u}\le-2s\rho(ABC)^{\zeta-1}J(B)\mathcal D_\varepsilon(C,A)<0 .
\end{equation}
\end{CFlemma}

\route{Proof of Lemma~\ref{sl:E}}{For three distinct radii, combine all three pairs before estimating them. The relative positions of \(B\) between \(A,C\) and of \(R(B)\) between \(R(A),R(C)\) control the sign. Cancelling the separation factors before passing to a limit keeps the bound strict at a tie. The full calculation, including both one-sided limits, is in \jump{app:mixed}{Appendix A}.}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:15}
\CFproofhead{cf:item:15}{Theorem~\ref*{cf:item:15}}
To pass from the profile to decay one must combine two independent signs. The reaction sets the rate and the gradient terms permit a scalar maximum argument.
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:slow:251}
\CFstep{1}{All gradient directions}
Combine the repeated-index blocks with the mixed term from Lemmas~\ref{sl:G} and \ref{sl:E}. Strictness requires that at least one of the tested components be nonzero.
\begingroup
The degree, zero set and derivative signs follow from
\eqref{sl:int} and \eqref{sl:first}. By Lemmas~\ref{sl:G} and
\ref{sl:E}, every nonzero symmetric third-order tensor makes a
strictly negative contribution to the gradient term. Indeed at least
one of its three vectors of components with a repeated index or its
component with three distinct indices is nonzero. The change to
reciprocal variables preserves these strict signs. Lemma~\ref{sl:reaction}
now gives the MPF conditions and the pointwise estimate
\eqref{sl:pointwise}, without assuming $\nabla w=0$.

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:slow:262}
\CFstep{2}{Integrate the decay}
At a spatial maximum the reaction estimate in Lemma~\ref{sl:reaction} now gives a scalar differential inequality.
For a closed solution $M_+$ is continuous and $M^{s-1}\ge M_+^{s-1}$.
On $[\tau_0,\tau_1]$ put
\[
 I(\tau)=s^2\int_{\tau_0}^\tau M_+(r)^{s-1}\,\dd r,\qquad
 Z=e^{I(\tau)}w-\epsilon(\tau-\tau_0),\qquad \epsilon>0.
\]
Then $\mathcal L_F Z\le-\epsilon$. At a space-time maximum after $\tau_0$
the left time derivative would be nonnegative and the spatial Hessian
nonpositive. Ellipticity precludes this. Letting $\epsilon\downarrow0$
gives \eqref{sl:decay}.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\vfill\back{sl:thm}{the pointwise estimate}

\clearpage
\CFwhere{4\enspace / \enspace Three normalized examples}
\normaltext
\begin{CFremark}{Time normalization at degree minus one}\label{cf:item:19}
\CFhyp{Here the expanding speed has degree $-1$ and time is measured in the normalization of \eqref{eq:normalized}.}
\CFcon Multiplying $F$ by $c_F>0$ multiplies the right side of
\eqref{sl:pointwise} by $c_F$ for the corresponding operator, leaving
$w$ unchanged. For the speed $F_\xi^\sigma$ of \eqref{eq:atlas} with $\xi\ne0$, namely
$-(\sum_i\lambda_i^\xi)^{\sigma/\xi}$, this gives
$c_F=3^{\sigma/\xi}$. Along the lower edge $\sigma=-1$ of the strip,
the three points $(-1,-1)$, $(0,-1)$ and $(1,-1)$ give, in normalized time,
\[
\begin{array}{c|c|l}
 \xi & S & u\\ \hline
 -1 & \mathcal U_1/3 & \sum_i x_i\log(3x_i/\mathcal U_1)\\
 0 & K^{-1/3} & \mathcal U_1-3K^{-1/3}\\
 1 & 3/H & (\mathcal U_1-9/H)/2 .
\end{array}
\]
On the slice $x=(r,r,1)$ their limits at $r\downarrow0$ are
$\log3$, $1$ and $1/2$, respectively. At $r=1$ they all have
leading term $(1-r)^2/3$ by \eqref{sl:taylor}.
\end{CFremark}

\placefig{slow}{Three profiles approach the same quadratic leading term as the three radii become equal. Their other endpoint limits differ.}{\textbf{Three points on the line $\sigma=-1$.}\enspace The profiles at $s=1$ differ strongly when $r$ is small.
The rescaled error at right resolves their common quadratic term at
$r=1$. The endpoints are limits. \CFprog{19}}{fig:slow}

\vfill\back{A}{Theorem A}

\clearpage
\CFwhere{4\enspace / \enspace The fixed profile}
\compacttext
\subsection{One function for a bounded set of orders}\label{sl:uniform}
Formula~\eqref{sl:profile} changes with both the order and the degree.
On a smaller range one can keep the function itself fixed. We return
to the principal curvatures as independent variables.

\begin{CFproposition}{\hyperref[cf:proof:20]{A fixed test for orders between minus one and one}}\label{pr:uniform}\label{cf:item:20}
\CFhyp{For three positive curvatures write $H=\sum\lambda_i$, $e_2=\sum_{i<j}\lambda_i\lambda_j$ and $K=\prod\lambda_i$. Use the signed powers of order $\xi$ in \eqref{eq:atlas}.}
\CFcon For every $-1\le\xi\le1$ and $0<s=-\sigma\le1$ the same function
\begin{equation}\label{uniform:profile}
 w=w_{\rm fix}=\frac{V H^2 e_2^5}{K^5},\qquad
 V=\sum_{i<j}(\lambda_i-\lambda_j)^2,\qquad
 e_2=ab+bc+ca
\end{equation}
is a global MPF for $F=\bar F_\xi^\sigma=-M_\xi(\lambda)^{-s}$.
\end{CFproposition}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:20}
\CFproofhead{cf:item:20}{Proposition~\ref*{cf:item:20}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:slow:323}
The coefficient test in \CFprog{4} treats the order as a variable throughout the strip.
\begingroup
Its degree is $-1$. Smoothness and the zero set are immediate.
Write $\theta_i=\theta_i(\zeta)$ as in \eqref{sl:var}. Since $x_i^\zeta=\lambda_i^\xi$, we can use the following quantities off the diagonal.
\[
 \theta_i=\frac{\lambda_i^\xi}{\sum_j\lambda_j^\xi},\qquad
 \omega_i=\frac{\lambda_i w_i}{w},\qquad
 B_{ij}=\lambda_j\partial_j\omega_i,\qquad
 c_{ij}=\frac{\lambda_i+\lambda_j}{\lambda_i-\lambda_j}
 \quad(\lambda_i\ne\lambda_j).
\]
The following computations use distinct curvatures until we take limits.
For $D_0=VHe_2$ write $g=D_0\omega$. Differentiation gives
\[
 g_i=2\lambda_i(3\lambda_i-H)He_2+2\lambda_i Ve_2
       +5\lambda_i(H-\lambda_i)VH-5D_0 .
\]
For $a\le b\le c$ one has $\omega_1<0<\omega_3$. Indeed the first
summand of $g_1/D_0$ is nonpositive, the second is at most $2/3$, and
the last two combine to $-5bc/e_2\le-5/3$. For $g_3/D_0$ the corresponding
bounds from below are $1$, $2/3$ and $-5/3$, with the second strict.
The first follows from
$c(3c-H)-V/2=c^2-b^2+a(b-a)\ge0$.
Moreover
\[
 \frac{C}{Fw}=s\sum_i\theta_i\lambda_i+(1+s)\sum_i\omega_i\lambda_i>0 .
\]
For the last sign, direct expansion gives
\[
 \sum_i g_i\lambda_i
 =2He_2(H^3-4He_2+9K)
 +D_0\left(H+\frac{2|A|^2}H-\frac{15K}{e_2}\right).
\]
Here $H^3-4He_2+9K=\sum_i\lambda_i\prod_{j\ne i}(\lambda_i-\lambda_j)
=(c-b)^2(c+b-a)+a(b-a)(c-a)\ge0$, by grouping the two terms in $b,c$.
The bracket is positive by $3|A|^2>H^2$ and $He_2\ge9K$.
Thus $C<0$ since $F<0$.

\clearpage
\CFwhere{4\enspace / \enspace The fixed critical planes}
\normaltext
\resumetext{For \(w_{\rm fix}\) the reaction has the required sign. We now convert the four gradient tests to expressions in logarithmic variations.}
\emph{The critical planes.}
Set $v_i=\lambda_i y_i$, $e=\sum_i\theta_i y_i$ and
$U=\sum_i\theta_i y_i^2-e^2$. The critical condition becomes $g\cdot y=0$,
independent of $\xi$ and $s$. On that plane the second derivatives are
\[
 \frac{D^2F[v,v]}{\sigma F}=\xi U-s e^2-\sum_i\theta_i y_i^2,
 \qquad
 \frac{D^2w[v,v]}{w}=y^\T B y-\sum_i\omega_i y_i^2.
\]
These identities follow by differentiating
$\lambda_i F_i=\sigma F\theta_i$ and $\lambda_iw_i=w\omega_i$,
using $\lambda_j\partial_j\theta_i=\xi\theta_i(\delta_{ij}-\theta_j)$.
Inserting them into \eqref{def:G} yields
\begin{equation}\label{uniform:matrix}
 \frac{\lambda_kG_k(v)}{\sigma Fw}
 =\omega_k(\xi U-s e^2)-\theta_k y^\T B y
    +\sum_{i\ne k}(\omega_i\theta_k-\omega_k\theta_i)c_{ki}y_i^2
 =:y^\T A_k y.
\end{equation}
Indeed, the divided difference adds $2\lambda_i/(\lambda_k-\lambda_i)$
to the factor $1$, giving $c_{ki}$. In the mixed term \eqref{def:E},
write $2(\lambda_j\theta_i-\lambda_i\theta_j)/(\lambda_i-\lambda_j)
=(\theta_i-\theta_j)c_{ij}-(\theta_i+\theta_j)$, and likewise for $\omega$.
The sums with a plus sign cancel cyclically, giving
\begin{equation}\label{uniform:mixed}
 \frac{KE}{\sigma Fw}
 =\sum_{\rm cyc}\big[\omega_k(\theta_i-\theta_j)
                -\theta_k(\omega_i-\omega_j)\big]c_{ij}=:T .
\end{equation}
Both normalizations preserve signs.

It remains to show that \(T\le0\) and \(A_k\) is nonpositive on \(g^\perp\). We enclose adjacent weight ratios, then use affine dependence on the two parameters whenever that enclosure suffices. The last block for \(0<\xi<1\) requires a sharper enclosure. The two mixed signs and all 22 determinant tests, with the argument fixing the sign of the eigenvalues, are proved in \jump{app:fixed}{Appendix B}.
At repeated curvatures off the diagonal $g\ne0$, so a critical vector
can be approximated by orthogonal projection onto the nearby planes.
The original blocks and mixed coefficient are continuous there.
The same limits include the endpoints of the weight intervals.
At the diagonal Definition~\ref{def:mpf} applies by minimality.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\clearpage
\CFwhere{4\enspace / \enspace A boundary obstruction}
\normaltext
\subsection{A candidate that fails at large curvature ratios}\label{sec:fail}
The fixed function in \eqref{uniform:profile} has degree $-1$.
One might try to simplify it to $V(\sum_i\lambda_i^{-1})^3$, of the
same degree. A test near a face of the curvature triangle rules out
a whole family containing this candidate.

\begin{CFproposition}{\hyperref[cf:proof:21]{Loss of the gradient sign near a face}}\label{pr:failure}\label{cf:item:21}
\CFhyp{Let $V$ be the sum of squared pairwise differences of the three curvatures, $K$ their product.}
\CFcon At $(\xi,\sigma)=(0,-s)$ with $s>0$, the speed is $F=-K^{-s/3}$. No function of the form
$w=V(\sum_i\lambda_i^{-1})^q$, $q>2$, is a global MPF.
\end{CFproposition}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:21}
\CFproofhead{cf:item:21}{Proposition~\ref*{cf:item:21}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:slow:416}
For \(q>2\) we can violate a gradient inequality at a positive curvature triple before reaching the boundary.
\begingroup
Set $\lambda=(t,1,5)$ and let $t\downarrow0$.
In the last two arguments $b,c$ the function
\[
 t^q w(t,b,c)=V(t,b,c)
       (1+t/b+t/c)^q
\]
converges locally in $C^2$ to $V(0,b,c)$. At $(0,1,5)$ this quadratic
has value $42$ and partial derivatives $V_b=-6$, $V_c=18$.
Thus $(w_2,w_3)/w\to(-1/7,3/7)$ and the critical vector
$v=(0,3,-3w_2/w_3)$ tends to $(0,3,1)$. It follows that
\[
 \frac{D^2w[v,v]}{w}\longrightarrow\frac{2(9+1+4)}{42}=\frac23,
\]
\[
 \frac{D^2F[v,v]}{F_2}
 =-\lambda_2\left[\sum_i\frac{v_i^2}{\lambda_i^2}
       +\frac s3\left(\sum_i\frac{v_i}{\lambda_i}\right)^2\right]
 \longrightarrow-\frac{678+256s}{75}.
\]
Only the $i=3$ divided difference contributes to \eqref{def:G}.
Since $F_3/F_2=1/5$, after division by $F_2w$ its limit is
$2(-1/35-3/7)/4=-8/35$. Consequently
\[
 \lim_{t\downarrow0}\frac{G_2(v)}{F_2 w}
 =\frac{678+256s}{525}-\frac23-\frac8{35}
 =\frac{208+256s}{525}>0 .
\]
This violates the gradient condition at positive triples.
\unskip\nobreak\hfill\(\square\)\par\endgroup
The failure occurs with three distinct curvatures. In particular a
search restricted to two equal entries would miss this direction.

\vfill\back{pr:uniform}{the fixed profile}

%% file: gauss.tex
\clearpage
\CFwhere{5\enspace / \enspace The Gauss construction}
\normaltext
\section{The classification for Gauss curvature}\label{sec:gauss}
\CFplan{For \CFuse{gau:exist}{the two signs on the Gauss line}, first fix the common profile. The reaction and gradient calculations can then be checked separately.}{%
1 & ordered variables & Regularity and derivative signs for \CFuse{gau:shape}{the profile}.\\
2 & 1 and Euler's identity & \CFuse{gau:reactp}{Positive} and \CFuse{gau:reactm}{negative} speed reactions.\\
3 & 1 and critical vectors & \CFuse{gau:block}{Reduced gradient tests}.\\
4 & 2 and 3 & \CFuse{gau:bern}{Coefficient signs} complete both tests, using \CFprog{5}.\\}

On the line $\xi=0$ in Figure~\ref{fig:cert} a global MPF exists precisely for
$1<\sigma\le3/2$ or $-3/2\le\sigma<0$. Section~\ref{sec:slow}
covers $-1\le\sigma<0$. We treat the remaining segments together.

Here $F=\sgn(\alpha)K^\alpha$ with $\alpha=\sigma/3$.
Put $\beta=|\alpha|=s/3$. For $K^\beta$ and $-K^{-\beta}$ use
$x$ from Section~\ref{sec:inversion} and set
\[
 K_x=x_1x_2x_3,\qquad S=K_x^\beta,\qquad h=2\beta,\qquad
 z_i=1/x_i,\qquad z_1\ge z_2\ge z_3>0 .
\]
Thus $K_x=K$ in contraction and $K_x=1/K$ in expansion.

\begin{CFtheorem}{\hyperref[cf:proof:22]{A common Gauss profile through the endpoint}}\label{gau:exist}\label{cf:item:22}
\CFhyp{Take the speeds $K^\beta$ and $-K^{-\beta}$ with $K$ the product of the three positive curvatures. Write $x_i=\lambda_i$ in contraction and $x_i=1/\lambda_i$ in expansion, $K_x=\prod x_i$, $S=K_x^\beta$, $z_i=1/x_i$ ordered decreasingly.}
\CFcon For $1/3<\beta\le 1/2$ a single profile gives a global MPF for both
speeds. With the ordering above, define
\begin{align}
 g(t)&=3-14t^3+29t^4-18t^5,\nonumber\\
 f_0(z)&=3\sum_{i<j}(z_i-z_j)^2,\nonumber\\
 f(z)&=f_0(z)+(z_1-z_3)(z_2-z_3)g(z_3/z_1)g(z_3/z_2),\label{gau:shape}\\
 u(x)&=K_x^h f(z),\qquad w(\lambda)=u(x).\label{gau:formula}
\end{align}
Here the arguments of $f$ are sorted before evaluation.
The degree of $u$ is $d=3h-2>0$. Away from the diagonal the mixed
coefficient is strictly negative and all three gradient blocks are
strictly negative on nonzero critical vectors.
\end{CFtheorem}

We give the analytic reductions and the finite integer verification
separately. The correction $f-f_0$ changes the second derivatives even
where its value and first derivatives vanish. This feature will be
essential at a double curvature.

\scopebox{Two endpoints with different roles}{At \(\beta=1/2\) the degree \(d\) equals one. At \(\beta=1/3\) it would be zero. The sign certificate below includes that lower value by continuity, but this construction is an MPF only for \(d>0\). Slow expansion covers the negative degree \(\sigma=-1\) separately.}

\vfill\back{B}{the Gauss classification}

\clearpage
\CFwhere{5\enspace / \enspace Smoothness at repeated arguments}
\normaltext
\subsection{Regularity and comparison with the spread}

The quadratic $21-58t+45t^2$ is positive on the real line. Hence
$g'(t)=-2t^2(21-58t+45t^2)$ and $g(1)=0$ give $0\le g\le3$ on $[0,1]$.
Writing $g(t)=(1-t)\widetilde g(t)$ with $\widetilde g$ a polynomial gives
\[
 f-f_0=\frac{(z_1-z_3)^2(z_2-z_3)^2}{z_1z_2}\,
                 \widetilde g(z_3/z_1)\widetilde g(z_3/z_2).
\]
The two largest arguments enter symmetrically. Across $z_2=z_3$,
both adjacent formulas contain $(z_2-z_3)^2$, and the smooth
cofactors coincide on the interface. The difference of the full branches is therefore
divisible locally by $(z_2-z_3)^3$. At a triple coincidence all
branches of the correction vanish to fourth order. The derivatives
of order at most two thus match on every interface, proving $C^2$
regularity of the symmetric extension.

Put $\Delta=z_1-z_3$. For $\Delta>0$ set $v=(z_2-z_3)/\Delta$.
Then $f_0/\Delta^2=6(1-v+v^2)$ and the correction divided by
$\Delta^2$ lies in $[0,9v]$. In particular
\begin{equation}\label{gau:spread}
       \tfrac92 S^2\Delta^2\le u\le15S^2\Delta^2.
\end{equation}
The left constant is approached by $(z_1,z_2,z_3)=(1+2\varepsilon,
1+\varepsilon,1)$ as $\varepsilon\downarrow0$, and the right one by
$(1,1,\varepsilon)$. This proves positivity off the diagonal and
the sharpness of the constants for this profile.

\placefig{gauss}{The correction to the squared spread is nonnegative. Its second derivatives affect the tests even where the correction vanishes.}{\textbf{Size of the correction in the Gauss profile.}\enspace Use $v=(z_2-z_3)/(z_1-z_3)$ and $\rho=z_3/z_1$.
For fixed $v$, the normalized profile grows as $\rho$ decreases.
The limiting envelopes meet the bounds in \eqref{gau:spread}. \CFprog{19}}{fig:gauss}

\clearpage
\CFwhere{5\enspace / \enspace Contracting and expanding reactions}
\normaltext
\subsection{Two reaction inequalities}

Write $f_i=\partial f/\partial z_i$, $U_i=z_i f_i$, $b_i=h f-U_i$
and $B_{ij}=z_iz_jf_{ij}$. Thus $\sum_i U_i=2f$,
$S_i=\beta S z_i$ and $u_i=K_x^h z_i b_i$, where the latter two
derivatives are taken with respect to $x$. Euler's identity gives
\begin{align}
 \frac{C_+}{S\,K_x^h}
 &=\big(\beta d+(1-3\beta)h\big)f\sum_i x_i
       +(3\beta-1)\sum_i f_i
   =(3\beta-1)\sum_i f_i,\label{gau:reactp}\\
 \frac{C_-}{S\,K_x^h}
 &=4\beta f\sum_i z_i-(3\beta+1)\mathcal D_z f,
     \qquad \mathcal D_z=\sum_i z_i^2\partial_{z_i}.\label{gau:reactm}
\end{align}
Under simultaneous translation of all $z_i$ the differences stay
fixed, the two ratios in~\eqref{gau:shape} increase weakly and $g$
decreases. Thus $\sum_i f_i\le0$, with equality precisely at $z_2=z_3$.

For $H_z=\sum_i z_i$, we claim $\mathcal D_z f\ge H_z f$. Indeed,
\[
 (\mathcal D_z-H_z)f_0
 =3\sum_{i<j}(z_i-z_j)^2(z_i+z_j-z_k),
 \quad \{i,j,k\}=\{1,2,3\}.
\]
Only the pair $(2,3)$ can have a negative contribution. In that case
$z_1-z_3\ge z_2-z_3$ and $z_1+z_3-z_2\ge z_1-z_2-z_3$, so the pair
$(1,3)$ compensates for it. The operator $\mathcal D_z$ applied to
$(z_1-z_3)(z_2-z_3)$ multiplies that product by $H_z+z_3$.
Moreover $\mathcal D_z(z_3/z_i)=(z_3/z_i)(z_3-z_i)\le0$.
This proves the claim and therefore
\[
       C_-\le(\beta-1)S\,K_x^h H_z f<0
           \qquad\text{off the diagonal}.
\]

\route{Where the coefficients come from}{Here \(d=3h-2\), \(h=2\beta\). The coefficient multiplying \(f\sum_i x_i\) in the contracting reaction is
\[
 \beta(3h-2)+(1-3\beta)h=h-2\beta=0 .
\]
In expansion the coefficient left after using \(\mathcal D_z f\ge H_z f\) is \(4\beta-(3\beta+1)=\beta-1\le-1/2\). Thus the expanding reaction is already strict off the diagonal. The contracting one can vanish at a double argument, which explains the role of the gradient signs in Corollary~\ref{gau:strong}.}

\clearpage
\CFwhere{5\enspace / \enspace Reduction to a plane}
\compacttext
\subsection{Reduction of the gradient inequalities}

For distinct $x_i,x_j$ we have
\[
 S[i,j]=-\beta S z_i z_j,\qquad
 u[i,j]=-K_x^h z_i z_j\left(hf-\frac{z_iU_i-z_jU_j}{z_i-z_j}\right).
\]
In each summand of $E^{S,u}/(2\beta S\,K_x^h z_1z_2z_3)$ this leaves
$U_k-(z_iU_i-z_jU_j)/(z_i-z_j)$. Consequently the quantity to be
tested for nonnegativity is
\begin{equation}\label{gau:mixed}
 L_E=-\frac{E^{S,u}}{2\beta S\,K_x^h z_1z_2z_3}
      =\sum_{i<j}\frac{z_iU_i-z_jU_j}{z_i-z_j}-2f.
\end{equation}

For $v\in\R^3$ set $\eta_i=z_iv_i$ and $\ell=\sum_i\eta_i$.
Along $x+\varepsilon v$ the first two derivatives of $z_i$ at
$\varepsilon=0$ are $-z_i\eta_i$ and $2z_i\eta_i^2$.
The critical equation is $\mathbf{b}\cdot\eta=0$ for the column
$\mathbf{b}=(b_1,b_2,b_3)^\top$, equivalently $\sum U_i\eta_i=hf\ell$.
Differentiation gives
\begin{align*}
 \frac{D^2 S[v,v]}{S}
 &=\beta^2\ell^2-\beta\sum_i\eta_i^2,\\
 \frac{D^2 u[v,v]}{K_x^h}
 &=h^2 f\ell^2-2h\ell\sum_i U_i\eta_i
       +\sum_i(2U_i-hf)\eta_i^2+\eta^\top B\eta\\
 &=-h^2 f\ell^2+\sum_i(2U_i-hf)\eta_i^2+\eta^\top B\eta
       \qquad (\mathbf{b}\cdot\eta=0).
\end{align*}
Define $D_{ik}=z_k(U_i-U_k)/(z_i-z_k)$ for $i\ne k$ and $D_{kk}=0$.
For $i\ne k$, the divided-difference term is
\[
 \frac{-4(S_i u_k-S_k u_i)v_i^2}{K_x^h S_k(x_i-x_k)}
       =4D_{ik}\eta_i^2.
\]
Combining the three contributions gives, for $\mathbf{b}\cdot\eta=0$,
\begin{align}
 -\frac{2G_k^{S,u}(v)}{K_x^h S_k}&=\eta^\top \mathsf M_k\eta,\label{gau:block}\\
 \mathsf M_k&=2B+(hU_k-3h^2 f)\one\one^\top
     +\diag_i(4U_i-2U_k+4D_{ik}).\nonumber
\end{align}
All quotients with two equal arguments are taken by continuity.

For example, if one retains only $f_0$, take $z=(1,r,r)$ and
$\eta=(0,1,-1)^\top$. This is a critical direction by symmetry.
Then $U_2=U_3=-6r(1-r)$, $D_{32}=6r(4r-1)$ and
$\eta^\top B\eta=36r^2$. Thus
\[
 \eta^\top \mathsf M_2\eta=72r^2+4U_2+4D_{32}=48r(4r-1)<0
            \qquad(0<r<1/4).
\]
This failure of the uncorrected function persists for every
$\beta$ in the theorem. The correction in~\eqref{gau:shape}
contributes to the transverse Hessian at this double value.

\clearpage
\CFwhere{5\enspace / \enspace The Gauss certificate}
\normaltext
\subsection{The finite sign certificate}\label{gau:cert}

At a nondiagonal triple the first derivative signs will imply $\mathbf{b}\ne0$.
Define
\[
 \mathcal T_k=|\mathbf{b}|^2\tr \mathsf M_k-\mathbf{b}^\top \mathsf M_k \mathbf{b},\qquad
 \mathcal Z_k=\mathbf{b}^\top\adj(\mathsf M_k)\mathbf{b}
     =-\det\begin{pmatrix}\mathsf M_k&\mathbf{b}\\ \mathbf{b}^\top&0\end{pmatrix}.
\]
In an orthonormal basis with last vector $\mathbf{b}/|\mathbf{b}|$, these quantities
divided by $|\mathbf{b}|^2$ are the trace and determinant of the leading
two-by-two block. Their strict positivity proves positive definiteness
on $\mathbf{b}^\perp$.

\begin{CFlemma}{\hyperref[cf:proof:23]{Polynomial certificate}}\label{gau:bern}\label{cf:item:23}
\CFhyp{Use the Gauss profile of \CFuse{gau:exist}{Theorem~\ref*{gau:exist}} with $h=2\beta$ and scale the largest $z_i$ to one.}
\CFcon On $z=(1,r,rt)$, $0<r,t\le1$, $2/3\le h\le1$, one has $L_E\ge12$.
For $(r,t)\ne(1,1)$ the eight quantities
\[
             -b_1,\ b_3,\ \mathcal T_1,\ \mathcal T_2,\ \mathcal T_3,\ \mathcal Z_1,\ \mathcal Z_2,\ \mathcal Z_3
\]
are strictly positive.
\end{CFlemma}

\route{Proof of Lemma~\ref{gau:bern}}{We clear positive denominators and separate the dependence on \(h\) using Bernstein coefficients. Reserved positive terms enforce strictness away from the diagonal, including the two double-curvature edges. \jump{app:gauss}{Appendix C} gives the construction and the finite sign check.}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:22}
\CFproofhead{cf:item:22}{Theorem~\ref*{cf:item:22}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:gauss:210}
The same profile works for both signs of the speed. For the gradient inequalities we use \CFuse{gau:bern}{the sign certificate} in \CFprog{5}, which includes the endpoint.
\begingroup
By homogeneity we may take $z=(1,r,rt)$ throughout the ordered chamber.
Lemma~\ref{gau:bern} gives $u_1<0<u_3$ off the diagonal and the
strict mixed sign by~\eqref{gau:mixed}. The plane trace and determinant
give the strict block signs by~\eqref{gau:block}. At a triple
coincidence $Du=0$ and $D^2u$ is positive semidefinite by minimality.
There each divided-difference contribution to $G_k$ is nonpositive, since
it is $2(u_k S[i,k]-S_k u[i,k])v_i^2$ with $u_k=0$ and
$u[i,k]=D^2u[e_i-e_k,e_i-e_k]/2\ge0$.
Thus the block is nonpositive on the entire space there.
Equations~\eqref{gau:reactp} and~\eqref{gau:reactm} complete the tests.
The reciprocal change for expansion carries these signs over to the
original variables and reverses the order of the three arguments.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\clearpage
\CFwhere{5\enspace / \enspace Strict decay along the flow}
\compacttext
\begin{CFremark}{A second coefficient calculation}\label{cf:item:24}
\CFhyp{Use the integer coefficient table for the Gauss profile.}
\CFcon The auxiliary program \texttt{anc/gauss/independent.py} recomputes all
$10\,068$ power coefficients, using second-order jets of the
unrestricted formula instead of the reduced Hessian, followed by
integer interpolation at $1\le r\le29$, $1\le t\le49$. These bounds
are one more than the maximum degrees. The same branch is used
throughout this interpolation, even at points outside the chamber.
The arrays agree coefficient by coefficient with the first program.
For a rectangle side $[a/q,b/q]$ the second check substitutes
$(a+bv)/(q(1+v))$, multiplies by $(q(1+v))^n$ in degree $n$ and
checks the ordinary coefficients, with the reserved terms removed.
The additional script \texttt{crosscheck\_all.py} tests the identities
at rational triples, including both double-value interfaces.
The scripts denote $h=2\beta=2s/3$ by \texttt{p}. In the last script \texttt{alpha} denotes $\beta$.
\end{CFremark}

\subsection{Consequences and a stronger contracting obstruction}

\begin{CFcorollary}{\hyperref[cf:proof:25]{Spread control and strict decay}}\label{gau:strong}\label{cf:item:25}
\CFhyp{Use the profile $w$ of \CFuse{gau:exist}{the Gauss construction} and its positive speed magnitude $S$.}
\CFcon Along either smooth closed strictly convex flow of
Theorem~\ref{gau:exist}, set $W(\tau)=\max_{\Sigma_\tau}w$. Then
\[
 S\Delta\le\sqrt{2W(0)/9}.
\]
Here $\Delta$ is the spread of the principal radii in contraction and
of the principal curvatures in expansion. If $\tau_2>\tau_1$ and $W(\tau_1)>0$,
then $W(\tau_2)<W(\tau_1)$.
\end{CFcorollary}

\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:25}
\CFproofhead{cf:item:25}{Corollary~\ref*{cf:item:25}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:gauss:258}
To pass from the spherical test to the spread we compare their size on the normalized shape domain.
\begingroup
The weak maximum principle and~\eqref{gau:spread} prove the estimate.
In expansion strict decrease follows from~\eqref{gau:reactm} and the
strict reaction bound at every positive maximum. For contraction,
suppose $W$ is a positive constant on a time interval. Choose an
interior time and a point attaining that constant. On a smaller
space-time cylinder about the point we have $w>0$.
All the strict gradient signs hold there. More explicitly, on the
subspace of symmetric three-tensors giving $\nabla w=0$, the gradient
form is negative definite. The map from arbitrary symmetric
three-tensors to $\nabla w$ has rank three, since each component is
the scalar product of $Dw\ne0$ with one independent triple of entries.
By continuity and compactness on a smaller closed cylinder there are
$c,C>0$ such that
\[
  (\partial_\tau-\dot F^{ij}\nabla_i\nabla_j)w
       \le -c|\nabla h_\Sigma|^2+C|\nabla w|^2 ,
\]
where $h_\Sigma$ denotes the second fundamental form. Indeed, project a tensor
orthogonally onto the kernel of this map. The complementary part is
bounded by a constant times $|\nabla w|$, and the cross term is
absorbed by half of the uniform negative bound on the kernel.
Move $C\langle\nabla w,\nabla w\rangle$ to the left as a drift.
The strong maximum principle forces $w$ to be constant on an open
backward subcylinder, so $\nabla h_\Sigma=0$ there. A parallel shape
operator commutes with every curvature endomorphism. The Gauss
equation in principal directions then gives
$\lambda_i\lambda_j(\lambda_i-\lambda_j)=0$ for every pair.
Strict convexity implies an umbilic, contradicting $w>0$.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\CFturn
\CFwhere{5\enspace / \enspace Dropping derivative signs}
\compacttext
\begin{CFproposition}{\hyperref[cf:proof:26]{Exclusion without extremal derivative signs}}\label{gau:exclude}\label{cf:item:26}
\CFhyp{Take $K$ to be the product of three positive curvatures and test the entire octant.}
\CFcon For $K^\alpha$ with $\alpha>0$, the classification $1/3<\alpha\le1/2$
is unchanged even if the extremal derivative signs are omitted from
the MPF test.
\end{CFproposition}

\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:26}
\CFproofhead{cf:item:26}{Proposition~\ref*{cf:item:26}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:gauss:298}
The reaction and the remaining gradient inequalities already impose a restriction on the contracting degree.
\begingroup
Assume the remaining conditions, including homogeneity of degree
$d>0$. On $x=(r,r,1)$, $0<r<1$, put
\[
 \Lambda=\sigma-1=3\alpha-1,\qquad A=\alpha(1-r)+r,\qquad B=d\,u>0 .
\]
Since $\sum x_i^2u_i=rB+(1-r)u_3$, the reaction inequality becomes
\[
 0\ge C_+/S=AB-\Lambda(1-r)u_3 .
\]
If $\Lambda=0$ this is impossible. If $\Lambda<0$ it forces $u_3<0$ for every
$r$, and by homogeneity $\partial_r u(1,1,r)<0$ for $r>1$. This
contradicts positivity and $u(1,1,1)=0$.

For $\alpha>1/2$ we have $u_3>0$. Set $q=1-B/u_3=-2ru_1/u_3$
and $q_0=1/\alpha-2$. The reaction inequality gives
\[
 q<1,\qquad q-q_0\ge \Lambda/\alpha-\Lambda(1-r)/A
                  =\frac{\Lambda r}{\alpha A}>0 .
\]
In particular $q>-2$. Along the critical direction $v=(r,r,q)$
one has $D^2u[v,v]/u_3=(1-q)(q-rq')$. This follows by differentiating
$Du\cdot v=0$ along the curve of triples and using
$v=qx+(1-q)r(1,1,0)$ and $D^2u[x,v]=0$.
Furthermore $D^2 S[v,v]/S_3=\alpha(2+q)^2-2-q^2$.
The divided-difference contribution to $G_3^{S,u}/(S_3u_3)$ is
$-2r(2+q)/(1-r)$. After division by $2+q$ the inequality reads
\begin{equation}\label{gau:ode}
 r\frac{1-q}{2+q}q'+\alpha(q-q_0)\le \frac{2r}{1-r}.
\end{equation}
Let $Y=\int_{q_0}^q (1-y)/(2+y)\,\dd y$ and $\kappa=\alpha/\Lambda$.
The integrand decreases from $\Lambda$ to zero on $[q_0,1]$, so that
$0<Y\le \Lambda(q-q_0)$ and $rY'+\kappa Y\le2r/(1-r)$.
Multiplying by $r^{\kappa-1}$ and using boundedness at zero yields
\[
 Y(r)\le r^{-\kappa}\int_0^r\frac{2t^\kappa}{1-t}\,\dd t
       \le\frac{2r}{(1+\kappa)(1-r)} .
\]
Thus $q\to q_0$ and $Y/(q-q_0)\to \Lambda$. Combining this with the reaction
lower bound gives
\[
 \frac{\Lambda^2}{\alpha^2}\le\liminf_{r\downarrow0}\frac{Y}{r}
 \le\limsup_{r\downarrow0}\frac{Y}{r}
 \le\frac{2\Lambda}{\Lambda+\alpha}.
\]
This requires $(2\alpha-1)(5\alpha-1)\le0$, a contradiction.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\clearpage
\CFwhere{5\enspace / \enspace The cubic obstruction for Gauss curvature}
\normaltext
\begin{CFremark}{A short obstruction for $K$}\label{cf:item:27}
\CFhyp{Use $K$ as contracting speed and impose the two extremal derivative signs.}
\CFcon Under the original derivative signs, the single gradient block
$G_3$ on $3/20\le r\le1/5$ suffices for $\alpha=1$.
Indeed, $0<q<1$, and~\eqref{gau:ode} with $q_0=-1$ gives
$(\Phi(q(r)))'\le-1/r$ there, where
\[
 \Phi(q)=\log\frac{4(1+2q)}{(2+q)^2},
 \qquad \Phi'(q)=\frac{1-q}{(2+q)(q+1/2)} .
\]
Integration requires a drop of at least $\log(4/3)$, while both
values lie strictly between $\Phi(0)=0$ and $\Phi(1)=\log(4/3)$.
\end{CFremark}

\begin{CFremark}{The dimensional obstruction}\label{cf:item:28}
\CFhyp{Consider the product speed in dimension $n$ and its restriction to a two-value spectrum.}
\CFcon The upper obstruction has a dimension-independent derivation. For
$n\ge2$ curvatures, take $S=(\prod x_i)^\alpha$ and the analogues of
\eqref{def:C} and \eqref{def:G}, with sums over $n$ indices. Write
$k=n-1$ and take $y=(r,\ldots,r,1)$. Now
$\Lambda=n\alpha-1$, $A=\alpha(1-r)+r$ and the same reaction formula holds
with $u_n$ in place of $u_3$. Thus $\Lambda\le0$ is again impossible.
If $\alpha>1/(n-1)$, set $q=-kr u_1/u_n$, $q_0=1/\alpha-k$.
The reaction gives $q<1$ and $q-q_0\ge \Lambda r/(\alpha A)$.
For $v=(r,\ldots,r,q)$ the Hessian ratios and the divided-difference
term after dividing by $S_n u_n$ are respectively
\[
 \frac{D^2 S[v,v]}{S_n}=\alpha(k+q)^2-k-q^2,\quad
 \frac{D^2 u[v,v]}{u_n}=(1-q)(q-rq'),\quad
 -\frac{2r(k+q)}{1-r}.
\]
Hence \eqref{gau:ode} holds with $2+q$ replaced by $k+q$.
The integrand $(1-y)/(k+y)$ still has value $\Lambda$ at $q_0$, and the
same integration gives $\Lambda^2/\alpha^2\le2\Lambda/(\Lambda+\alpha)$.
Equivalently $((n-1)\alpha-1)((n+2)\alpha-1)\le0$, a contradiction.
This necessary condition alone gives no construction in higher dimensions.
\end{CFremark}

\vfill\back{B}{Theorem B}

%% file: mixture.tex
\clearpage
\CFwhere{6\enspace / \enspace The scale-free variable}
\normaltext
\section{The limit of a one-variable profile}\label{sec:mixture}

The pure speeds in Theorem~\ref{D} lie on $\xi=1$ and $\xi=2$ since
$f_1=H$ and $f_2=|A|$. Mixing $H^2$ and $|A|^2$ generally
leaves the H\"older family. The sharp bound $\sigma_{\rm prof}$ applies
to profiles using $\mathcal P$ alone. Section~\ref{sec:rational} goes
further on both lines by using two independent curvature ratios.

\subsection{Elimination of the scale}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:4}
\CFproofhead{cf:item:4}{Theorem~\ref*{cf:item:4}}
A single scale-free coordinate allows both a construction and an obstruction. The latter must apply even when the profile is changed.
\CFplan{After reduction, Steps 2 and 3 prove sufficiency. Step 4 uses a separate obstruction.}{%
1 & the quadratic speed and homogeneity & \hyperref[cf:step:mixture:13]{Remove the scale}\\
2 & Step 1 and the matrix calculation in \CFprog{8} & \hyperref[cf:step:mixture:49]{Control the gradient}\\
3 & Steps 1 and 2 & \hyperref[cf:step:mixture:97]{Construct the test}\\
4 & Step 1 and a two-value spectrum & \hyperref[cf:step:mixture:130]{Bound every profile}\\
}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:mixture:13}
\CFstep{1}{Remove the scale}
The homogeneity of the quadratic speed separates scale from the product of the trace and the reciprocal trace.
For the quadratic mixture set
\[
 \mathsf{W}=\gamma I+\eta\one\one^\T,\quad
 Q=\lambda^\T \mathsf{W}\lambda,\quad \boldsymbol{\beta}=\mathsf{W}\lambda,\quad
 F=Q^{\sigma/2},\quad \mu=\sigma Q^{\sigma/2-1},\quad q=\sigma-1 .
\]
Then $DF=\mu\boldsymbol{\beta}$ and
$D^2F=\mu(\mathsf{W}+(\sigma-2)\boldsymbol{\beta}\boldsymbol{\beta}^\T/Q)$.
By Proposition~\ref{pr:weak} we can assume $q>0$.
Away from umbilics, take
\[
 \mathcal P=H\sum_i1/\lambda_i,\qquad h=f(\mathcal P)/H,\qquad u=Fh .
\]
Here $\mathcal P>9$ and $u>0$, so $w=u^\ell$ and $u$ have the same sign tests.
Put $\rho=|A|^2/H^2$. The terms involving $DF$ in \eqref{def:C} cancel.
Indeed $\sum\lambda_i^2\mathcal P_i=H(\mathcal P\rho-3)$, whence
\[
 C^{F,u}/(qF^2)=-\sum_i\lambda_i^2 h_i
       =(3-\mathcal P\rho)f'+\rho f.
\]
We have $\mathcal P\rho>3$, and every $\mathcal P>9$ occurs along $(r,1,1)$ for
$0<r<1$. Thus $C\le0$ forces $f'>0$. Define
\[
 \Delta=f/f',\qquad N=\mathcal P-\Delta,\qquad J=\Delta N'.
\]
The reaction test becomes $N\rho\ge3$. Differentiation gives
\begin{equation}\label{mix:first}
 \frac{h_i}{f'}=d_i=\frac N{H^2}-\frac1{\lambda_i^2},
 \qquad
 \frac{u_i}{Ff'}=d_i+\frac{\sigma\Delta\beta_i}{HQ}.
\end{equation}

\clearpage
\CFwhere{6\enspace / \enspace The full quadratic form}
\compacttext
\subsection{The full quadratic form}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:mixture:49}
\CFstep{2}{Control the gradient}
The matrix calculation in \CFprog{8} retains every critical direction. We test its sign by principal minors.
By permutation and scaling, for any of the three blocks we can take
$\lambda=(a,b,1)$ and test $G_3$. Here $a,b>0$ are unordered.
Set $\Lambda=\diag(\lambda)$ and $\widehat v=\Lambda v$. Put
\[
 \vartheta=\frac{\sum_i \widehat v_i}H,\qquad Z=\frac{\sigma\boldsymbol{\beta}\cdot \widehat v}Q .
\]
The critical plane and the differential of $\mathcal P$ on it are
\[
 \sum_i v_i/\lambda_i=(N\vartheta+\Delta Z)/H,\qquad D\mathcal P[\widehat v]=\Delta(\vartheta-Z).
\]
Using $N'=ff''/(f')^2$ and differentiating \eqref{mix:first} gives
\[
 D^2h[\widehat v,\widehat v]/f'=2\sum_i v_i^2/\lambda_i-2N\vartheta^2/H+J(\vartheta-Z)^2/H .
\]
In fact the derivative of $f'$ contributes
$-N'\Delta Z(\vartheta-Z)/H$ and that of $N$ contributes $N'\Delta\vartheta(\vartheta-Z)/H$.
Since $Dh[\widehat v]=-hZ$, the Hessian part of $G_3$ reduces to
$Fh_3D^2F[\widehat v,\widehat v]-FF_3(D^2h[\widehat v,\widehat v]-2hZ^2)$.
The identity
\[
 \frac{\lambda_i^2(\beta_3 d_i-\beta_i d_3)}{\lambda_i-1}
   =\beta_i(1+\lambda_i)+\gamma-\gamma N\lambda_i^2/H^2
\]
extends to $\lambda_i=1$. Substituting and completing squares gives,
on the critical plane,
\begin{align}
 -\frac{G_3^{F,u}(\widehat v)}{F \mu f'}=\mathcal B(v)
  &=\left(1-\frac{N}{H^2}\right)
   \left(\widehat v^\T \mathsf{W} \widehat v+(\sigma-2)\frac{(\boldsymbol{\beta}\cdot \widehat v)^2}Q\right)\nonumber\\
  &\quad+\beta_3\left(2\sum_i\frac{(v_i-Z)^2}{\lambda_i}
                    +\frac{J-2N}H(\vartheta-Z)^2\right)\nonumber\\
  &\quad+2\sum_{i=1,2}\left(\beta_i(1+\lambda_i)+\gamma
                  -\gamma N\lambda_i^2/H^2\right)v_i^2 .\label{mix:B}
\end{align}
The right side defines an extension to all of $\R^3$.
For the mixed coefficient, the contributions from $h\,DF$ cancel
against those from $h F[i,j]$ and $F[i,j]=\mu\gamma$. Thus
\begin{equation}\label{mix:E}
 -\frac{E^{F,u}}{2F\mu f'}=
  \sum_{i<j}\frac{\beta_k(\lambda_i+\lambda_j)}{\lambda_i^2\lambda_j^2}
       +\gamma\left(\sum_i\frac1{\lambda_i^2}-\frac{3N}{H^2}\right),
 \quad k\notin\{i,j\}.
\end{equation}

\clearpage
\CFwhere{6\enspace / \enspace Sufficiency for the scalar profile}
\normaltext
\subsection{Construction up to the threshold}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:mixture:97}
\CFstep{3}{Construct the test}
We now choose the profile so that it satisfies the constraints up to and including the threshold.
Let $q_*=\sigma_{\rm prof}-1=(3+\sqrt{105})/12$ and $0<q\le q_*$. For
$f=\mathcal P^{1/3}(\mathcal P-9)^{2/3}$,
\[
 N=\frac{6\mathcal P}{\mathcal P-3},\qquad \Delta=\frac{\mathcal P(\mathcal P-9)}{\mathcal P-3},\qquad
 J=-\frac{18\mathcal P(\mathcal P-9)}{(\mathcal P-3)^3}.
\]
The function $w=u^3$ is smooth even at the diagonal, nonnegative,
of degree $3q$ and zero precisely at umbilics. For $\pi_i=\lambda_i/H$
expand using $\sum \pi_i=1$ to find
\[
 [(2\rho-1)\mathcal P+3]\pi_1\pi_2\pi_3=\sum_{i<j}\pi_i \pi_j(\pi_i-\pi_j)^2>0 .
\]
This gives $N\rho>3$. Since $N<9$, \eqref{mix:E} is positive on the
right by $\sum\lambda_i^{-2}\ge \mathcal P^2/(3H^2)$.

The weighted average of the $\beta_i$ with weights $\lambda_i/H$ is
$Q/H$. Thus at the largest curvature $H^2u_i/(Ff')$ is at least
$\mathcal P+q\Delta-H^2/\lambda_{\max}^2>0$. At the smallest it is at most
$\mathcal P+q\Delta-z^2$ for $z=H/\lambda_{\min}>3$. Holding $H$ and the minimum fixed, the sum
of the two remaining reciprocals is greatest if one of them also
corresponds to a minimum, by convexity. Hence
\[
 \mathcal P\le \mathcal P_0=2z+\frac z{z-2},\qquad
 \frac{z^2-\mathcal P_0}{\mathcal P_0-9}=\frac{z(z-1)}{2(z-3)}>2 .
\]
As $\Delta\le3(\mathcal P-9)/2$ and $q_*<4/3$, the required strict negative sign follows.

\route{Completing the construction}{It remains to test the quadratic form \eqref{mix:B}. The three leading principal minors are strictly positive. \jump{app:mix}{Appendix D} verifies this by expanding in \(a,b\) and the mixture parameter and controlling the quadratic dependence on \(q\) up to \(q_*\). Positive definiteness of the extension implies the required sign on the critical plane. At the diagonal the smooth function \(w\) satisfies condition (4) by minimality.}

\clearpage
\CFwhere{6\enspace / \enspace Necessity for every scalar profile}
\normaltext
\subsection{Necessity for every profile}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:mixture:130}
\CFstep{4}{Bound every profile}
Restrict to a spectrum with only two distinct entries. Every profile in the stated class must still obey the resulting inequality.
Fix any $f$ in Theorem~\ref{D}. Here $r\in(0,1)$ denotes a curvature ratio.
At $(r,1,1)$
the reaction gives
\[
 6<\frac{3(2+r)^2}{2+r^2}\le N(\mathcal P)<\mathcal P.
\]
This covers $\mathcal P>9$ since $\mathcal P=5+2(r+r^{-1})$.
At $(r,r,1)$ the value of $\mathcal P$ is unchanged. Set $v=(v_0,v_0,1)$,
$\omega=N/\mathcal P$. The critical equation reads
\[
 \frac{2v_0+r}{2+r}=\omega \vartheta+(1-\omega)Z,\qquad
 \vartheta=\frac{2rv_0+1}{2r+1},\qquad Z=\frac{\sigma(2r\beta_1v_0+\beta_3)}Q .
\]
On the right the coefficient of $v_0$ is $O(r)$ uniformly for
$0\le\omega\le1$. Thus for small $r$ the solution is unique and
$v_0=\omega+(1-\omega)\sigma+O(r)$, $\vartheta=1+O(r)$,
$Z=\sigma+O(r)$. Taking the weighted mean of $v_i$ with weights
$1/\lambda_i$ and subtracting it inside the squares gives
\begin{equation}\label{mix:var}
 2\sum_i\frac{(v_i-Z)^2}{\lambda_i}+\frac{J-2N}H(\vartheta-Z)^2
 =\frac{4(v_0-1)^2}{2+r}+\frac{\Delta}H\left(N'-\frac{2N}{\mathcal P}\right)(\vartheta-Z)^2 .
\end{equation}
In fact the mean differs from $Z$ by $\omega(\vartheta-Z)$ and the sum of
weights is $\mathcal P/H$.

If $N$ were unbounded at infinity, choose $a_j\to\infty$ with
$N(a_j)\to\infty$ and maximize $N(\mathcal P)/\mathcal P^2$ on $[a_j,\infty)$.
A maximum $\mathcal P_j$ exists since $N(\mathcal P)<\mathcal P$. There $N(\mathcal P_j)\ge N(a_j)$ and
$\mathcal P_jN'(\mathcal P_j)\le2N(\mathcal P_j)$, also at a left endpoint. By \eqref{mix:var}
the second line of \eqref{mix:B} is bounded above. So is the last line.
The bracket in the first line tends to $(\gamma+\eta)q>0$.
Its prefactor tends to $-\infty$, a contradiction.

Let $L_\infty=\limsup_{\mathcal P\to\infty}N(\mathcal P)\ge6$. Choose $a_j\to\infty$
realizing the limsup and maximize $N(\mathcal P)/\mathcal P^{1/j}$ on $[a_j,\infty)$.
Now $N(\mathcal P_j)\to L_\infty$ and $\mathcal P_j N'(\mathcal P_j)\le N(\mathcal P_j)/j$.
Since $\omega\to0$, $\Delta/\mathcal P\to1$ and $v_0\to\sigma$, the upper limit
of \eqref{mix:B} divided by $\gamma+\eta$ satisfies
\[
 0\le (1-L_\infty)q+(2-2L_\infty)q^2+4\sigma^2
   =4+3q-6q^2-(q+2q^2)(L_\infty-6).
\]
Thus $q\le q_*$, with $N(\mathcal P)\to6$ necessary at equality.
This proves Theorem~\ref{D}. The two branches share the coordinate $\mathcal P$.
A profile that distinguishes them can evade this obstruction.

\clearpage
\CFwhere{6\enspace / \enspace Two branches at a common value}
\normaltext
\begin{CFremark}{Why replacing nine by the squared dimension fails}\label{cf:item:29}
\CFhyp{Compare the reaction test for a profile of the trace times the reciprocal trace in dimension $n$.}
\CFcon For $n$ curvatures the reaction calculation replaces $3$ in
$N\rho\ge3$ by $n$. The formal choice
$f=\mathcal P^{1/3}(\mathcal P-n^2)^{2/3}$ gives $N=2n^2\mathcal P/(3\mathcal P-n^2)$.
On $(r,1,\ldots,1)$ as $r\downarrow0$, one has $\mathcal P\to\infty$ and
$|A|^2/H^2\to1/(n-1)$. Thus $N|A|^2/H^2\to2n^2/(3(n-1))<n$
for $n\ge4$. Even the reaction fails for this extension.
\end{CFremark}

\placefig{branch}{Two branches of curvature ratios give the same scalar coordinate and impose simultaneous restrictions.}{\textbf{The restriction imposed by one scalar coordinate.}\enspace The reaction forces $N$ above the dashed curve on $(r,1,1)$.
The gradient test at the same $\mathcal P$ on $(r,r,1)$ forces
$4+3q-6q^2\ge0$. This is a restriction on the profile class. \CFprog{19}}{fig:branch}

\route{The cost of one coordinate}{Both \((1,1,5)\) and \((5,5,1)\) give \(\mathcal P=77/5\). A single function of \(\mathcal P\) must assign the same value and derivatives there. In the next construction the correction can depend on the full normalized triple.}

\vfill\back{D}{Theorem D}

%% file: rational.tex
\clearpage
\CFwhere{7\enspace / \enspace Six dual pairs}
\normaltext
\section{One rational correction for six orders}\label{sec:rational}

Each vertical bar in Figure~\ref{fig:cert} at $m=1,\ldots,6$ has a dual
bar at $-m$ (some lie outside the frame). All twelve use the same
rational correction. With $x_i=\lambda_i^\delta$ put
\[
 H_x=\sum_i x_i,\quad e_2(x)=\sum_{i<j}x_ix_j,\quad K_x=x_1x_2x_3,\quad
 \mathcal U_j=\sum_i x_i^j .
\]
Let $\mathfrak m_{ijk}$ be the sum of the \emph{distinct} monomials obtained
by permuting the exponents in $x_1^i x_2^j x_3^k$.
Define
\begin{equation}\label{rat:profile}
 Q=10^4 H_x \mathcal U_9,\qquad P=\sum_{ijk}d_{ijk}\mathfrak m_{ijk},
 \qquad \Psi{}=\sum_i\frac1{x_i}-\frac PQ,
\end{equation}
where the sum uses exactly the twelve triples listed below.
\begin{center}
\begin{tabular}{cr@{\qquad}cr@{\qquad}cr}
\toprule
$ijk$&$d_{ijk}$&$ijk$&$d_{ijk}$&$ijk$&$d_{ijk}$\\\midrule
900&$39\,248$&630&$115\,446$&522&$-2\,563\,460$\\
810&$45\,658$&621&$444\,473$&441&$-1\,451\,735$\\
720&$-76\,933$&540&$-62\,956$&432&$2\,275\,102$\\
711&$-191\,535$&531&$448\,796$&333&$-6\,365\,070$\\\bottomrule
\end{tabular}
\end{center}

\begin{CFtheorem}{\hyperref[cf:proof:30]{A rational MPF at six pairs of orders}}\label{rat:thm}\label{cf:item:30}
\CFhyp{Take $x_i=\lambda_i$ for contraction and $x_i=1/\lambda_i$ for expansion. Test the positive power $(\sum_i x_i^m)^{s/m}$ with the respective speed sign and the rational correction in \eqref{rat:profile}. Let $m\in\{1,2,3,4,5,6\}$ and
\[
  1<s\le \underline s_m,\qquad \underline s_1=\frac72,\qquad
  \underline s_2=\underline s_3=\underline s_4=\underline s_5=\underline s_6=\frac{43}{10}.
\]
Put $S=M_m(x)^s$ and $u=S\Psi$.}
\CFcon $w(\lambda)=u(x)$ is a global MPF
both for $(\xi,\sigma)=(m,s)$ in contraction and for
$(\xi,\sigma)=(-m,-s)$ in expansion. Away from the diagonal the reaction
and mixed coefficient are strictly negative and the three quadratic
forms are negative definite on their critical planes.
\end{CFtheorem}

We give a computer-assisted proof by exact integer arithmetic. The
positive constant $3^{-s/m}$ in $S$ can be retained or dropped throughout.
The key point in passing from a finite calculation to an interval is that
the two plane tests have degree at most two in $s$, despite the dependence
of the plane itself on $s$.

\clearpage
\CFwhere{7\enspace / \enspace Both reactions}
\compacttext
\subsection{The profile and the two reactions}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:30}
\CFproofhead{cf:item:30}{Theorem~\ref*{cf:item:30}}
To cover the six dual pairs, separate the reaction calculation from the critical-plane inequalities. Both end in a finite sign test.
\CFplan{The reaction and tangent calculations start separately. Read both before using the triangle certificate.}{%
1 & the rational profile and the two choices of sign & \hyperref[cf:step:rational:55]{Normalize}\\
2 & the profile derivatives and tangency & \hyperref[cf:step:rational:107]{Eliminate the scale}\\
3 & Step 2 and quadratic dependence & \hyperref[cf:step:rational:163]{Reduce the planes}\\
4 & Steps 1--3 and the certificate in \CFprog{9} & \hyperref[cf:step:rational:225]{Close the six cases}\\
}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:rational:55}
\CFstep{1}{Normalize}
The same shape variables serve the two speeds. We keep the sign of the degree explicit in the reaction inequalities.
We first work with any symmetric homogeneous $P,Q$ of consecutive
degrees, $\deg Q=\deg P+1$, with $Q>0$. Put
\[
 N=e_2(x)Q-K_xP,\qquad \den{}=K_xQ,\qquad \Psi{}=\frac{N}{\den},\qquad
 \mathcal D=\sum_i x_i^2\partial_i .
\]
The two polynomials
\begin{equation}\label{rat:BC}
 B_0=9Q-H_xP,\qquad C_0=P\mathcal D Q-Q\mathcal D P-3Q^2
\end{equation}
have direct interpretations. In fact
\begin{align}
 H_x\Psi{}&=H_x\sum_i\frac1{x_i}-9+\frac{B_0}{Q}
     =\sum_{i<j}\frac{(x_i-x_j)^2}{x_ix_j}+\frac{B_0}{Q},
     \label{rat:coercive}\\
 \mathcal D \Psi{}&=-3-\frac{Q\mathcal D P-P\mathcal D Q}{Q^2}
               =\frac{C_0}{Q^2}.\nonumber
\end{align}
For \eqref{rat:profile}, direct substitution gives $P(\one)=270\,000$ and $Q(\one)=90\,000$, so $B_0$ vanishes there.
The positivity checks for $B_0,C_0$ off the diagonal appear below.
In particular $u$ vanishes exactly at umbilics, and its degree in $x$
is $d=s-1>0$. In the original curvatures its degree is $s-1$ or $1-s$,
as required.

For contraction the two terms containing $\mathcal D S$ cancel,
\[
 C_+=(s-1)u\mathcal D S-(s-1)S\mathcal D u
       =-(s-1)S^2\frac{C_0}{Q^2}.
\]
For the remaining tests abbreviate the power sum by $T$ and put
\begin{equation}\label{rat:grad}
 T=\mathcal U_m,\qquad y_i=x_i^{m-1},\qquad
 g_i=\den{}N_i-N\den{}_i,\qquad B_i=Tg_i+sN\den y_i .
\end{equation}
We use $B$ for the column with components $B_1,B_2,B_3$.
Since $S_i=sSy_i/T$ and $\Psi{}_i=g_i/\den{}^2$, we obtain
\begin{align}
 Du&=\frac{S}{T\den{}^2}\,B, \label{rat:plane}\\
 C_-&=-(s-1)u\sum_i S_i+(s+1)S\sum_i u_i
     =\frac{S^2}{T\den{}^2}
          \left(2sN\den{}\sum_i y_i+(s+1)T\sum_i g_i\right).\label{rat:minus}
\end{align}
Denote the negative of the parenthesis by $C_1(s)$. Thus $-B_1,B_3,C_1$
are the three affine polynomials to be tested on $x_1\le x_2\le x_3$.
In the reciprocal case sorting the radii reverses the order of the
curvatures, and the negative derivative of inversion reverses the
derivative signs.

\CFturn
\CFwhere{7\enspace / \enspace The gradient matrices}
\compacttext
\subsection{Clearing denominators on the critical plane}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:rational:107}
\CFstep{2}{Eliminate the scale}
The tangency constraint removes one direction. Homogeneity then lets us clear the common positive power of scale.
For distinct indices put
\[
 J_{ij}=\frac{g_i-g_j}{x_i-x_j},\qquad
 Y_{ij}=\frac{y_i-y_j}{x_i-x_j},\qquad
 \mathsf A_{ij}=\den{}N_{ij}-N\den{}_{ij},
\]
where $\mathsf A_{ii}$ is defined by the same derivative formula.
Both quotients are polynomials by permutation symmetry and the integer
order assumption. These polynomials also give the values at repeated
arguments. When $m=1$, set $Y_{ij}=0$. In the mixed coefficient the terms
involving $\Psi{}$ without any derivative cancel. With $k$ the remaining
index in each summand, this gives
\begin{equation}\label{rat:E}
 -E^{S,u}=\frac{2sS^2}{T\den{}^2}\,E_0,\qquad
 E_0=\sum_{i<j}(y_kJ_{ij}-g_kY_{ij}).
\end{equation}

Fix $k$. For $v\perp B$ we claim
\begin{equation}\label{rat:M}
 -G_k^{S,u}(v)=\frac{sS^2}{T^2\den{}^2}\,v^\top \mathsf M_k v
\end{equation}
with the following symmetric polynomial matrix,
\begin{align}
 \mathsf M_{k,ij}={}&T y_k \mathsf A_{ij}
      +s y_k \den{}(y_i N_j+y_j N_i)-(s-m)g_k y_i y_j \nonumber\\
 &-\delta_{ij} T(m-1)x_i^{m-2}g_k
     +2\delta_{ij}\mathbf1_{\{i\ne k\}}T(y_k J_{ik}-g_k Y_{ik}).
 \label{rat:entries}
\end{align}
The first term in the second line is set to zero for $m=1$.
The last parenthesis is only evaluated for $i\ne k$.

To check the claim, write $f_v=Df\cdot v$, $f_{vv}=D^2f[v,v]$,
where $\den$ denotes the polynomial denominator. From $N=\den{}\Psi{}$ and $S=(T/3)^{s/m}$ we obtain
\begin{align*}
 \den{}^2 \Psi{}_{vv}&=v^\top\mathsf A v-2\den{}_v(g\cdot v)/\den{},\\
 S_{vv}&=\frac{sS}{T^2}\left((s-m)(y\cdot v)^2
            +T(m-1)\sum_i x_i^{m-2}v_i^2\right).
\end{align*}
The Hessian terms in $-G_k$ are
$SS_k \Psi{}_{vv}+2S_k S_v \Psi{}_v-S\Psi{}_k S_{vv}$.
After multiplication by $T^2\den{}^2/(sS^2)$ their terms containing $\den{}_v$
or $\Psi{}_v$ combine to
\[
 -2T y_k \den{}_v(g\cdot v)/\den{}+2s y_k(y\cdot v)(g\cdot v)
      =2s y_k\den{}(y\cdot v)N_v .
\]
Here the first summand uses $Tg\cdot v=-sN\den{}(y\cdot v)$ and the second
uses $g\cdot v=\den{}N_v-N\den{}_v$. The divided differences contribute
$2T(y_kJ_{ik}-g_kY_{ik})v_i^2$ for $i\ne k$. This proves
\eqref{rat:M}--\eqref{rat:entries}.

\clearpage
\CFwhere{7\enspace / \enspace A direction and a determinant}
\normaltext
\subsection{Two scalar tests replace each family of planes}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:rational:163}
\CFstep{3}{Reduce the planes}
The remaining dependence is quadratic. Two scalar comparisons suffice to control the family of planes.
For $B_1<0<B_3$ let $v=(B_3,0,-B_1)^\top$ and write $\mathsf M=\mathsf M_k$.
The two tests are
\begin{equation}\label{rat:tests}
 U_k=v^\top\mathsf M v>0,\qquad
 \Delta_k=B^\top\adj(\mathsf M)B>0 .
\end{equation}
In an orthonormal basis ending in $B/|B|$, the last diagonal cofactor
is the determinant of the restriction to $B^\perp$. This cofactor equals
$\Delta_k/|B|^2$, even if the full matrix is singular, by continuity of
the cofactor formula. A positive determinant in two dimensions gives
eigenvalues of the same sign. The test on the nonzero vector $v$ gives
that sign.

Both polynomials in \eqref{rat:tests} have degree at most two in $s$.
Indeed $v$ is affine and $y\cdot v=T(y_1g_3-y_3g_1)$ is independent of
$s$. The $s$-coefficient of $\mathsf M$ is of the form
$y b^\top+b y^\top$, where $b=y_k\den{}DN-\tfrac12g_k y$.
Thus the form of this coefficient on $v$ is at most affine in $s$,
and $U_k$ has degree at most two. For the other
test use
\[
 -\Delta_k=\det\begin{pmatrix}\mathsf M&B\\B^\top&0\end{pmatrix}.
\]
In an orthonormal frame in the first three coordinates starting with
$y/|y|$, only the first row and first column of the bordered matrix
depend on $s$. No product in its determinant uses more than two such
entries.

Set $s=1+t(\underline s_m-1)$. For any of these quadratic tests let
$A(t)$ denote its value. The exact interpolation identity
\begin{equation}\label{rat:bern}
 A(t)=(1-t)^2 A(0)+t(1-t)\big(4A(1/2)-A(0)-A(1)\big)+t^2A(1)
\end{equation}
reduces positivity for the full interval to three sufficient sign checks.
The endpoint $s=1$ participates in interpolation only. At $s=1$ the
rational construction has degree zero and cannot be an MPF of the
required degree.

\route{Why three samples suffice here}{A quadratic in \(t\) is fixed by its values at \(0\), \(1/2\) and \(1\). If its middle Bernstein weight is written as \(2t(1-t)b\), evaluation at the midpoint gives
\[
 4A(1/2)=A(0)+2b+A(1).
\]
We check \(2b>0\) together with the endpoint coefficients. Three positive sample values by themselves would not suffice.}

\clearpage
\CFwhere{7\enspace / \enspace The sign test on the triangle}
\normaltext
\subsection{An exact certificate on a closed triangle}\label{gapvars}
\begin{CFlemma}{\hyperref[cf:proof:31]{The 27 polynomial signs for each order}}\label{rat:certificate}\label{cf:item:31}
\CFhyp{Use ordered positive curvature or radius ratios on the normalized triangle. Take the six orders of \CFuse{rat:thm}{the rational construction}.}
\CFcon For the $P,Q$ in \eqref{rat:profile} and each $m$ in
Theorem~\ref{rat:thm}, the following $27$ polynomials are strictly positive
on $0<x_1\le x_2\le x_3$ away from $x_1=x_3$.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item $B_0,C_0,E_0$.
 \item $-B_1,B_3,C_1$ at $s=1,\underline s_m$.
 \item The three coefficients in \eqref{rat:bern} for each of $U_k,\Delta_k$
 for $k=1,2,3$.
\end{enumerate}
\end{CFlemma}

\route{Proof of Lemma~\ref{rat:certificate}}{The gaps \(X=x_1\), \(Y=x_2-x_1\) and \(Z=x_3-x_2\) are nonnegative. Fix their sum to one. On each subtriangle a coefficient test gives nonnegativity. Testing the supports of the barycentric coordinates supplies strict positivity on every required face. See \jump{app:triangle}{Appendix E} for the integer calculation and all subdivision counts.}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:rational:225}
\CFstep{4}{Close the six cases}
The certificate in \CFprog{9} applies the same checks to both directions at each of the six orders.
\begingroup
Lemma~\ref{rat:certificate} and interpolation give the signs in
\eqref{rat:coercive}--\eqref{rat:tests}. The reciprocal change of variables
preserves the signs of the gradient tests. The two reactions were checked
separately. At a positive diagonal triple, $Du=0$ and $D^2u$ is
positive semidefinite by minimality. Also $u[i,j]\ge0$ there by the
second derivative in direction $\mathbf e_i-\mathbf e_j$. The reaction is zero, the
mixed coefficient is nonpositive and every $G_k$ is nonpositive on the
whole space. Permutation symmetry finishes the proof. This proves the existence assertions of \jump{C}{Theorem C}. For the obstruction at order one, see Proposition~\ref{pr:upper}.
\unskip\nobreak\hfill\(\square\)\par\endgroup

The certificate yields a useful geometric bound at once. If
$W$ bounds $u(x)$ and $x_1\le x_2\le x_3$, then \eqref{rat:coercive}
and $M_m\ge H_x/3$ give
\begin{equation}\label{rat:ratio}
 4\sinh^2\!\left(\tfrac12\log(x_3/x_1)\right)
   =\frac{(x_3-x_1)^2}{x_1x_3}
   \le \frac{H_x W}{S}\le \frac{3^s W}{H_x^{s-1}} .
\end{equation}
The sums $H_x$ here are sums of curvatures in contraction and of radii in
expansion. The inequality makes no assertion about the lifetime of the flow.

\clearpage
\CFwhere{7\enspace / \enspace How subdivision certifies a sign}
\normaltext
\subhead{Why the edge of a cell matters}
A homogeneous polynomial with nonnegative coefficients is nonnegative on the positive octant and its closure. On a face, every monomial involving a missing coordinate vanishes. The proof therefore needs a surviving positive monomial for each face that meets the domain.
\[
 X+Y+Z=1,\qquad X>0,\qquad Y+Z>0 .
\]
For example, on \(Y=0\) with \(X,Z>0\), a term \(X^i Z^j\) with positive coefficient survives. This edge represents two equal curvatures, so omitting it would weaken the global assertion.
\placefig{triangles}{The subdivisions for determinant tests refine only selected parts of the simplex. Each terminal count includes all accepted cells.}{\textbf{Subdividing the ordered simplex.}\enspace The columns compare $\Delta_2$ and $\Delta_3$ at the upper endpoint.
The short profile of Section~\ref{sec:small} is shown for comparison.
Vertices are $X,Y,Z$ in gap coordinates. Darker shading indicates
deeper bisection. The counts include every terminal triangle. \CFprog{19}}{fig:triangles}

\route{How to read the counts}{Bisecting a triangle replaces it with two triangles of half the area. A leaf at depth \(h\) represents a fraction \(2^{-h}\) of the root. The program checks that the sum of these fractions is one, in addition to the sign checks on every leaf. The leaves certify a polynomial inequality on sets of points, including edges. The grid in Section~\ref{sec:explore} checks individual triples only.}

\vfill\back{rat:certificate}{the certificate}

%% file: small.tex
\clearpage
\CFwhere{8\enspace / \enspace A shorter correction for the cube}
\normaltext
\section{A lower-degree correction and the cubic flow}\label{sec:small}

Return to the point $(1,3)$ in Figure~\ref{fig:entry}. The preceding proof
covers $H^3$ as part of an interval. A shorter correction lets us
see the gradient test at this point directly.
With $\mathcal U_j=\sum_i x_i^j$ set
\begin{equation}\label{rat:short}
 P=5\mathcal U_4-H_x\mathcal U_3+H_xK_x,\qquad Q=\mathcal U_5,\qquad \Psi{}=\sum_i\frac1{x_i}-\frac PQ.
\end{equation}
In terms of elementary symmetric polynomials,
\begin{align*}
 P&=4H_x^4-17H_x^2 e_2(x)+10e_2(x)^2+18H_xK_x,\\
 Q&=H_x^5-5H_x^3 e_2(x)+5H_x e_2(x)^2+5(H_x^2-e_2(x))K_x .
\end{align*}

\begin{CFproposition}{\hyperref[cf:proof:32]{A shorter profile through degree 3.17}}\label{rat:shortthm}\label{cf:item:32}
\CFhyp{Write $x_i$ for curvature or radius according to the sign of the flow, and $H_x=\sum_i x_i$.}
\CFcon For $1<s\le317/100$ the function $u=H_x^s \Psi{}$ gives a global MPF for
$F=H^s$ in curvatures and for $F=-(\sum_i1/\lambda_i)^s$ in radii.
\end{CFproposition}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:32}
\CFproofhead{cf:item:32}{Proposition~\ref*{cf:item:32}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:small:23}
The critical-plane calculation in \CFprog{10} includes degree \(3.17\).
\begingroup
At $x=\one$ one has $P=9$ and $Q=3$. The algebra of
Section~\ref{sec:rational} applies with $m=1$. The same verifier, called
by \texttt{python3 short.py} in \texttt{anc/rational}, checks all $27$
signs of Lemma~\ref{rat:certificate} for this new pair. The degrees in
the order $B_0,C_0,E_0$, affine tests, $U_k,\Delta_k$ are
$5,10,13,15,44,58$. At $s=317/100$ the tests for $\Delta_2$ and $\Delta_3$
require six leaves of maximal depth three and three leaves of maximal
depth two, respectively. All other tests pass on the undivided triangle.
The full record is in \texttt{short.log}. As before, interpolation and
minimality on the diagonal give the result.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\route{A quick scale check}{Here \(P\) has degree four and \(Q\) degree five, so \(\Psi\) has degree \(-1\). At \(x=r\one\) one has \(P=9r^4\), \(Q=3r^5\) and \(\sum_i1/x_i=3/r\). The two terms in \(\Psi\) therefore cancel. In curvature variables \(H^s\Psi\) has degree \(s-1\), which is two at the cube.}

The shorter correction reaches \(3.17\), while the construction in Theorem~\ref{rat:thm} reaches \(3.5\). Its advantage here is the direct calculation at degree three.

\clearpage
\CFwhere{8\enspace / \enspace The cubic calculation}
\compacttext
\subsection{Direct polynomial calculation at the cubic speed}\label{cubcalc}
We give a second verification for $F=H^3$, independent of the interval
calculation. Here $x=(a,b,c)$ consists of curvatures, $H_x=H$, $K_x=K$, and
$(X,Y,Z)=(a,b-a,c-b)$. The function
\[
 w=H^3\Psi{}=\frac{\widehat N}{\den{}},\qquad
 \widehat N=H^3(e_2(x)Q-KP),\qquad \den{}=KQ
\]
is homogeneous of degree two. Formula~\eqref{rat:coercive} gives, for
$a\le b\le c$,
\begin{equation}\label{rat:cubicbound}
 w=H^2\left(\sum_{i<j}\frac{(x_i-x_j)^2}{x_ix_j}
                +\frac{9Q-HP}{Q}\right)
   \ge H^2\frac{(c-a)^2}{ac}\ge4(c-a)^2
\end{equation}
once the sign of $9Q-HP$ is verified. For example,
\[
 \left.\frac w{H^2}\right|_{(1,1,t)}
 =\frac{(t+2)(t-1)^2(2t^4+t^3+2t^2+2t+2)}{t(t^5+2)} .
\]

Define $\widehat g_i=\den{}\widehat N_i-\widehat N \den{}_i$,
$\widehat J_{ij}=(\widehat g_i-\widehat g_j)/(x_i-x_j)$ and
$\widehat{\mathsf A}_{ij}=\den{}\widehat N_{ij}-\widehat N \den{}_{ij}$.
The numerator $\widehat N$ now includes the speed.
Hence $w_i=\widehat g_i/\den{}^2$, and the reaction and mixed coefficient are
\[
 C=-\frac{2H^6}{Q^2} C_0,\qquad
 C_0=5P \mathcal U_6-Q\mathcal D P-3Q^2,\qquad
 E=-\frac{6H^2}{\den{}^2}\sum_{i<j}\widehat J_{ij}.
\]
The following counts result from expansion in $X,Y,Z$. Each row has no
negative coefficient. The last two columns give the coefficients at
$X^{d-j}Y^j$ and $X^{d-j}Z^j$, counting the same monomial twice for $j=0$.
Here $d$ is the polynomial degree in that row.
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
Polynomial & $d$ & Positive terms & $j$ & $Y$ & $Z$\\
\midrule
$9Q-HP$ &5&18&2&21&21\\
$C_0$&10&59&2&27&27\\
$-\widehat g_1$&17&167&1&1458&729\\
$\widehat g_3$&17&149&1&729&1458\\
$\widehat J_{12}$&16&152&0&2187&2187\\
$\widehat J_{13}$&16&150&0&2187&2187\\
$\widehat J_{23}$&16&120&0&2187&2187\\
\bottomrule
\end{tabular}
\end{center}
For instance $C_0\ge27X^8(Y^2+Z^2)$. These boundary monomials suffice
for strict positivity when $X>0$ and $Y+Z>0$.

\clearpage
\CFwhere{8\enspace / \enspace Which plane to test}
\normaltext
\subsection{The choice of plane matters}
Differentiating $\widehat N=\den{}\,w$ twice on the line in a direction
$v\perp\widehat g$ kills the product of first derivatives, giving
$\den{}^2 w_{vv}=v^\top\widehat{\mathsf A} v$. Since $F_i=3H^2$ and $F_{ij}=6H$,
\begin{align}
 G_k(v)&=-\frac{3H^2}{\den{}^2}\,v^\top\widehat{\mathsf M}_kv, \nonumber\\
 \widehat{\mathsf M}_k&=\widehat{\mathsf A}-\frac{2\widehat g_k}{H}\one\one^\top
                      +2\sum_{i\ne k}\widehat J_{ik}\mathbf e_i\mathbf e_i^\top .
 \label{rat:hatM}
\end{align}
The entries are polynomials since $H^2$ divides each $\widehat g_i$.

At $(1,1,2)$ we obtain $\widehat g=128(-899,-899,2735)^\top$ and
\[
 \frac{\widehat{\mathsf M}_2}{64}=
 \begin{pmatrix}
 20726&-9514&2393\\
 -9514&566&2393\\
 2393&2393&49032
 \end{pmatrix}.
\]
The leading $2$ by $2$ minor is negative. Testing on $v_3=0$ would
give the wrong verdict. For the matrix $V$ with columns
$(1,-1,0)^\top$ and $(2735,2735,1798)^\top$ spanning the actual
critical plane we find
\[
 \frac{V^\top\widehat{\mathsf M}_2 V}{64}
   =\begin{pmatrix}40320 & 55137600\\55137600 &222516672288\end{pmatrix},
 \qquad
 \det\left(\frac{V^\top\widehat{\mathsf M}_2 V}{64}\right)
     =5\,931\,717\,292\,892\,160 .
\]

\route{Verifying the plane}{The equation for the critical vectors is
\[
  -899(v_1+v_2)+2735v_3=0.
\]
It contains both columns of \(V\). On the symmetric slice \(v_1=v_2=t\) the equation becomes \(v_3=(1798/2735)t\). The coordinate plane \(v_3=0\) keeps just the origin of this slice.}
\begin{center}
\CFfigurealt{On the slice where the first two components equal t the critical line has slope 1798 over 2735. The coordinate test has slope zero.}%
\begin{tikzpicture}[x=2.1cm,y=1.10cm,text=Navy,font=\sml]
\draw[-Stealth,Navy](-1.45,0)--(2.4,0)node[right]{\(t\)};
\draw[-Stealth,Navy](0,-.96)--(0,1.3)node[above]{\(v_3\)};
\draw[Blue,line width=1.55pt] (-1.35,-.8875)--(1.7,1.11759)node[right]{Critical line};
\draw[Navy,dashed,line width=1.2pt](-1.38,0)--(1.66,0) node[below right]{\(v_3=0\)};
\filldraw[fill=Gold,draw=Navy] (0,0) circle(2.65pt);
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{A slice of the two planes at \((1,1,2)\).} The sloping line supplies the second direction in \(V\). A coordinate minor would omit it.}\label{fig:plane}
\end{center}

\clearpage
\CFwhere{8\enspace / \enspace The middle determinant}
\normaltext
\subsection{Three certificates for the middle determinant}\label{cubicdet}
Set $\widehat\Delta_k=\widehat g^\top\adj(\widehat{\mathsf M}_k)\widehat g$,
of degree $66$. The expansions of $\widehat\Delta_1$ and
$\widehat\Delta_3$ have $2247$ and $1998$ positive terms, respectively,
and no negative terms. Put $h=30\,502\,389\,939\,948$. The coefficients at
$X^{64}Y^2$ and $X^{64}Z^2$ are $(2h,h)$ and $(h,2h)$, respectively.
For $f=\widehat\Delta_2$ these two coefficients are $(h,h)$ but there
are nine negative terms. In the notation $X^{66-i-j}Y^i Z^j$ their index
pairs form the set
\[
 \{(23,20)\}\ \cup\
 \bigl(\{24,25,26,27\}\times\{19,20\}\bigr).
\]
Each of the three calculations in Appendix~\ref{app:cubic} certifies $f>0$ independently.

The \jump{app:cubic}{third certificate} cancels the nine negative coefficients directly. Thus the restricted determinant is positive in each block off the diagonal.
Finally, evaluating \eqref{rat:hatM} at $\one$ gives
\[
 \frac{v^\top\widehat{\mathsf M}_k(\one)v}{2187}
    =\sum_i(v_i-\bar v)^2+2\sum_{i\ne k}v_i^2,\qquad
       \bar v=\tfrac13\sum_i v_i .
\]
This is positive for every $v\ne0$. Along the segment from $\one$ to any
ordered nonconstant triple, the full matrix is positive definite near
the start. At each subsequent point $\widehat g\ne0$, so the planes vary
continuously. Their restricted determinants are
$\widehat\Delta_k/|\widehat g|^2>0$. The two eigenvalues on each plane
remain positive, completing the separate verification at $s=3$.

\route{Why the starting matrix suffices}{The sum of squares at \(\one\) can vanish only if \(v_i=\bar v\) for all \(i\) and \(v_i=0\) for \(i\ne k\). Together they give \(v=0\). Away from \(\one\), changing a positive eigenvalue to a negative one would require a zero eigenvalue somewhere on the segment. The strictly positive restricted determinant prevents this.}

\clearpage
\CFwhere{8\enspace / \enspace The earlier test at a double curvature}
\normaltext
\subsection{Two failures that explain the correction}\label{cubicfail}
For $F=H^3$ recall the degree-four function of \cite{FP},
\[
 \psi=H^6\sum_{i<j}(1/\lambda_i-1/\lambda_j)^2 .
\]
The operator $\mathcal D=\sum_i\lambda_i^2\partial_i$ annihilates each
reciprocal difference, so $\mathcal D\psi=6|A|^2\psi/H$ and $C^{F,\psi}=0$.
At $(1,t,t)$ the vector $(0,1,-1)$ is critical. Since $H$ is constant
along this line, expansion of the reciprocals gives
\[
 \psi(1,t+\epsilon,t-\epsilon)/H^6=2(1-1/t)^2+\frac{10-4t}{t^4}\epsilon^2+O(\epsilon^4).
\]
The second derivative equals $2\psi[2,3]$ and the divided difference
contributes the same amount again in the third block. Thus
\[
 G_3^{F,\psi}(0,1,-1)=24H^8(2t-5)/t^4>0\quad(t>5/2).
\]

This failure is consistent with the earlier monotonicity results.
The test in \cite[Section 6]{FP} assumes $2$-pinching, while $t>5/2$
lies outside that cone. Li, Wang and Wu \cite[(1.2), Theorem 3.2 and
Remark 1.4]{LW2} use the same quantity up to a constant for the
axially symmetric cubic flow. On an axially symmetric hypersurface
the transverse curvature is repeated along a rotational orbit.
Its two copies cannot acquire opposite first derivatives as in this
test. Requiring all symmetric Codazzi tensors in Definition~\ref{def:mpf}
therefore changes the conclusion.

\scopebox{Substituting the opening example}{At \(t=3\), \(H=1+2t=7\), \(2t-5=1\) and \(t^4=81\). Thus the first test gives \(24\cdot7^8/81>0\). The triple violates the earlier pinching assumption, so there is no conflict with the result on its original domain.}

\route{The corrected function in the same direction}{For \(w\) in \eqref{rat:cubicbound} let \(v=(0,1,-1)\) and set \(y=\epsilon^2\). At \((1,3+\epsilon,3-\epsilon)\) symmetry again makes \(v\) critical at \(\epsilon=0\). Formula \eqref{rat:short} gives}
\[
 \frac{w}{7^3}=1+\frac6{9-y}-\frac{493+407y+10y^2}{487+540y+30y^2}.
\]
The coefficient of \(y\) on the right is
\(A_0=2/27-(407\cdot487-493\cdot540)/487^2>0\).
The second derivative is \(2\cdot7^3 A_0\). As above the divided difference doubles its contribution, so \(G_3^{F,w}(v)=-12\cdot7^5 A_0<0\).
This explains the sign change at this triple. The determinant argument in Section~\ref{cubicdet} controls all three blocks on the full cone.

\clearpage
\CFwhere{8\enspace / \enspace Two critical directions}
\normaltext
Next drop the last correction term inside the parentheses in
\eqref{rat:cubicbound}. The remaining function
$w_0=H^2(H\sum_i1/\lambda_i-9)$ still dominates $4(c-a)^2$.
Yet at $(1,1,3)$ one finds
\[
 Dw_0=(-40,-40,640/9),\quad v=(1,1,9/8),\quad
 Dw_0\cdot v=0,\quad G_3^{F,w_0}(v)=115625/48>0.
\]
To reproduce the test for either degree-two function, set $f(t)=w(1,1,t)$
and $z=t-2f/f'$ when $f'\ne0$. Euler's formula gives
$w_1=w_2=f-tf'/2$, so $v=(1,1,z)$ is critical. Differentiating
$(1+\epsilon)^2 f((t+\epsilon z)/(1+\epsilon))$ twice yields $-2f+f''(z-t)^2$. Therefore
\[
 \frac{G_3^{F,w}(v)}{3H^2}=
 \frac{2f'}H(2+z)^2+2f-f''(z-t)^2-4\,\frac{f-(t+2)f'/2}{1-t}.
\]
For \eqref{rat:cubicbound} the same calculation at $t=3$ gives
$z=13491/25567$. Testing both candidates on the same vector would
miss the change of critical plane.

\placefig{cubic}{Two critical directions at a repeated curvature show why the cubic profile needs a correction.}{\textbf{One curvature triple, two critical directions.}\enspace The ordinate is $G_3/(3H^2)$ at $(1,1,t)$, with the appropriate
$z$ recomputed for each function. The two markers give the values
at $t=3$. The short correction passes this test on the whole interval. \CFprog{19}}{fig:cubic}

\vfill\back{rat:shortthm}{the corrected profile}

%% file: round.tex
\clearpage
\CFwhere{9\enspace / \enspace The point-extinction hypothesis}
\normaltext
\section{From point extinction to roundness}\label{sec:round}
For surfaces in $\R^3$, Paper~1 \cite[Theorem~A(a)]{CF1} deduces point extinction and roundness from an MPF in contraction. Here we separate the two conclusions. We first assume that the hypersurface shrinks to a point, then verify this hypothesis for the speeds in Theorem~\ref{E}.

\begin{CFproposition}{\hyperref[cf:proof:33]{An MPF and point extinction imply roundness}}\label{pr:round}\label{cf:item:33}
\CFhyp{Let $\Sigma_\tau$ be a smooth closed connected strictly convex hypersurface in $\R^4$ contracting to $x_*$ at time $\tau_{\rm e}<\infty$. Suppose the inward speed $F$ is smooth, positive, symmetric and elliptic on $(0,\infty)^3$, homogeneous of degree $\sigma>1$ and admits a global MPF (Definition~\ref{def:mpf}). Write $\one=(1,1,1)$.}
\CFcon One has
\[
 \rho_F(\tau)^{-1}(\Sigma_\tau-x_*)\longrightarrow\sph
 \quad\text{smoothly},\qquad
 \rho_F(\tau)=\big[(1+\sigma)F(\one)(\tau_{\rm e}-\tau)\big]^{1/(1+\sigma)} .
\]
\end{CFproposition}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:33}
\CFproofhead{cf:item:33}{Proposition~\ref*{cf:item:33}}
The test controls the spread up to an additive constant. To remove that constant we need a uniform lower bound on the largest curvature.
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:round:20}
\CFstep{1}{Pinching}
We first make the additive estimate uniform in the middle curvature.
\begingroup
Put $W_0=W(0)=\max_{\Sigma_0}w$. For $\varepsilon>0$ let
$r_\varepsilon=(1+\varepsilon)^{-1}$ and $\omega_\varepsilon=\min_{r_\varepsilon\le z\le1}w(r_\varepsilon,z,1)>0$.
For $0<x\le y\le1$ with $x\le r_\varepsilon$, increase $x$ to $\min(y,r_\varepsilon)$.
If $y<r_\varepsilon$, raise both equal arguments to $r_\varepsilon$.
The derivatives on the two segments are $w_1<0$ and $w_1+w_2<0$,
respectively, by symmetry and condition (3). Thus $w(x,y,1)\ge \omega_\varepsilon$.
For $a\le b\le c$, either $a/c>r_\varepsilon$ or $c^\chi \omega_\varepsilon\le W_0$ by
Proposition~\ref{pr:split}. In particular
\begin{equation}\label{eq:additive}
 c\le(1+\varepsilon)a+(W_0/\omega_\varepsilon)^{1/\chi}.
\end{equation}

Write $r_+$ and $r_-$ for the circumradius and inradius. Since
$r_+\to0$, the family of estimates \eqref{eq:additive} implies
$r_+/r_-\to1$ by Andrews and McCoy \cite[Theorem 3.1]{AM}.
The dilation proof in §\ref{sec:dilation} below gives, for late times,
$\min_{\Sigma_\tau}F\ge c_0(\tau_{\rm e}-\tau)^{-\sigma/(1+\sigma)}$ with $c_0>0$.
Since $F\le F(\one)c^\sigma$, the minimum of $c$ tends to infinity.
To make the order of the limits explicit, write \(D_\varepsilon=(W_0/\omega_\varepsilon)^{1/\chi}\). Dividing \eqref{eq:additive} by \(c\) gives
\[
  1\le(1+\varepsilon)\frac ac+\frac{D_\varepsilon}{c},
  \qquad
  \min_{\Sigma_\tau}\frac ac\ge
    \frac{1-D_\varepsilon/\min_{\Sigma_\tau} c}{1+\varepsilon}.
\]
For each fixed \(\varepsilon>0\), the lower limit is at least \(1/(1+\varepsilon)\). Only now let \(\varepsilon\) decrease to zero. Since \(a/c\le1\), this proves \(\max_{\Sigma_\tau}c/a\to1\).

\clearpage
\CFwhere{9\enspace / \enspace Smooth round convergence}
\normaltext
\resumetext{We have obtained uniform convergence of the extreme curvature ratio to one. To finish Proposition~\ref{pr:round}, we restart on a sufficiently pinched time slice.}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:round:52}
\CFstep{2}{Smooth limit}
To pass from pointwise pinching to a smooth limit we need uniform estimates for the rescaled equation.
Consequently $|A^\circ|^2/H^2\to0$ uniformly, where $A^\circ=A-HI/3$.
Restrict $F$ to $|A^\circ|^2<\epsilon_0 H^2$ inside $\Ga$ with
$0<\epsilon_0<1/6$. On $H=1$ the closure of this section is compact in
$\Ga$, since a vanishing curvature would imply $|A|^2\ge1/2$.
In particular the second matrix derivatives are bounded there.
Multiplying the speed by $3^\sigma/F(\one)$ meets the normalization
in \cite[Conditions 4.1]{AM}. Restart the flow on a slice sufficiently
late to meet the pinching threshold in \cite[Theorem 4.2]{AM}.
For the new speed use time \(F(\one)\tau/3^\sigma\). Uniqueness gives smooth convergence
to a centered sphere. In the original time variable a sphere satisfies
$r'=-F(\one)r^{-\sigma}$. Comparison at time $\tau$ with inscribed and
circumscribed spheres gives $r_-\le\rho_F(\tau)\le r_+$ by their extinction
times. Thus the limiting radius in the stated scale is one.
\unskip\nobreak\hfill\(\square\)\par\endgroup

At $(\xi,\sigma)=(1,3)$, \eqref{rat:cubicbound} gives directly
$c-a\le D=\sqrt{W_0}/2$. Since $H\le3a+2D$, one has
$c/a-1\le 3D/(H-2D)$ whenever $H>2D$. For the other rational functions
\eqref{rat:coercive} yields
$(c-a)^2/(ac)\le W_0 H/S$ with the corresponding speed $S$.

\scopebox{Logical dependence}{The small circumradius used above comes from point extinction. The maximum principle first gives an additive inequality. It becomes a relative pinching estimate once the curvature scale diverges uniformly. The following verification supplies point extinction for the contracting part of Theorem~\ref{E}.}

\subsection{Checking point extinction}\label{ptcheck}
For the contracting cases of Theorems~\ref{C} and \ref{D}, write $F=g^\sigma$.
The degree-one function $g$ is convex, smooth on $\Ga$, strictly increasing
in each coordinate and bounded below by a positive multiple of $H$.
For a multiple of $M_\zeta$ with $\zeta=\xi\ge1$, use the norm inequality
and monotonicity of the H\"older means. For the mixture, use the Euclidean norm
of the vector $(\sqrt\gamma\,\lambda,\sqrt\eta\,H)$ and $|A|^2\ge H^2/3$.

\vfill\back{pr:round}{Proposition~\ref*{pr:round}}

\clearpage
\CFwhere{9.1\enspace / \enspace Verification for the stated speeds}
\normaltext
Here is a direct check of inverse concavity. Convexity and homogeneity
give $g(y)=\sup_{z\in\Ga}Dg(z)\cdot y$, with equality at $z=y$. Hence
\[
 g_*(r)=1/g(r^{-1})=\inf_{z\in\Ga}\left(\sum_i g_i(z)/r_i\right)^{-1}.
\]
For fixed $b_i=g_i(z)>0$ set $L=\sum b_i/r_i$. The second derivative
of $1/L$ in direction $v$ is
\[
 2L^{-3}\left[\left(\sum b_i v_i/r_i^2\right)^2-
                L\sum b_i v_i^2/r_i^3\right]\le0
\]
by Cauchy--Schwarz. Infima preserve concavity, and $g_*(r)\le C\min r_i$
gives the continuous zero extension to the boundary. To meet \cite[Conditions 1(iv)]{AMZ}, take
$\widetilde g=g/g(\one)$ and time $\widetilde\tau=g(\one)^\sigma \tau$.
Then $\partial_{\widetilde\tau}X=-\widetilde g^\sigma\nu$ and the dual
of $\widetilde g$ is $g(\one)g_*$. Han's theorem \cite{Han}
in the form of \cite[Theorem 4(i)]{AMZ} therefore yields a smooth
strictly convex solution contracting to a point in finite time.
Proposition~\ref{pr:round} applies. Alternatively, in the notation of
\cite[Theorem 1.1]{GHL} the radii speed $-g_*^{-\sigma}$ is concave as
the composition of $g_*$ with the increasing concave function
$z\mapsto-z^{-\sigma}$. Its reciprocal extends by zero on the
boundary, so their conditions (1.3)--(1.6) also hold.

For Theorem~\ref{B} the dual of $K^{1/3}$ is again the geometric mean.
It is concave and zero at the boundary, so the same reasoning applies.
Independently, Brendle, Choi and Daskalopoulos \cite[Theorem 1]{BCD}
obtain smooth roundness for every $\alpha>1/5$, including powers
outside the MPF range. This proves the contraction part of Theorem~\ref{E}.

\CFturn
\CFwhere{9\enspace / \enspace Lower speed with constants}
\compacttext
\subsection{The lower speed estimate with constants}\label{sec:dilation}
For clarity, we include a dilation argument for the lower bound used in
Proposition~\ref{pr:round}, following the comparison in
\cite[Section 12]{AM}. It uses only homogeneity, comparison and
$r_+/r_-\to1$. Write $\rho=\rho_F$, let $\Omega_\tau$ be the enclosed
body and set
\[
 \tau_0=\tau_{\rm e}-2^{1+\sigma}(\tau_{\rm e}-\tau),\qquad \rho_0=\rho(\tau_0)=2\rho(\tau).
\]
Choose an incenter $q$ of $\Omega_{\tau_0}$. Its distance to a circumcenter
is at most $r_+(\tau_0)-r_-(\tau_0)$. Thus the inner and outer spheres about
$q$ with radii $r_-(\tau_0)$ and $2r_+(\tau_0)-r_-(\tau_0)$ have radii
$(1+o(1))\rho_0$ by the extinction comparison. At $\tau$ the radius
$r_{\rm out}$ of the evolved outer sphere satisfies
\[
 (r_{\rm out}/\rho_0)^{1+\sigma}
   =(1+o(1))^{1+\sigma}-(1-2^{-(1+\sigma)})\longrightarrow2^{-(1+\sigma)}.
\]
Write $h(n,u)=\max_{x\in\Omega_u}\langle x-q,n\rangle$.
Uniformly in $n$ for sufficiently late times, $h(n,\tau_0)\ge
(19/20)\rho_0$ and $h(n,\tau)\le (3/4)\rho_0$.
In particular $h(n,\tau_0)-h(n,\tau)\ge\rho_0/5$.

For fixed $n$ let $y$ be the support point at $\tau_0$. For $k>1$
the bodies
\[
 y+k\big(\Omega_{\tau_0+(u-\tau_0)k^{-1-\sigma}}-y\big),\qquad \tau_0\le u\le \tau,
\]
evolve by the same law, since curvatures scale by $k^{-1}$ and speeds by
$k^{-\sigma}$. They contain $\Omega_{\tau_0}$ initially by convexity.
Comparison in support coordinates holds even for initial contact.
Indeed the right side $-F((\nabla^2 h+hg)^{-1})$ is increasing in the
positive radii matrix, with $g$ the round metric. Linearization between
the two supports on the compact time interval is uniformly parabolic
with bounded zeroth order term. Apply the scalar maximum principle
after multiplying their difference by a suitable exponential.

Suppressing $n$, comparison at time $\tau$ gives
\[
 h(\tau)\le (1-k)h(\tau_0)+k\,h(\tau_0+(\tau-\tau_0)k^{-1-\sigma}) .
\]
There is equality at $k=1$. Differentiate from the right, using
$h_\tau=-F$ at fixed normal. We obtain
\[
 (1+\sigma)(\tau-\tau_0)F(n,\tau)\ge h(\tau_0)-h(\tau)\ge\rho_0/5,\qquad
 F(n,\tau)\ge\frac{2F(\one)}{5(2^{1+\sigma}-1)}\,\rho(\tau)^{-\sigma}.
\]
In particular $H^3\ge(18/25)\rho(\tau)^{-3}$ at the cubic speed.

\par\medskip\CFwhere{9\enspace / \enspace Contraction rates}
\normaltext
\subsection{Rates from the explicit functions}
Let $r=c/a$ and $\mathcal R(\tau)=\max_{\Sigma_\tau}(r-1)$.
In the contracting cases of Theorems~\ref{B}--\ref{D}, Proposition~\ref{pr:round}
gives $r\le2$ and $H\ge c_1(\tau_{\rm e}-\tau)^{-1/(1+\sigma)}$ uniformly for late
times, since $F\le F(\one)H^\sigma$. Combining these bounds with the MPFs gives
\[
\begin{array}{@{}ll@{}}
 \toprule
 \text{Construction} & \text{Bound for }\mathcal R(\tau)\\
 \midrule
 K^\alpha,\ \sigma=3\alpha,\ \eqref{gau:formula}
   & O((\tau_{\rm e}-\tau)^{(\sigma-1)/(\sigma+1)})\\[2pt]
 \text{Rational correction, }\eqref{rat:profile}\text{ or }\eqref{rat:short}
   & O((\tau_{\rm e}-\tau)^{(\sigma-1)/(2(\sigma+1))})\\[2pt]
 \text{One-variable profile, Theorem~\ref{D}}
   & O((\tau_{\rm e}-\tau)^{3(\sigma-1)/(4(\sigma+1))})\\
 \bottomrule
\end{array}
\]
Indeed, Corollary~\ref{gau:strong} bounds $F(r-1)/c$ uniformly.
Since $a\ge c/2$, we have $F\ge F(\one)(c/2)^\sigma$.
Thus $r-1\le C c^{1-\sigma}$, which gives the first row by $c\ge H/3$. The second follows from
$(r-1)^2/r\le 3^\sigma W_0/H^{\sigma-1}$ by \eqref{rat:ratio},
also valid for the shorter correction by the same calculation.
For the third row put $c_3=(\gamma/3+\eta)^{\sigma/2}$.
From $F\ge c_3 H^\sigma$ and $w=(F/H)^3\mathcal P(\mathcal P-9)^2$ we get
\begin{equation}\label{eq:profile-rate}
 \frac{(r-1)^2}r\le \mathcal P-9
 \le\frac{\sqrt{W_0}}{3}\left(\frac HF\right)^{3/2}
 \le\frac{\sqrt{W_0}}{3c_3^{3/2}}H^{-3(\sigma-1)/2},
 \qquad W_0=\max_{\Sigma_0}w .
\end{equation}
Taking square roots proves the estimate.

With the unnormalized speeds $H^2$ and $|A|^2$, both flows satisfy
$\mathcal R(\tau)=O((\tau_{\rm e}-\tau)^{1/4})$, with respective shrinking radii
$[27(\tau_{\rm e}-\tau)]^{1/3}$ and $[9(\tau_{\rm e}-\tau)]^{1/3}$. Throughout each smooth flow,
$F\ge H^2/3$ and $(c-a)^2\le H^2(\mathcal P-9)$ in \eqref{eq:profile-rate}
give the unrescaled estimate $c-a\le(3W_0)^{1/4}H^{1/4}$.
For $H^3$ the second row gives the same time exponent $1/4$,
now with radius $[108(\tau_{\rm e}-\tau)]^{1/4}$ and a bounded curvature difference.
These exponents are upper estimates for the error. No optimality is
asserted.

\vfill\back{E}{Theorem E}

%% file: paircase.tex
\clearpage
\CFwhere{9.4\enspace / \enspace A direct test for squared curvature}
\normaltext
\subsection{Schnürer's function on three pairs}\label{sec:pairs}

For the speed \(|A|^2\), the point \((2,2)\) in the atlas, Theorem~\ref{D} already gives a global test. A second construction shows directly how a bound on a sum of three terms controls the extreme pair. Each summand is twice the quantity in Schnürer~\cite[arXiv v2, Theorem~3.3, (3.2)]{Sn1}. For a pair of curvatures $u,v>0$ the normalization is
\[
  (u-v)^2(1/u+1/v)=2\,\frac{(u+v)(u-v)^2}{2uv}.
\]
It gives the identity $w_{\rm pair}=FT_1-3H$ below. Multiplication by two preserves monotonicity on surfaces. The extra gradient directions in dimension three require a separate proof. At $(1,1,2)$ the terms are $0,3/2,3/2$, in agreement with $6\cdot(5/2)-3\cdot4=3$.

\begin{CFproposition}{\hyperref[pr:pairs:proof]{The three-pair test for the squared norm of curvature}}\label{pr:pairs}
\CFhyp{Let \(0<a=\lambda_1\le b=\lambda_2\le c=\lambda_3\) be the principal curvatures of a smooth closed connected strictly convex hypersurface in \(\R^4\). Use inward speed \(F=|A|^2=a^2+b^2+c^2\) of degree \(\sigma=2\), where \(A\) is the shape operator. Set \(H=a+b+c\), \(T_1=1/a+1/b+1/c\).}
\CFcon A global maximum-principle function of degree \(\chi=1\) is
\[
 w_{\rm pair}=\sum_{i<j}(\lambda_i-\lambda_j)^2
       \left(\frac1{\lambda_i}+\frac1{\lambda_j}\right)=F T_1-3H .
\]
With \(C_0=\max_{\Sigma_0} w_{\rm pair}\) on the initial hypersurface,
\[
 c-a\le\sqrt{C_0 a},\qquad c\le(1+\varepsilon)a+\frac{C_0}{4\varepsilon}
 \quad(\varepsilon>0).
\]
No initial ratio bound is required. At extinction time \(\tau_{\rm e}\) the flow shrinks to a round point with spherical scale \([9(\tau_{\rm e}-\tau)]^{1/3}\).
\end{CFproposition}

\phantomsection\label{pr:pairs:proof}
\CFproofhead{pr:pairs}{Proposition~\ref*{pr:pairs}}
A positive sum bounds each pair. The sign of its evolution needs a separate calculation on each critical plane.
\CFstep{1}{The maximum}
By \CFuse{app:pairs}{Appendix I} and \CFuse{pr:split}{the evolution identity}, the spatial maximum of \(w_{\rm pair}\) cannot exceed \(C_0\).
The appendix verifies all four MPF conditions, including tied curvatures. In particular the gradient calculation uses no division by a chosen component of \(Dw_{\rm pair}\).
\CFstep{2}{Keep the extreme pair}
Discarding the other two nonnegative terms gives
\[
 C_0\ge (c-a)^2(1/a+1/c)\ge (c-a)^2/a .
\]
Take square roots and use \((\sqrt{\varepsilon a}-\sqrt{C_0/(4\varepsilon)})^2\ge0\).

\clearpage\CFwhere{9.4\enspace / \enspace Two tests for the same flow}
\normaltext
\CFstep{3}{Normalize the flow}
Here \(F=3M_2^2\) and the dual of \(M_2\) is \(M_{-2}\), concave and zero on the boundary. Section~\ref{ptcheck} gives finite point extinction. Proposition~\ref{pr:round} now applies, with \(F(\one)=3\) and \(1+\sigma=3\). This gives the asserted scale. \hfill\(\square\)

\subhead{Which test should one use?}
The pair formula gives a short, explicit estimate with a constant obtained from the initial hypersurface. To see the time exponent it supplies on its own, put \(d=\tau_{\rm e}-\tau\). The lower speed estimate in §9.2 gives \(3c^2\ge F\ge c_0 d^{-2/3}\) for some \(c_0>0\) at late times. Set \(c_1=\sqrt{c_0/3}\). Step 2 at \(\varepsilon=1\) gives \(a\ge(c-C_0/4)/2\ge c/3\) once \(c\ge3C_0/4\). Hence
\[
 \frac ca-1\le \sqrt{\frac{C_0}{a}}
 \le\sqrt{\frac{3C_0}{c_1}}\,d^{1/6}.
\]
The mixture profile with \((\gamma,\eta,\sigma)=(1,0,2)\) gives the stronger \(O(d^{1/4})\) estimate in §9.3. The two constants come from different initial maxima.

\begin{center}
\CFfigurealt{Of the three positive pair contributions ab, ac and bc, the ac contribution alone controls the spread of the extreme curvatures. All three are retained for the evolution inequality.}%
\begin{tikzpicture}[x=1cm,y=1cm,text=Navy,font=\sml]
\coordinate (a) at (0,0);\coordinate (b) at (2.25,2.1);\coordinate (c) at (4.5,0);
\draw[Blue,line width=1.1pt] (a)--node[above left] {\(w_{12}\)} (b)--node[above right]{\(w_{23}\)}(c);
\draw[Gold,line width=4pt] (a)--(c);
\draw[Navy,line width=.7pt] (a)--node[below=4pt]{\(w_{13}\)}(c);
\foreach \p in {a,b,c}{\node[circle,fill=Navy,text=white,minimum size=7mm] at (\p) {\(\p\)};}
\draw[Blue,-Stealth,line width=1pt] (5,.6)--(6,.6);
\node[anchor=west,align=left] at (6.2,.92) {Keep the longest gap\\[5pt]\(\displaystyle \frac{(c-a)^2}{a}\le w_{13}\le C_0\)};
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{Three terms for monotonicity, one for pinching.} Here \(w_{ij}=(\lambda_i-\lambda_j)^2(1/\lambda_i+1/\lambda_j)\). The graph records the pairs, not the sizes of their contributions.}\label{fig:pairs}
\end{center}

\route{Why the middle derivative matters}{For \(a<b<c\), \(w_b\) can be zero. At \(a=1,b=2\), its values at \(c=2,4\) are \(11/4,-5/4\). Appendix~\ref{app:pairs} treats every critical plane by its normal vector.}
\vfill\trail{\jump{app:pairs}{Gradient calculation}\qquad \jump{D}{Mixture profile}\qquad \jump{sec:exp}{Expansion}}

%% file: expansion.tex
\clearpage
\CFwhere{10\enspace / \enspace Existence for slow expansion}
\normaltext
\section{Quantitative roundness in slow expansion}\label{sec:exp}
For \CFuse{cf:guide:E}{Theorem E, Steps 3 and 4}, the MPF first gives decay of the spread. To find the sharp rate we must separate a change of center from a change of shape. The first spherical harmonics translate the center. The second determine the sharp rate for every order $\xi$.

\subsection{Existence and comparison with earlier estimates}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:local:expansion:3-1}
\CFstep{3.1}{Global expansion}
We first justify the existence interval used in \CFuse{E}{Theorem E}. Appendix~\ref{detail} gives the continuation argument for both signs of the order.
Set $\delta=-1$, $\zeta=-\xi$, $0<s=-\sigma\le1$. Choose an origin
inside the initial body. Until the last example we use the speed
$F=\Fbar$ from \eqref{eq:normalized}.
For $\xi\ge0$ the function of the radii $M_\zeta$ is increasing,
concave, smooth on $\Ga$, homogeneous of degree one, equal to one
at $\one$ and zero on the boundary. For $\xi=0$ the last assertion
follows from the product formula. For $\xi>0$ the mean is bounded
above by $3^{1/\xi}\min_i x_i$. Thus the existence results of
Urbas \cite[Theorems 1.1(i), 1.3 and 4.1]{U1} apply to smooth
strictly convex data, giving smooth strictly convex expansion for
all $\tau\ge0$. The correction \cite{U2} concerns the separate case (iii).
We use the normalization by division by the expanding radius,
as discussed in \cite[p.~2]{Ge}.

For $\xi<0$ use the curvature function $G=3M_\xi$ on $\Ga$.
It is positive, concave, homogeneous of degree one, strictly increasing,
normalized by $G(\one)=3$ and extends by zero to the boundary.
The initial hypersurface is star-shaped with respect to the chosen
origin. The inverse flow with speed $G^{-s}$ at time $3^s \tau$ has our
speed in time $\tau$. Apply Gerhardt \cite[Theorem 0.1]{Ge90} for $s=1$
and \cite[Theorem 1.1]{Ge} for $s<1$. Admissibility in this cone gives
strict convexity throughout. The concavity assertions in both cases
also follow from the variance formula below.

For comparison, \cite[(3.67)--(3.68)]{U1} already controls the spread
of the normalized radii at $s=1$ in the setting of that estimate.
Scheuer \cite[Proposition 3.4, (3.13)]{Sc} proves
$(\lambda_i-\lambda_j)^2\le C_\ell H^\ell$ for every $\ell<4+2s$
in his setting, which covers $\xi\le0$ and also $\xi=1$ on $\{H>0\}$.
Since $\lambda_i$ are then comparable to $R^{-1}$, the logarithmic
spread decays as $O(R^{-a})$ for each $a<1+s$ there. The proof below needs only existence. Appendix~\ref{detail} also proves it directly.

\clearpage
\CFwhere{10\enspace / \enspace The direct MPF estimate}
\compacttext
\subsection{A direct estimate from the maximum-principle function}\label{sec:direct}

The following argument uses only the scalar estimate from
Theorem~\ref{sl:thm} and comparison on the evolving hypersurface.
In particular it requires no prior estimates on derivatives of a
rescaled solution. Retain the normalized speed $S=M_\zeta(x)^s$,
$\zeta=-\xi$, $0<s\le1$, and the profile \eqref{sl:profile}. Write
\[
 W(\tau)=\max_{\Sigma_\tau}w,\qquad
 D_*(\tau)=\max_{\Sigma_\tau}\log\frac{\lambda_{\max}}{\lambda_{\min}}.
\]

\begin{CFcorollary}{\hyperref[cf:proof:34]{Direct decay from the scalar maximum principle}}\label{sl:cor}\label{cf:item:34}
\CFhyp{Use the normalized expanding power mean with degree $\sigma=-s$, $0<s\le1$, and time $\tau$. Suppose $\Sigma_\tau$ is the smooth boundary of a compact convex body in
$\R^4$, has positive principal curvatures, and evolves with outward
speed $S$ for all $\tau\ge0$.}
\CFcon For fixed $s$ and $\xi$ one has
\begin{equation}\label{sl:rates}
\begin{array}{c|cc}
 & W(\tau)& D_*(\tau)\\ \hline
 0<s<1 &O\big((1+\tau)^{-s^2/(1-s)}\big)&
       O\big((1+\tau)^{-s(s+1)/(2(1-s))}\big)\\[3pt]
 s=1 &O(e^{-\tau}) &O(e^{-\tau})
\end{array}
\qquad (\tau\to\infty).
\end{equation}
\end{CFcorollary}

\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:34}
\CFproofhead{cf:item:34}{Corollary~\ref*{cf:item:34}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:expansion:75}
The pointwise spread estimate becomes a time estimate once we bound the normalized speed.
\begingroup
\emph{Control of the curvature ratio.}
Put $D=\log(\max_i x_i/\min_i x_i)$ pointwise and
$B_*=\max(1,|\zeta|)$. We claim that
\begin{equation}\label{sl:pinch}
 \frac uS\ge\frac{s}{18e^2}\min(D^2,B_*^{-2}).
\end{equation}
If $D>0$, set $t_*=\min(1,1/(B_*D))$. For each $q$ between $\zeta$ and
$s$ and $0\le t\le t_*$ the numbers $tq\log x_i$ differ by at most
one, so $\theta_i(tq)\ge1/(3e)$. Keeping just the pair of extreme
radii in \eqref{sl:var} gives
\[
 \ell'(q)\ge\int_0^{t_*} t\frac{D^2}{9e^2}\,\dd t
    =\frac{\min(D^2,B_*^{-2})}{18e^2}.
\]
Moreover $M_q^s\ge\min(M_\zeta^s,M_s^s)\ge S/3$, since
$M_s^s\ge(\max_i x_i)^s/3$ and $M_\zeta\le\max_i x_i$.
Equation \eqref{sl:int} proves \eqref{sl:pinch}. At $D=0$ both sides
vanish. Taking reciprocals reverses the order of the radii, so the
same $D$ measures the logarithmic curvature ratio. Whenever
$18e^2W(\tau)/(s\min_{\Sigma_\tau}S)< B_*^{-2}$, \eqref{sl:pinch} implies
\begin{equation}\label{sl:logbound}
 D_*(\tau)^2\le\frac{18e^2 W(\tau)}{s\min_{\Sigma_\tau}S}.
\end{equation}

\clearpage
\CFwhere{10\enspace / \enspace Support divided by speed}
\normaltext
\resumetext{The logarithmic spread is controlled by \(W/\min S\) once that quotient is small. We bound \(S\) using the support function.}
\emph{A comparison for support divided by speed.}
\phantomsection\label{def:hsupport}With the origin inside the initial body, write
$h=\langle X,\nu\rangle$, $Y_i=\langle X,X_i\rangle$,
$\omega=1-s$ and $J=\sum_i F_i\lambda_i^2$.
The support function $h$ is initially positive. In the normal
parametrization $\partial_\tau X=-F\nu$ we have
\begin{equation}\label{sl:support}
 \mathcal L_F S=SJ,\qquad \mathcal L_F h=\omega S+hJ .
\end{equation}
Indeed, for the scalar $F$ itself the gradient terms vanish and its
reaction is $FJ$. This gives the first identity for $S=-F$.
To distinguish $h$ from the second fundamental form, write $A_{ij}=g_{jk}A_i{}^k$. Then
\begin{align*}
 \partial_\tau h&=-F+\langle X,\nabla F\rangle,
 &\nabla_i h&=A_i{}^kY_k,\\
 \nabla_jY_k&=g_{jk}-h A_{jk},
 &\nabla_j\nabla_i h&=(\nabla_j A_i{}^k)Y_k+A_{ij}-h A_i{}^k A_{kj}.
\end{align*}
By Codazzi,
$\dot F^{ij}(\nabla_j A_i{}^k)Y_k
 =\dot F^{ij}\nabla^k A_{ij}\,Y_k=\langle X,\nabla F\rangle$.
The two other contractions give $\sigma F$ and $-hJ$, respectively.
Consequently $\mathcal L_F h=-(1+\sigma)F+hJ$ as asserted.

Set \(z=h/S\). The diffusion part of the operator supplies a cross term in the product rule,
\[
 \mathcal L_F(zS)=S\mathcal L_F z+z\mathcal L_F S
                 -2\dot F^{ij}\nabla_i z\nabla_j S.
\]
Substitute \eqref{sl:support}. The reaction \(hJ=zSJ\) cancels, and division by \(S>0\) gives
\[
 \mathcal L_F z=\omega+2\dot F^{ij}\nabla_i z\nabla_j\log S .
\]
The drift vanishes at spatial extrema of $z-\omega\tau$. With
$a_-=\min_{\Sigma_0}(h/S)>0$ and $a_+=\max_{\Sigma_0}(h/S)$, the maximum
principle applied to both signs of $z-\omega\tau$ gives
\begin{equation}\label{sl:quotient}
 a_-+\omega\tau\le h/S\le a_++\omega\tau .
\end{equation}
In particular the support remains positive.

\clearpage
\CFwhere{10\enspace / \enspace Sphere comparison}
\normaltext
\emph{Spherical barriers.}
At a spatial extremum of $h$ the positivity of the second fundamental
form implies $Y=0$. Hence $\partial_\tau h=S$ there and the diagonal
entries of the Hessian in a principal orthonormal frame are
$\lambda_i(1-h\lambda_i)$. At a maximum $x_i\le h$ for every $i$, and
at a minimum $x_i\ge h$. Thus $\partial_\tau h\le h^s$ at maxima and
$\partial_\tau h\ge h^s$ at minima. Apply these inequalities to the
increasing transforms $h^\omega-\omega\tau$ for $\omega>0$ and $\log h-\tau$
for $\omega=0$. Their derivatives are, respectively,
$\omega(h^{-s}\partial_\tau h-1)$ and $h^{-1}\partial_\tau h-1$.
Perturbing by $\mp\varepsilon \tau$ as in the proof of
Theorem~\ref{sl:thm} gives, with $r_-=\min_{\Sigma_0}h$, $r_+=\max_{\Sigma_0}h$,
\begin{equation}\label{sl:spheres}
 R_-(\tau)\le h\le R_+(\tau),\qquad
 R_\pm(\tau)=
 \begin{cases}
 (r_\pm^\omega+\omega\tau)^{1/\omega},& \omega>0,\\
 r_\pm e^\tau,&\omega=0 .
 \end{cases}
\end{equation}
Combining these radii with \eqref{sl:quotient} yields
\begin{equation}\label{sl:speed}
 \frac{R_-(\tau)}{a_++\omega\tau}\le S\le\frac{R_+(\tau)}{a_-+\omega\tau}
\end{equation}
throughout the smooth strictly convex time interval.

\emph{Integration.}
If $s=1$, \eqref{sl:decay} and \eqref{sl:speed} give
\[
 W(\tau)\le e^{-\tau}W(0),\qquad
 \frac{W(\tau)}{\min_{\Sigma_\tau}S}\le\frac{a_+W(0)}{r_-}e^{-2\tau}.
\]
For large times \eqref{sl:logbound} therefore applies. Taking square roots gives
\[
 D_*(\tau)\le\left(\frac{18 e^2 a_+ W(0)}{r_-}\right)^{1/2} e^{-\tau}
 \qquad (s=1).
\]
Here \(R=e^\tau\), so this estimate gives \(O(R^{-1})\). The spectral argument improves the exponent to \(8/3\), as the explicit solution in Section~\ref{merid} illustrates.

\clearpage
\CFwhere{10\enspace / \enspace Integrating the scalar estimate}
\normaltext
\resumetext{For \(0<s<1\) we use the speed bounds in \eqref{sl:speed} in the integral from \eqref{sl:decay}. Here \(\omega=1-s\).}
Suppose $0<s<1$. Set $c_*=r_+^\omega$. Since $s-1=-\omega$,
\eqref{sl:speed} gives
\begin{align*}
 M_+(\tau)^{s-1}
  &=(\max_{\Sigma_\tau}S)^{-\omega/s}
   \ge\frac{(a_-+\omega\tau)^{\omega/s}}{(c_*+\omega\tau)^{1/s}}\\
  &=\frac{1}{c_*+\omega\tau}
      \left(1+\frac{a_--c_*}{c_*+\omega\tau}\right)^{\omega/s}.
\end{align*}
The base lies between $\min(1,a_-/c_*)>0$ and $\max(1,a_-/c_*)$.
On this compact interval the derivative of $z^{\omega/s}$ is bounded.
The last expression is therefore at least
$(c_*+\omega\tau)^{-1}-C_0(c_*+\omega\tau)^{-2}$ for a fixed $C_0\ge0$.
It follows that
\[
 \int_0^\tau M_+(r)^{s-1}\,\dd r
 \ge \frac1\omega\log\frac{c_*+\omega\tau}{c_*}-\frac{C_0}{\omega c_*}.
\]
Equation \eqref{sl:decay} now gives
\[
 W(\tau)\le W(0)\exp\!\left(\frac{s^2C_0}{\omega c_*}\right)
       \left(\frac{c_*}{c_*+\omega\tau}\right)^{s^2/\omega}
     \le C_1(1+\tau)^{-s^2/\omega}.
\]
By the lower bound in \eqref{sl:speed},
\[
 \min_{\Sigma_\tau}S\ge
 \frac{\min(r_-^\omega,\omega)^{1/\omega}}{\max(a_+,\omega)}(1+\tau)^{s/\omega}.
\]
Consequently the right side of \eqref{sl:logbound} is
$O((1+\tau)^{-s(s+1)/\omega})$, eventually below $B_*^{-2}$.
Taking the square root proves \eqref{sl:rates}.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\vfill\back{sl:cor}{the direct rates}

\clearpage
\CFwhere{10\enspace / \enspace Normalized radii and time}
\compacttext
\subsection{Support coordinates and the degree-one case}\label{supportcoords}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:local:expansion:3-2}
\CFstep{3.2}{Normalize the radii}
The comparison sphere suggests the time variable. In logarithmic radius time its normalized support is identically one.
Choose the outer normal $n$ as parameter and use the round metric $g$
on $\sph$. Since $h(n)=\langle X(n),n\rangle$,
$X=h n+\nabla h$ and the eigenvalues of $\nabla^2 h+h g$ are the radii.
The time derivative of $h$ at fixed normal is the outward speed.
Set
\[
 R=\begin{cases}(1+(1-s)\tau)^{1/(1-s)},&s<1,\\ e^\tau,&s=1,\end{cases}
 \quad \theta=\log R,\quad \bar h=h/R,\quad B=\nabla^2\bar h+\bar h g .
\]
Then $\dd\theta/\dd\tau=R^{s-1}$, the eigenvalues of $B$ are $x_i/R$,
and with $S(B)=M_\zeta(B)^s$ the normalized equation is
\[
 \bar h_\theta=S(B)-\bar h .
\]
In the normalized equation put $\dot S=DS(B)$, $\Theta=\tr \dot S$,
$\mathcal L=\partial_\theta-\dot S^{kl}\nabla_k\nabla_l$ and
$Q_{ij}=D^2 S(B)[\nabla_iB,\nabla_jB]$.
From $B_\theta=\nabla^2 S+Sg-B$ one obtains
\begin{align}
 \dot S^{kl}\nabla_i\nabla_j B_{kl}
 &=\dot S^{kl}\nabla_k\nabla_l B_{ij}+(\dot S^{kl}B_{kl})g_{ij}-\Theta B_{ij},
 \nonumber\\
 \mathcal L B&=(1+s)Sg-(1+\Theta)B+Q .\label{eq:Bnormalized}
\end{align}
Indeed $B$ is Codazzi by the curvature identity of the sphere.
Interchange $j,k$ using Codazzi, commute $i,k$ and use Codazzi again.
The curvature terms after contraction are the two displayed terms and
the commutator of $\dot S$ and $B$, which vanishes since $S$ is spectral.
Finally $\dot S^{kl}B_{kl}=sS$.

At $s=1$ we have $\theta=\tau$. The tensor calculation of Urbas \cite[(3.29), (3.36)]{U1}
already gives the scalar inequality by taking the trace. Specifically,
with $L=\tr B$ one has $\mathcal L L=6S-(1+\Theta)L+\tr Q$ and
$\mathcal L S=(\Theta-1)S$ by the chain rule. Thus for $\zeta\ne1$,
$\widetilde w=e^{-\tau}w=(L-3S)/(1-\zeta)$ satisfies
\[
 (\mathcal L+2)\widetilde w
 =\frac{(1-\Theta)(L+3S)+\tr Q}{1-\zeta}\le0 .
\]
For $\zeta<1$, $S$ is concave and $\Theta\ge S(I)=1$ by the tangent
inequality at $B$. For $\zeta>1$ both inequalities reverse.
These curvature properties follow from the eigenvalue Hessian,
which at $x$ in direction $v$ is $(\zeta-1)M_\zeta(x)$ times the variance of
$v_i/x_i$ with weights $x_i^\zeta/\sum_j x_j^\zeta$, and from
\eqref{eq:spectral}. At $\zeta=1$ use the smooth continuation in
\eqref{sl:int}. This gives another route to $W(\tau)\le e^{-\tau}W(0)$.
For $s<1$ the trace of $B^s$ has additional second derivative terms,
which motivates the calculation in Section~\ref{sec:slow}.

\clearpage
\CFwhere{10\enspace / \enspace The trace-free equation}
\compacttext
\subsection{An integrable error in the trace-free equation}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:local:expansion:3-3}
\CFstep{3.3}{Remove translations}
A change of center contributes a first harmonic. Removing it allows the \CFuse{sl:cor}{direct estimate} to supply an integrable error in the energy inequality.
The role of the second harmonic is already apparent in
Schn\"urer's linearization for the inverse Gauss curvature flow of
surfaces \cite[Section 11]{Sn2}. For a related use of mode estimates
in a different ambient geometry, see Wang, Wei and Zhou
\cite[Section 7.3, Proposition 7.5]{WWZ}. Here we apply the spectral
gap to a trace-free tensor. This removes translations without a
choice of moving center.
To isolate the first spherical harmonic degree that changes radius differences, set
\[
 y_i=x_i/R,\qquad \bar M=M_\zeta(y)=M/R,\qquad Z=B-\tfrac13(\tr B)g,\qquad
 \kappa_0=\tfrac12 s(1+s).
\]
Here and below all norms and integrals in the normal variable use the
fixed metric $g$ of $\sph$. Dividing \eqref{sl:speed} by $R^s$ bounds
$S(B)=\bar M^s$ from below and above. For $s<1$ the two bounds are
\[
 \frac{\big(1+(r_\pm^{1-s}-1)R^{s-1}\big)^{1/(1-s)}}
      {1+(a_\mp-1)R^{s-1}},
\]
with the lower sign for the lower bound. Thus $\bar M=1+O(R^{s-1})$.
For $s=1$ the bounds are the positive constants $r_\pm/a_\mp$.
Since $\min_i y_i\le \bar M\le\max_i y_i$, \eqref{sl:rates} implies
\[
 \max_i |y_i/\bar M-1|\le e^{D_*}-1=O(R^{-\kappa_0}).
\]
The eigenvalues of $B$ therefore stay in a compact subinterval of
$(0,\infty)$ and $|Z|=O(R^{-\kappa_0})$. At $\bar M g$, symmetry and homogeneity
give $DS(\bar M g)=(s/3)\bar M^{s-1}g^{-1}$. In particular the dependence on $\bar M$
drops out when $s=1$. Smoothness on the compact range gives
\begin{equation}\label{eq:baseconv}
 |\dot S-(s/3)g^{-1}|+|\Theta-s|+|Z|\le C e^{-\eta\theta},\qquad
 \eta=\begin{cases}\min(\kappa_0,1-s),&s<1,\\1,&s=1.\end{cases}
\end{equation}

Write $f=|Z|^2$. By Codazzi, $\nabla^i Z_{ij}=\tfrac23\nabla_j\tr B$.
Thus $|\nabla B|^2=|\nabla Z|^2+\tfrac34|\operatorname{div} Z|^2\le\tfrac{13}4|\nabla Z|^2$, and boundedness of
$D^2S$ gives $|\nabla \dot S|\le C|\nabla Z|$ and $|Q|\le C|\nabla Z|^2$.
Taking the trace-free part of \eqref{eq:Bnormalized} and differentiating
the squared norm yields
\begin{align*}
 \mathcal L Z&=-(1+\Theta)Z+Q^\circ,\\
 \partial_\theta f-\nabla_k(\dot S^{kl}\nabla_l f)
 &=-2(1+\Theta)f-2\dot S^{kl}\langle\nabla_k Z,\nabla_l Z\rangle
\\
 &\quad +2\langle Z,Q\rangle-(\nabla_k \dot S^{kl})\nabla_l f .
\end{align*}
The last two terms are bounded in absolute value by
$C|Z||\nabla Z|^2$. Thus for $\mathfrak e(\theta)=C e^{-\eta\theta}$, increasing
$C$ if necessary, we have
\begin{equation}\label{sl:energy}
 \partial_\theta f-\nabla_k(\dot S^{kl}\nabla_l f)
 \le -2(1+s-\mathfrak e(\theta))f-2(s/3-\mathfrak e(\theta))|\nabla Z|^2 .
\end{equation}

\clearpage
\CFwhere{10\enspace / \enspace The first effective harmonic}
\normaltext
\subsection{The spectral gap and the uniform decay rate}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:local:expansion:3-4}
\CFstep{3.4}{Recover both rates}
The first spherical harmonics represent translations. The next eigenspace gives the exponent \(1+5s/3\) for the spread.
The trace-free Hessian $Z=(\nabla^2 \bar h)^\circ$ satisfies
\begin{equation}\label{sl:gap}
 \int_{\sph}|\nabla Z|^2\ge 2\int_{\sph}|Z|^2 .
\end{equation}
Indeed, contracting the commutation identity above with $g^{kl}$ gives
$\Delta B=\nabla^2\tr B+3B-(\tr B)g$. Using $\tr B=\Delta \bar h+3\bar h$,
we obtain $\Delta Z=(\nabla^2\Delta \bar h)^\circ+6Z$, where $\Delta$
on tensors is the rough Laplacian. Write $\bar h=\sum_{j\ge0} \bar h_j$ in
spherical harmonics with $-\Delta \bar h_j=\Lambda_j \bar h_j$ and
$\Lambda_j=j(j+2)$. Constants and restrictions of linear functions
both have zero trace-free Hessian. For $j\ge2$,
$Z_j=(\nabla^2 \bar h_j)^\circ$ satisfies
$-\Delta Z_j=(\Lambda_j-6)Z_j$. These tensors are orthogonal for
distinct $j$ by integration by parts. The smallest remaining eigenvalue
is $8-6=2$, proving \eqref{sl:gap}.

For $\theta\ge\theta_0$ large enough that $\mathfrak e(\theta)<s/6$, integrate
\eqref{sl:energy} over the sphere and apply \eqref{sl:gap}. With
$\kappa=1+5s/3$ this gives
\begin{align*}
 \frac{\dd}{\dd\theta}\|Z\|_2^2
 &\le -2\big(\kappa-3\mathfrak e(\theta)\big)\|Z\|_2^2,\\
 \|Z(\theta)\|_2&\le
 \exp\left(3\int_{\theta_0}^{\infty}\mathfrak e(v)\,\dd v\right)
 e^{-\kappa(\theta-\theta_0)}\|Z(\theta_0)\|_2 .
\end{align*}
The integral of the error stays finite, so the exponent is exactly $\kappa$ in this bound.

\route{Reading the exponent}{Constants change the radius of a sphere. Degree-one harmonics translate it. Both disappear from the trace-free radii. For degree two the scalar eigenvalue on \(\mathbb S^3\) is \(2(2+2)=8\). The linearized normalized speed therefore has coefficient \((s/3)(3-8)-1=-1-5s/3\) in this mode. The energy estimate keeps that exponent despite the perturbation.}

\begin{center}
\small\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}ccll@{}}
\toprule
Degree \(j\)& \(\Lambda_j\) & Effect on \(B\) & Effect on \(Z\)\\\midrule
\(0\)&0& Uniform scale & Zero\\
\(1\)&3& No change under translation & Zero\\
\(2\)&8& First change in shape & \(-\Delta Z_2=2Z_2\)\\
\(3\)&15& Higher mode & \(-\Delta Z_3=9Z_3\)\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\CFwhere{10\enspace / \enspace From energy to the uniform norm}
\normaltext
\resumetext{The \(L^2\) estimate has exponent \(\kappa=1+5s/3\). To recover \(D_*\), we need the same exponent for the maximum of \(Z\).}
\emph{From the integral to the maximum.}
For late times choose $\mu>0$ with $\dot S\ge\mu g^{-1}$ and
$\partial_\theta f-\nabla_k(\dot S^{kl}\nabla_l f)\le-\mu|\nabla Z|^2$.
For $\varepsilon_0>0$ put $v=f+\varepsilon_0$. Multiply this inequality by
$qv^{q-1}$, $q\ge1$, and integrate by parts. Since
$|\nabla v|^2\le4v|\nabla Z|^2$, we get
\[
 \frac{\dd}{\dd\theta}\int_{\sph} v^q
 +\mu\,\frac{4(q-1)+1}{q}\int_{\sph}|\nabla v^{q/2}|^2\le0 .
\]
In particular the coefficient is at least $\mu$, even for $q=1$.
Let $I_r=[\theta-r,\theta]$, $\mathcal C_r=\sph\times I_r$ and
$1/2\le r'<r\le1$. Start the integration at a time in
$[\theta-r,\theta-r']$ at which $\int v^q$ is at most its average over
that interval. Setting $\phi=v^{q/2}$ gives
\[
 \sup_{I_{r'}}\int_{\sph}\phi^2+
 \int_{\mathcal C_{r'}}|\nabla \phi|^2
 \le \frac{C}{r-r'}\int_{\mathcal C_r}v^q .
\]
At each time, H\"older's inequality and the Sobolev inequality on $\sph$
give $\int |\phi|^{10/3}\le\|\phi\|_2^{4/3}\|\phi\|_6^2
\le C\|\phi\|_2^{4/3}(\|\nabla \phi\|_2^2+\|\phi\|_2^2)$. Integrating in time
therefore yields
\[
 \|v\|_{L^{5q/3}(\mathcal C_{r'})}
 \le \left(\frac{C}{r-r'}\right)^{1/q}\|v\|_{L^q(\mathcal C_r)}.
\]
Use successive radii $r_j=1/2+2^{-j-1}$ and powers $q_j=(5/3)^j$,
starting at $j=0$. The product of constants converges since
$\sum_{j\ge0}(1+j)/q_j<\infty$. Letting $\varepsilon_0\downarrow0$ gives
$\max_{\sph} f(\theta)\le C\int_{\mathcal C_1} f=O(e^{-2\kappa\theta})$.

On the compact range of the $y_i$, their logarithmic spread is
comparable to $|Z|$. Taylor expansion \eqref{sl:taylor} at
$\tr B/3$ gives $w=R^s u(y)\asymp R^s |Z|^2$ for late times,
where $\asymp$ denotes two positive constant bounds. Consequently
\begin{equation}\label{sl:sharp}
 D_*=O(R^{-\kappa}),\qquad W=O(R^{s-2\kappa})=O(R^{-2-7s/3}).
\end{equation}

\clearpage
\CFwhere{10\enspace / \enspace Sharpness for each fixed speed}
\normaltext
\subsection{Attainment of both decay exponents}\label{attain}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:local:expansion:4}
\CFstep{4}{A nonzero projection}
It remains to produce initial data whose projection on the leading mode survives the nonlinear evolution.
Fix $\zeta\in\R$ and $0<s\le1$. Let $Y$ be a real spherical harmonic
of degree two with $\|Y\|_2=1$ and choose
$\bar h(\cdot,0)=1+\varepsilon Y$. For sufficiently small $\varepsilon>0$
this function is positive and $\nabla^2\bar h+\bar h g$ is positive definite.
It is the support function of a smooth strictly convex body, by the
parametrization $X=\bar h n+\nabla \bar h$ at $R=1$.

We record the dependence of the preceding estimates on $\varepsilon$.
Initially $a_\pm,r_\pm=1+O(\varepsilon)$ and
$W(0)=O(\varepsilon^2)$ by \eqref{sl:taylor}.
Equations \eqref{sl:spheres} and \eqref{sl:speed} give
\[
 |\bar h-1|+|\bar M-1|\le C\varepsilon R^{s-1}.
\]
In the integration of \eqref{sl:decay} the constants of
Corollary~\ref{sl:cor} stay bounded as $a_\pm,r_\pm\to1$.
In particular $W(\tau)\le C\varepsilon^2 R^{-s^2}$ and
$\min S(x)\ge cR^s$ for all $\tau\ge0$. Hence the smallness condition
for \eqref{sl:logbound} holds from time zero and
$D_*\le C\varepsilon R^{-\kappa_0}$. The bound in \eqref{eq:baseconv} and
the error $\mathfrak e(\theta)$ in \eqref{sl:energy} can now both be taken to be
$C\varepsilon e^{-\eta\theta}$. Taking $\theta_0=0$ in the energy estimate
gives
\begin{equation}\label{sl:pert}
 \|Z(\theta)\|_2\le C\varepsilon e^{-\kappa\theta}
\end{equation}
with $C$ independent of sufficiently small $\varepsilon$.

Let $\bar h_0$ be the spatial average of $\bar h$ and put $U=B-\bar h_0 g$.
The degree-one component of $\bar h$ contributes nothing to $B$.
For $j\ge2$ set $U_j=\nabla^2\bar h_j+\bar h_j g$. The integrated Bochner
identity on the round sphere gives
$\|\nabla^2\bar h_j\|_2^2=(\Lambda_j^2-2\Lambda_j)\|\bar h_j\|_2^2$.
Expanding the square and then subtracting the trace part gives
\[
 \|U_j\|_2^2=(\Lambda_j-1)(\Lambda_j-3)\|\bar h_j\|_2^2,\qquad
 \|Z_j\|_2^2=\tfrac23\Lambda_j(\Lambda_j-3)\|\bar h_j\|_2^2.
\]
Orthogonality of the trace and trace-free parts across distinct
degrees gives $\|U\|_2^2\le\tfrac32\|Z\|_2^2$.

Indeed, for each \(j\ge2\) the ratio of the two squared-norm coefficients is \(3(\Lambda_j-1)/(2\Lambda_j)<3/2\). This estimate controls the quadratic Taylor remainder in the projection onto \(Y\).

\clearpage
\CFwhere{10\enspace / \enspace A surviving degree-two mode}
\normaltext
\resumetext{The error is quadratic in the size of the perturbation. Projecting onto the prescribed harmonic \(Y\) isolates the leading coefficient.}
Now project $\bar h_\theta=S(B)-\bar h$ onto $Y$. Taylor expansion at $\bar h_0 g$
gives $S(B)=\bar h_0^s+(s/3)\bar h_0^{s-1}\tr U+O(|U|^2)$.
Since $Y$ has zero mean and $\Delta Y=-8Y$, the coefficient
$z(\theta)=\int_{\sph}\bar h Y$ with $z(0)=\varepsilon$ solves
\[
 z'+\left(1+\tfrac{5s}{3}\bar h_0^{s-1}\right)z=J(\theta),\qquad
 |J(\theta)|\le C\|U\|_2^2\le C\varepsilon^2e^{-2\kappa\theta}.
\]
The line segment from $\bar h_0 g$ to $B$ stays in a fixed compact spectral interval. The Taylor constant is uniform, and $Y$ is bounded.
Write $L(\theta)=\tfrac{5s}{3}\int_0^\theta(\bar h_0^{s-1}-1)\,\dd v$,
evaluating $\bar h_0$ at time $v$. For $s<1$ the integrand is
$O(\varepsilon e^{-(1-s)v})$ and for $s=1$ it vanishes. Thus
$L(\infty)$ exists and $\sup|L|=O(\varepsilon)$. Integrating gives
\[
 \lim_{\theta\to\infty} e^{\kappa\theta}z(\theta)
 =e^{-L(\infty)}\left(\varepsilon+
   \int_0^\infty e^{\kappa v+L(v)}J(v)\,\dd v\right)
 =\varepsilon+O(\varepsilon^2)>0 .
\]
The formula for $\|Z_2\|_2$ shows that
$\|Z\|_\infty\ge c\|Z\|_2\ge c'|z|$. For each of these initial
hypersurfaces the two comparisons preceding \eqref{sl:sharp} give
$D_*\asymp R^{-\kappa}$ and $W\asymp R^{-2-7s/3}$ as $\tau\to\infty$.
Thus neither exponent can be increased for all initial hypersurfaces,
at any fixed order and degree in the slow strip. This completes
Theorem~\ref{E}.

\vfill\back{E}{the two sharp rates}

\clearpage
\CFwhere{10\enspace / \enspace An explicit expanding solution}
\compacttext
\subsection{An explicit solution at order and degree minus one}\label{merid}
At $(\xi,\sigma)=(-1,-1)$ use $\tau$ for the physical time of
\eqref{eq:atlas}. The outward speed is $-F_{-1}^{-1}=\sum_i1/\lambda_i$.
The support equation is $h_\tau=\Delta h+3 h$, as in Smoczyk \cite[Theorem 1.1 and Remark 1.2]{Sm}.
Here there is also a simple global MPF of degree $-2$,
$w_{\rm var}(\lambda)=u_{\rm var}(x)=\sum_i(x_i-\bar x)^2$ with $\bar x=\sum_i x_i/3$.
Indeed $\partial_i u_{\rm var}=2(x_i-\bar x)$ gives the
extremal signs and $C_-=-6w_{\rm var}$ by \eqref{eq:minus}.
Its matrix Hessian is twice the orthogonal projection onto trace-free
matrices, whereas the speed is linear in the radii. By
Lemma~\ref{lem:inv} the gradient contribution is nonpositive on the
whole tensor space. Thus $\max_{\Sigma_\tau}w_{\rm var}\le e^{-6\tau}\max_{\Sigma_0}w_{\rm var}$.

For $z=n_4$ we have $\Delta z=-3z$ and $|\nabla z|^2=1-z^2$.
Hence $\Delta(4z^2-1)=-8(4z^2-1)$ and an explicit solution is
\[
 e^{-3\tau}h=1+\varepsilon(4z^2-1),\qquad \varepsilon=\tfrac4{25}e^{-8\tau}.
\]
Using $\nabla^2 z=-zg$, the normalized radii are
$1-\varepsilon(1+4z^2)$ twice and $1+\varepsilon(7-12z^2)$ once.
All are at least $1-5\varepsilon\ge1/5$.
The formula for $X$ gives the normalized meridian, with $z=\cos\varphi$,
\begin{equation}\label{eq:meridian}
 \big(\sin\varphi\, [1-\varepsilon(1+4z^2)],\
          z[1+\varepsilon(7-4z^2)]\big).
\end{equation}
Figure~\ref{fig:meridians} shows this degree-two mode.
The normalized flow \eqref{eq:normalized} has one third of this speed.
Its time is therefore $3\tau$, so $R=e^{3\tau}$ and $\varepsilon=(4/25)R^{-8/3}$.
The largest normalized radius difference is $8\varepsilon$ at
the equator. Thus $D_*=8\varepsilon+O(\varepsilon^2)$. For the MPF \eqref{sl:profile},
\eqref{sl:taylor} gives $W=(64/3)R\varepsilon^2+O(R\varepsilon^3)$.
These are the two rates in \eqref{sl:sharp} at $s=1$.
\placefig{meridians}{Meridian sections of the normalized expanding hypersurface approach a circle.}{\textbf{An expanding hypersurface in normalized coordinates.}\enspace Each solid curve is \eqref{eq:meridian} reflected across its axis.
The dashed circle has unit radius. The marked pole has height
$1+3\varepsilon$, and its excess over one halves in each step.
The labels give time $\tau$ for the unnormalized speed. \CFprog{19}}{fig:meridians}

%% file: comparison.tex
\clearpage
\CFwhere{11\enspace / \enspace What the computations establish}
\normaltext
\section{Proved bounds and numerical comparisons}\label{sec:explore}
At \((1,3.6)\) the bounds of Theorem~\ref{C} give no classification. Two numerical comparisons quantify the separation. The first retains just one necessary inequality. The second keeps all the inequalities but tests one function at finitely many triples. Neither enters Theorems~\ref{A}--\ref{E}. Throughout, \(m=\zeta\ge0\) and \(s>1\).
\subsection{Comparison along a median}
For $m>0$ the right side of \eqref{eq:ode} tends uniformly on
$0\le q\le1$ to $q-sq^2$ as $\ell\to-\infty$. Hence a solution of
the inequality in $0<q<1$ must satisfy
$\limsup_{\ell\to-\infty}q(\ell)\le1/s$. Indeed above $1/s+\varepsilon$
on a sufficiently far left half-line one would have
$q_\ell\le-c_\varepsilon<0$. Following such a point backwards stays
above the threshold and exceeds one in finite distance.

For a numerical comparison, replace the inequality by equality,
initialize at $q=1/s$ and use a finite starting point
\[
 \ell_0=\max\{-14/\min(1,m),-24+\log\min(1,m)\}.
\]
The script \texttt{anc/explore/ode.py} uses fourth-order Runge--Kutta
steps capped by $0.009$, reducing the step near $q=1$ and $\ell=0$.
A negative value is recorded as failure, including a search at
near-zero local minima. A value above $1-10^{-5}$ or arrival at
$\ell\ge-10^{-8}$ without failure is recorded as passage. We bisect
in $s$ for 33 steps. Repeating at 16 orders with $\ell_0$ moved 18 units
to the left and step cap $0.0025$ changed the values by less than
$4\cdot10^{-8}$. This is a sensitivity test. It gives no rigorous
enclosure for a singular initial condition or a tangency.

\scopebox{Proof status}{The limit superior bound is analytic. The finite starting point, stopping rules and bisections below the bound are choices in the numerical experiment. They do not prove an exclusion.}

\clearpage
\CFwhere{11\enspace / \enspace The finite grid}
\normaltext
\subsection{Testing a fixed rational function}
For the other experiment take the profile \eqref{rat:profile} and
test triples $(e^{-a-b},e^{-b},1)$ with $a,b$ independently taking
100 nonuniform values in $[0,14]$. Omitting the origin leaves
$9\,999$ triples, including both double-curvature sides.
The reaction for contraction follows from \eqref{rat:BC} and the
certificate for $C_0$, independently of $m$. The program checks
the expansion reaction, both derivative signs, $E$ and the three
restricted matrices, using floating point arithmetic. After 14 bisections
in $[1,5]$ it tests nine further equally spaced interior powers.
The precise grid and tolerances are in \texttt{anc/explore/raster.py}.
A separate implementation checks the formulas on 960 tests.
\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$m$ & Proved through & Grid value & Median comparison & Excluded from\\
\midrule
0&1.50&1.320068&1.500000\rlap{$^{*}$}&$>1.50$\\
1&3.50&3.500244&3.766184&3.7662\\
2&4.30&4.302734&5.999633&6.66\\
3&4.30&4.317871&8.242703&9.30\\
4&4.30&4.318359&10.489980&11.96\\
5&4.30&4.318359&12.739398&14.62\\
6&4.30&4.318359&14.990043&17.28\\
\bottomrule
\end{tabular}
\end{center}
Here $s>1$ and both directions are included. The asterisk denotes an
analytic value. The grid column reports the last accepted lower
endpoint. The digits identify a calculation. They convey no error bound. The first row shows a known shortfall of this particular
profile compared with \eqref{gau:formula}.

\para{Reading the first two rows.}
At $m=0$ we know exactly where the MPF region ends, yet the grid
stops well before $1.5$. The Gauss profile of Section~\ref{sec:gauss}
goes further. At $m=1$ the grid stops only slightly above $3.5$.

Only the integer certificate in Section~\ref{sec:rational} controls the continuum of triples for this profile. In particular the grid value \(3.500244\) does not improve the proved endpoint \(3.5\).

\clearpage
\CFwhere{11\enspace / \enspace Noninteger orders and dual sets}
\compacttext
\subsection{Between integer orders}
Changing $m$ in the rational calculation changes the speed and its
derivatives, while $\Psi$ in \eqref{rat:profile} stays fixed. At noninteger
orders the divided differences of $x_i^{m-1}$ are generally no longer
polynomials in the gaps. The following entries therefore have a different
status from the integer certificates in Section~\ref{sec:rational}.
\begin{center}\small
\begin{tabular}{@{}rrrr@{}}
\toprule
$m$ & Grid value & Median comparison & $B(m)$, rounded\\
\midrule
0.05 &1.384521 &1.640828 &1.711322\\
0.10 &1.453857 &1.760599 &1.899040\\
0.25 &1.696045 &2.101036 &2.434593\\
0.50 &2.230469 &2.656290 &3.299038\\
0.75 &2.830078 &3.210609 &4.151926\\
1.50 &4.181885 &4.881112 &6.689572\\
2.50 &4.315430 &7.120428 &10.058431\\
3.50 &4.318115 &9.365986 &13.422358\\
\bottomrule
\end{tabular}
\end{center}
At $m=1/2$, \eqref{eq:half} improves $s<B(1/2)=2+3\sqrt3/4$
to the necessary condition $s<2.77$.
The two smaller numbers in that row do not certify existence or
nonexistence. At the geometric-mean axis the upper bound does give a
one-sided limit statement. If $m_j\downarrow0$ and $s_j>1$ admit global
MPFs, then $\limsup s_j\le3/2$. This follows by taking the upper
limit of $s_j<B(m_j)$.
\subsection{The two sets of admissible magnitudes}
For \(m\ge0\) write
\begin{equation}\label{eq:sets}
 I_+(m)=\{s>1:(m,s)\in\Atlas\},\qquad
 I_-(m)=\{s>1:(-m,-s)\in\Atlas\}.
\end{equation}
The Gauss line gives $I_+(0)=I_-(0)=(1,3/2]$. At $m=1$ we have only
\[
  (1,3.5]\subseteq I_\pm(1)\subseteq(1,3.7662).
\]
The shared bounds come from a construction that satisfies both
reactions and an obstruction that uses neither. These bounds alone do not identify the two sets for positive \(m\). Interpolation in Section~\ref{sec:rational} concerns a specified family of profiles. Every nonempty set in \eqref{eq:sets} has finite supremum by Proposition~\ref{pr:finite} and Theorem~\ref{B}. The Gauss line attains its endpoint.

\clearpage
\CFwhere{11\enspace / \enspace The numerical comparison}
\normaltext
\subhead{Reading the experiments against the atlas}
Follow the column \(\xi=1\) upward from the end of the solid bar at \(3.5\).
The circle marks the median comparison. Just above it lies the proved
cutoff \(3.7662\) from \hyperref[pr:upper]{Proposition~\ref*{pr:upper}}.
\medskip
\placefig{numerical}{The dotted area marks finite grid tests. The median comparison is overlaid on the proved intervals. The pale regions do not certify existence or exclusion.}{\textbf{Numerical comparison.}
The dotted area records the finite grid test for
\eqref{rat:profile}. The plain light blue region extends to the median curve.
The circles on that curve show values listed in Section~\ref{sec:explore}.
Use Figure~\ref{fig:cert} for proved exclusions. \CFprog{17} \CFprog{18}}{fig:conj}

\scopebox{Two checks at \(m=1\)}{The grid returns \(3.500244\). Its excess over \(3.5\) is \(0.000244\), about one final bisection step \(4/2^{14}\). The median comparison \(3.766184\) is \(0.000016\) below the proved obstruction. Neither difference is an error bound.}

\vfill\back{fig:cert}{the proved regions}

\clearpage
\CFwhere{11\enspace / \enspace What the two cubic speeds tell us}
\normaltext
\subsection{The two cubic speeds revisited}
\route{The next integer power}{For \(H^4\) the order-one barrier excludes every global MPF. Between the two integer powers, \(s=3.6\) lies above the grid value \(3.500244\) and below the median comparison \(3.766184\). These numbers classify neither \(H^{3.6}\) nor its dual speed \(-(\sum_i1/\lambda_i)^{3.6}\).}

\route{One column further}{At \(\xi=2\) the proved bar reaches \(4.3\) and exclusion starts at \(6.66\). Thus the powers five and six of \(|A|\) both lie between the bounds. The dotted curve near \(5.999633\) puts the two powers on opposite sides in Figure~\ref{fig:conj}. Its distance from six supplies no rigorous error estimate.}

\subhead{The distinction at degree three}
The triple \((1,3,3)\) tests one specific function. For \(H^3\), the direction \((0,1,-1)\) produces a positive contribution for \(\psi\). The same direction remains critical by symmetry. The explicit substitution on \hyperref[cubicfail]{page~\pageref*{cubicfail}} shows how the rational correction reverses that sign. Proposition~\ref{rat:shortthm} verifies a replacement throughout the positive cone. In particular its bound \(w\ge4(c-a)^2\) controls the difference of the extreme curvatures on the entire flow.

The obstruction for \(K\) has a different quantifier. At order zero the median argument forces \(s\le3/2\) for any global MPF. Gauss curvature has \(s=3\). Nevertheless the results of Andrews, Guan and Ni~\cite{AGN} and Brendle, Choi and Daskalopoulos~\cite{BCD} give round convergence. For \(H^3\), the point-extinction result in Section~\ref{ptcheck} supplies the extra hypothesis in Proposition~\ref{pr:round}.

\begin{mainresult}{Degree three\enspace · \enspace \jump{fig:entry}{Figure 1}}
Both \(K\) and \(H^3\) shrink smooth closed connected strictly convex hypersurfaces in \(\R^4\) to round points. Of the two, only \(H^3\) admits a global maximum-principle function in the sense of Definition~\ref{def:mpf}.
\end{mainresult}

%% file: contributions.tex
\clearpage
\CFwhere{Notes\enspace / \enspace Contributions and verification}
\normaltext
\phantomsection\label{credits}\label{sec:origin}\section*{Author contributions}
\addcontentsline{toc}{section}{Author contributions}
Martin Franzen (Aalen University) formulated the questions during his doctoral research and returned to them in the course of his work as a digital learning manager. His dissertation~\cite[Sections 1.4.2--1.4.3]{Diss} and earlier work on pinched hypersurfaces~\cite{FP} provide the starting point for the comparison of the two cubic flows.

\subhead{Acknowledgments}
The computational appendix to the earlier preprint~\cite{FP} was written by Martin Franzen, Martin Westerholt-Raum and Ferdinand Kuhl. The three-pair test in §\ref{sec:pairs} doubles the sum of Schnürer’s surface function~\cite[arXiv v2, (3.2)]{Sn1} over the pairs. The triangles in Figure~\ref{fig:cert} mark the earlier pinching results in~\cite{FP}. The analytic results used for point extinction, regularity and expansion are credited at the respective steps in Sections~\ref{sec:round} and~\ref{sec:exp}.

\medskip
\CFai
\medskip
\subhead{Computations and review status}
\jump{app:checks}{Appendix G} lists the programs that reproduce the exact finite checks for the barrier, fixed function, Gauss profile, mixture, rational corrections and three-pair test. All eleven checks passed on rerunning the supplied programs with assertions enabled. The two Gauss implementations agree coefficient by coefficient.

The numerical comparisons of Section~\ref{sec:explore} use separate programs. Their outputs and the instructions for rebuilding the figures are listed in \texttt{anc/README.yaml}. No theorem relies on a floating-point sign decision.

The analytic reductions and the proofs await independent human verification.

%% file: appendices.tex
\clearpage
\CFwhere{A\enspace / \enspace The mixed coefficient}
\normaltext
\section{The mixed sign at repeated radii}\label{app:mixed}
\resumetext{For Lemma~\ref{sl:E}, order the radii as \(A\le B\le C\) and use \(J(t)=t^{1-\zeta}\), \(R=R_\varepsilon\), \(\varepsilon=s-\zeta\) from Section~\ref{sec:slow}. The target is \eqref{sl:Ebound}.}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:18}
\CFproofhead{cf:item:18}{Lemma~\ref*{cf:item:18}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:appendices:6}
Pair the divided differences before taking the limit at coincident radii. This keeps the strict sign visible at a tie.
\begingroup
Suppose first $A<B<C$. For distinct indices $i,j,k$, \eqref{sl:first}
yields
\begin{align*}
 u_k S_i-S_k u_i
 &=s\rho x_k^{\zeta-1}x_i^{\zeta-1}\big(R(x_k)-R(x_i)\big),\\
 \frac{u_k S[i,j]-S_k u[i,j]}{s\rho(ABC)^{\zeta-1}}
 &=\frac{J(x_j)\big(R(x_k)-R(x_i)\big)}{x_i-x_j}\\
 &\quad-\frac{J(x_i)\big(R(x_k)-R(x_j)\big)}{x_i-x_j}.
\end{align*}
Set $U=R(B)-R(A)>0$ and $V=R(C)-R(B)>0$. The three pairs $(A,B)$,
$(A,C)$ and $(B,C)$ contribute, respectively,
\begin{equation}\label{sl:three}
\begin{aligned}
 \frac{E^{S,u}}{2s\rho(ABC)^{\zeta-1}}
 &=
 \frac{VJ(A)-(U+V)J(B)}{B-A}
 -\frac{UJ(C)+VJ(A)}{C-A}\\
 &\quad+\frac{UJ(C)-(U+V)J(B)}{C-B}.
\end{aligned}
\end{equation}
The relative position of $B$ between $A$ and $C$ and the relative
position of its image under $R$ enter separately. Write
\[
 h=\frac{B-A}{C-A},\qquad \gamma=\frac{U}{U+V}.
\]
After multiplication by $(C-A)h(1-h)$ the coefficient of $VJ(A)$ is
$(1-h)-h(1-h)=(1-h)^2$, that of $UJ(C)$ is $h-h(1-h)=h^2$, and
that of $-(U+V)J(B)$ is one. Hence
\begin{equation}\label{sl:mix}
 \frac{E^{S,u}}{2s\rho(ABC)^{\zeta-1}}
 =\frac{\mathcal D_\varepsilon(C,A)}{h(1-h)}
 \left(\gamma h^2 J(C)+(1-\gamma)(1-h)^2J(A)-J(B)\right).
\end{equation}

\clearpage
\CFwhere{A\enspace / \enspace A bound before taking limits}
\normaltext
\resumetext{We bound the two positive terms in \eqref{sl:mix} separately. This is the step that uses both \(s>0\) and \(s\le1\).}
For $\varepsilon_+=\max(\varepsilon,0)$ and $\varepsilon_-=\max(-\varepsilon,0)$ we have
\begin{equation}\label{sl:theta}
 \gamma\le (B/C)^{\varepsilon_+},\qquad
 1-\gamma\le (A/B)^{\varepsilon_-}.
\end{equation}
Indeed, for $\varepsilon>0$ the only nontrivial inequality is
\[
 \gamma=\frac{B^\varepsilon-A^\varepsilon}{C^\varepsilon-A^\varepsilon}
 \le\frac{B^\varepsilon}{C^\varepsilon},
\]
which follows by cross multiplication since
$A^\varepsilon(C^\varepsilon-B^\varepsilon)\ge0$. For $\varepsilon<0$ put $q=-\varepsilon$ and use
\[
 1-\gamma=\frac{B^{-q}-C^{-q}}{A^{-q}-C^{-q}}
       =\left(\frac AB\right)^q\frac{C^q-B^q}{C^q-A^q}
       \le\left(\frac AB\right)^q .
\]
Both bounds are immediate at $\varepsilon=0$.

Since $C(B-A)\le B(C-A)$, we have $h\le B/C$. Thus
\begin{align*}
 \gamma h\,\frac{J(C)}{J(B)}
 &\le (B/C)^{\varepsilon_++\zeta}=(B/C)^{\max(\zeta,s)}\le1,\\
 (1-\gamma)\,\frac{J(A)}{J(B)}
 &\le (A/B)^{\varepsilon_-+1-\zeta}=(A/B)^{1-\min(\zeta,s)}\le1 .
\end{align*}
Here $s>0$ controls the first exponent and $s\le1$ controls the
second, with no restriction on $\zeta$. The parentheses in \eqref{sl:mix}
are therefore bounded above by
\[
 J(B)\big(h+(1-h)^2-1\big)=-h(1-h)J(B).
\]
Cancellation of $h(1-h)$ gives \eqref{sl:Ebound} before taking any
limits. The two sides of the resulting inequality are continuous,
and the upper bound remains strictly negative at $A=B$, $B=C$ and
$A=B=C$.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\clearpage
\CFwhere{A\enspace / \enspace The two one-sided limits}
\normaltext
\subhead{Checking the double and triple radii}
The estimate already holds by continuity. The following independent evaluation of the limits identifies the finite contributions of the individual divided differences.
For an explicit check when $A<C$ and $B$ coincides with one endpoint,
let $\Delta=\mathcal D_\varepsilon(C,A)$ and take $\iota=-1$ when
$B=A$, $\iota=1$ when $B=C$. Then
\[
 \frac{E^{S,u}}{2s\rho(ABC)^{\zeta-1}}
 =-\big(R'(B)+2\Delta\big)J(B)+\iota(C-A)\Delta J'(B).
\]
For example, the first fraction in \eqref{sl:three} is
$V(J(A)-J(B))/(B-A)-UJ(B)/(B-A)$. As $B\downarrow A$ it tends
to $-(C-A)\Delta J'(A)-R'(A)J(A)$ and each remaining fraction
contributes $-\Delta J(A)$. As $B\uparrow C$, the last fraction
contributes $(C-A)\Delta J'(C)-R'(C)J(C)$ and the others each give
$-\Delta J(C)$. At the triple radius $r$, \eqref{sl:first} and the
diagonal Hessian give $u_k=0$, $u[i,j]=s r^{s-2}$ and
$S_k=s r^{s-1}/3$, whence $E^{S,u}=-2s^2r^{2s-3}$.

\route{A check of the powers at the diagonal}{Each of the three pairs contributes
\[
 2(0-S_k u[i,j])=-2(s r^{s-1}/3)(s r^{s-2})
             =-\tfrac23s^2r^{2s-3}.
\]
The three contributions have the same sign, so no strictness is lost in summing them.}

\vfill\back{sl:E}{Lemma~\ref*{sl:E}}

\clearpage
\CFwhere{B\enspace / \enspace The fixed profile}
\normaltext
\section{The fixed profile on bounded orders}\label{app:fixed}
\resumetext{Continuation of Proposition~\ref{pr:uniform}. Keep the logarithmic derivatives and the plane \(g^\top y=0\) of \eqref{uniform:matrix}. We need \(A_k\le0\) on this plane and \(T\le0\) in \eqref{uniform:mixed}.}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:app:fixed}

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:appendices:117}
The calculation in \CFprog{4} treats the gaps as variables. Clearing the positive denominators leaves a coefficient test on the full domain.
\emph{Enclosing the weights.}
Use scale invariance to write $\lambda=(1,1+x,1+x+y_0)$,
where $x,y_0>0$. Put $\theta_i=\phi_i/P$, $P=\phi_1+\phi_2+\phi_3$.
For each consecutive pair $(l,h)=(\lambda_j,\lambda_{j+1})$ introduce
a positive parameter $t_j$ and take
\[
 d_j=l(1+t_j),\qquad n_j=l+t_j h.
\]
For $\xi\ge0$ put $\phi=(d_1d_2,n_1d_2,n_1n_2)$, and for $\xi\le0$
put $\phi=(n_1n_2,d_1n_2,d_1d_2)$. These choices cover the required
weights up to limits, since $(h/l)^{|\xi|}\in[1,h/l]$, the closure
of the range of $n_j/d_j$.
For fixed weights the matrix in \eqref{uniform:matrix} depends
affinely on $\xi$ and $s$. Thus for $-1\le\xi\le0$ we test all three
blocks at $\xi=-1,0$ and $s=0,1$. For $0\le\xi\le1$ we do this for
$k=1,2$ at $\xi=0,1$ and $s=0,1$. This gives twenty matrices.
The endpoint $s=0$ is used only in the normalized expression.
For \eqref{uniform:mixed} the two choices of $\phi$ suffice.

For $k=3$ and $0<\xi<1$ put $\xi=r/(1+r)$, $r>0$, and retain
the dependence of $\phi$ on $\xi$ by replacing the previous pair with
\[
 d_j=l+h+2t_jl+2r(1+t_j)l,\qquad
 n_j=l+h+2t_jl+2r(1+t_j)h .
\]
Indeed, with $\vartheta=(h-l)/(h+l)$,
\[
 \frac{1+\xi\vartheta}{1-\xi\vartheta}
 \le(h/l)^\xi\le 1+\xi(h/l-1).
\]
The first bound follows from concavity of $\tanh$ on $[0,\infty)$
applied to $\tfrac12\log(h/l)$, and the second from concavity of
$z^\xi$. These are the endpoint values of $n_j/d_j$ as $t_j$ ranges
from zero to infinity. Testing $s=0,1$ now adds just two matrices.

\clearpage
\CFwhere{B\enspace / \enspace The determinant check}
\normaltext
\resumetext{For each weight enclosure we clear the positive factors. A determinant and one reference direction determine the sign on the critical plane.}
\emph{The integer certificate.}
Let $L_2=1$, $L_1=L_3=x+y_0$, and let $d=1+r$ in the last two
matrices and $d=1$ otherwise. Form
\[
 N_k=L_k d D_0^2 P^2 A_k,\qquad
 J_k=g^\T\adj(N_k)g,\qquad
 J_* = -(x+y_0)D_0P T.
\]
These expressions are polynomials. Indeed $D_0^2 B_{ij}=
\lambda_j(D_0\partial_j g_i-g_i\partial_j D_0)$, with differentiation
before fixing the scale. In the divided differences of \eqref{uniform:matrix}
and \eqref{uniform:mixed}, the factor $\lambda_i-\lambda_j$ for
consecutive indices divides both $g_i-g_j$ and $\phi_i-\phi_j$.
For the remaining pair the factor $x+y_0$ clears the denominator.

The script \texttt{anc/uniform.py} expands these polynomials by integer
addition and multiplication. For clarity, an expansion without
polynomial division for the restricted determinant is
\[
 J_k=\sum_{(i,j,l)\ {\rm cyclic}}g_i\,
             \det\begin{pmatrix}g^\T\\(N_k)_{j,\cdot}\\(N_k)_{l,\cdot}\end{pmatrix}.
\]
All nonzero coefficients of the two $J_*$ and of the twenty-two $J_k$
are positive. The two mixed polynomials have $145$ terms each.
The first twenty determinants contain $328\,791$ terms in total
and the last two $207\,375$ each, giving $743\,541$ nonzero terms
before any common factors are removed.
At $x=y_0=t_1=t_2=r=1$ (omitting unused variables),
each $N_k$ is negative on $(g_2,-g_1,0)$. These finite tests suffice.
In an orthonormal basis with last vector $g/|g|$ the last principal
cofactor shows that $J_k/|g|^2$ is the determinant of the restricted
form. It is positive throughout the connected positive orthant.
Hence the sign of the definite form cannot change. Interpolation gives
the desired inequalities in the entire parameter range.

\vfill\back{uniform:matrix}{the critical planes}

\clearpage
\CFwhere{C\enspace / \enspace The Gauss certificate}
\compacttext
\section{Integer verification on the Gauss line}\label{app:gauss}
\resumetext{Lemma~\ref{gau:bern} requires a sign check. On \(z=(1,r,rt)\), \(0<r,t\le1\), write \(h=2\beta\in[2/3,1]\). We need strict signs away from \(r=t=1\) for the derivatives and for each restricted trace and determinant.}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:23}
\CFproofhead{cf:item:23}{Lemma~\ref*{cf:item:23}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:appendices:199}
The normalized Gauss variables put the endpoints and interior in the same polynomial test in \CFprog{5}.
\begingroup
To retain strictness at double values, the code in
\texttt{anc/gauss/verify\_all.py} uses integer coefficients, with \texttt{s} in the code for the ratio $r$.

\smallskip
\noindent\emph{Clearing denominators.}
For each of $f,U_i,B_{ij},D_{ik},L_E$ use denominator $z_1^5z_2^5$.
If $N$ is a numerator, logarithmic differentiation in $z_i$ replaces it by
$\mathcal L_i N=(z_i\partial_{z_i}-5\mathbf1_{\{i\le2\}})N$.
In particular $U_i$ has numerator $\mathcal L_i N_f$ and $B_{ij}$
has numerator $(\mathcal L_j-\delta_{ij})\mathcal L_i N_f$.
The numerators of $U_i-U_k$ and $z_iU_i-z_kU_k$ vanish for $z_i=z_k$.
This holds identically in the polynomial calculation, even for
$(i,k)=(1,3)$, by the squared factor in the correction. Divide the
corresponding numerators exactly by $z_i-z_k$ before substitution.
After restoring the factor $z_k$ in $D_{ik}$, each resulting basic numerator is homogeneous of degree twelve with
$z_1$-degree at most seven, as checked by monomial expansion.
A term $z_1^iz_2^jz_3^k/(z_1^5z_2^5)$ therefore becomes $r^{7-i}t^k$.
The bidegrees of these basic polynomials are at most $(7,12)$.

\smallskip
\noindent\emph{Interpolation in the exponent.}
The dependence of $\mathsf M_k$ on $h$ is a rank-one term
$c_k\one\one^\top$, $c_k=hU_k-3h^2f$. Its contribution to $\mathcal T_k$
is $c_k|\mathbf{b}\times\one|^2=c_k|U\times\one|^2$, where
$U=(U_1,U_2,U_3)^\top$. The remaining part is quadratic at most.
In the bordered determinant for $\mathcal Z_k$, choose the first axis parallel
to $\one$. Only entries $(1,1),(1,4),(4,1)$ can depend on $h$, with
degrees at most $2,1,1$, respectively. A determinant product containing
the first of these entries contains neither of the others. Thus $\mathcal Z_k$
also has degree at most two.

Use the scaled vector $6\mathbf{b}$ and matrix $36\mathsf M_k$, so $\mathcal T_k,\mathcal Z_k$ are
scaled by $6^4,6^6$, respectively. For any one of the resulting tests
$A$ use the degree $d=3h-2\in[0,1]$ as interpolation variable,
\begin{align*}
 A(h)&=A_L(1-d)^2+A_Md(1-d)+A_Rd^2,\\
 A_L&=A(2/3),\quad A_R=A(1),\quad
 A_M=4A(5/6)-A_L-A_R .
\end{align*}
The endpoint $h=2/3$ serves only for interpolation. As a degree check,
the program also verifies vanishing third differences of all tests
at $6h=0,1,\ldots,6$. This suffices even with the unreduced degree
bound six. In addition to these $8\cdot3$ tests we retain $f,L_E$.
All 26 polynomials have integer coefficients.

\clearpage
\CFwhere{C\enspace / \enspace Bernstein coefficients and strict signs}
\compacttext
\smallskip
\noindent\emph{The two-variable sign check.}
For bidegree $(a,c)$ use the products of the Bernstein polynomials
$\mathcal B_i^a(r)=\binom ai r^i(1-r)^{a-i}$ and $\mathcal B_j^c(t)$.
For $\sum_{\ell=0}^a A_\ell r^\ell$, the coefficient of $\mathcal B_i^a$
is $\sum_{\ell\le i}A_\ell\binom i\ell/\binom a\ell$, by expanding
$r^\ell(r+1-r)^{a-\ell}$. Apply this conversion in each variable and
multiply by $a!c!$ to clear the denominators. The following table gives
the counts and degree bounds before any subdivision. Each $\mathcal T_k,\mathcal Z_k$
row covers the three exponent coefficients and all three blocks.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
 \toprule
 Family & Tests & Bidegree bound & Rectangles in total\\
 \midrule
 $f,L_E$ &2 & $(7,12)$ &2\\
 $-6b_1,6b_3$ &6 & $(7,12)$ &6\\
 $6^4 \mathcal T_k$ &9 & $(21,36)$ &9\\
 $6^6 \mathcal Z_k$ &9 & $(28,48)$ &15\\
 \bottomrule
\end{tabular}
\end{center}
For $L_E$ the minimum unscaled Bernstein coefficient is 12.
For $f$ and the six derivative tests all coefficients are nonnegative,
and the coefficients at $(0,0),(0,12),(7,1)$ are positive. The
corresponding basis products cover, respectively, the open square,
$t=1$ with $r<1$, and $r=1$ with $0<t<1$.

For each of the 18 trace and determinant tests, take its actual
bidegree $(a,c)$. Reserve the two terms
\begin{equation}\label{gau:res}
 \gamma\left(A r^{a-2}(1-r)^2 t^c
             +B' r^a t^{c-2}(1-t)^2\right).
\end{equation}
Here $\gamma$ is the scaling factor $6^4$ or $6^6$ above, doubled for
the middle exponent coefficient. The following pairs $(A,B')$ apply
to the three blocks in order.
\[
\begin{array}{c|ccc}
 & k=1&k=2&k=3\\ \hline
 \mathcal T_k &(33696,25920)&(25920,25920)&(25920,33696)\\
 \mathcal Z_k &(1119744,559872)&(559872,559872)&(559872,1119744).
\end{array}
\]
Indeed, the unscaled Bernstein entries at $(a-2,c)$ and $(a,c-2)$
multiplied by $\binom a2$ and $\binom c2$ are $\gamma A$ and
$\gamma B'$, respectively. These equalities are checked exactly.
Set the two entries to zero before testing the remainder.
The reserved expression is strictly positive on the required domain
except at $(1,1)$.

\clearpage
\CFwhere{C\enspace / \enspace Subdivision and verification}
\normaltext
\resumetext{After reserving the terms in \eqref{gau:res} we need only nonnegative coefficients for the remainder.}
For all remainders except those of $(\mathcal Z_2)_M$ and $(\mathcal Z_2)_R$ the
coefficients are nonnegative on the whole square. The former needs a
single split in $t$ at $1/2$. For the latter use the six rectangles
\[
 \begin{split}
 &[0,1/2]\times[j/4,(j+1)/4],\qquad 0\le j\le3,\\
 &[1/2,1]\times[j/2,(j+1)/2],\qquad 0\le j\le1.
 \end{split}
\]
Here $j$ is an integer. To reproduce a half split of a row
$(a_0,\ldots,a_n)$, write down its first and last entries, replace it
by the row of adjacent averages, and repeat until one entry remains.
The first entries in forward order and the last entries in reverse
order are the two new coefficient rows. This follows by the binomial
expansion of the Bernstein basis at $r/2$ and $(1+r)/2$.
Scaling each output row by $2^n$ keeps every operation integral.
All entries of the resulting arrays are nonnegative. There are
$10\,068$ nonzero monomials before conversion and $28\,976$ entries
on the 32 terminal rectangles counted with multiplicity.
This proves the lemma, since the exponent weights are nonnegative
and do not all vanish.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\vfill\back{gau:bern}{the polynomial certificate}

\clearpage
\CFwhere{D\enspace / \enspace The quadratic mixture}
\normaltext
\section{The three leading principal minors}\label{app:mix}
\resumetext{Sufficiency in Theorem~\ref{D}. Use the scale and variables of \eqref{mix:B} with the third curvature fixed at one and \(q=\sigma-1\).}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:app:mix}

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:appendices:332}
On the enlarged domain it suffices to check the three principal minors specified in \CFprog{8}.
We show that the extension in \eqref{mix:B} is positive definite.
The following finite calculation is specified both here and in
\texttt{anc/mixture/check.py}. By positive scaling take
$(\gamma,\eta)=(0,1)$ or $(1,t)$ with $t\ge0$. Put
\[
 C_0=ab,\; U=H(ab+a+b),\; L=U-3C_0,\;
 R_0=L^3,\; N_0=6UL^2,\; J_0=-18 C_0 U(U-9C_0).
\]
Thus $\mathcal P=U/C_0$, $N=N_0/R_0$ and $J=J_0/R_0$.
Multiply the matrix of the form by $C_0 H^3 Q^2 R_0>0$.
To reproduce it set $\ell_i=\lambda_i\beta_i$,
$Z_{ki}=Q\delta_{ki}-\sigma\ell_i$, $Y_i=Q\lambda_i-\sigma H\ell_i$,
where $\delta_{ki}$ is the Kronecker symbol. The scaled entries are
\begin{align*}
 \mathsf M_{ij}={}&C_0 H(H^2R_0-N_0)
  [Q^2\lambda_i\lambda_j(\mathsf{W})_{ij}+(\sigma-2)Q\ell_i\ell_j]\\
 &+\beta_3\left[2H^3R_0\sum_k(C_0/\lambda_k)Z_{ki}Z_{kj}
                       +C_0(J_0-2N_0)Y_iY_j\right]\\
 &+2\delta_{ij}\mathbf1_{\{i<3\}}C_0 H Q^2
    [H^2 R_0(\beta_i(1+\lambda_i)+\gamma)-\gamma N_0\lambda_i^2].
\end{align*}
Expand each leading principal minor in $a,b,t$. Write each nonzero
coefficient as $c_0+c_1q+c_2q^2$. For $\upsilon=2c_1+c_2$ the tests are
\[
 c_0\ge0,\quad 18c_0+10c_1\ge0,\quad
 30(6c_0+4c_2)+\min\{99\upsilon,100\upsilon\}\ge0 .
\]
Indeed, with $y=q/q_*$ the coefficients in the basis
$(1-y)^2,2y(1-y),y^2$ are $c_0,c_0+c_1q_*/2,c_0+c_1q_*+c_2q_*^2$.
Use $11/10<q_*<10/9$ and $6q_*^2=4+3q_*$ to obtain their
nonnegativity. The same argument preserves simultaneous strictness.

\route{The endpoint arithmetic}{From \(6q_*^2=4+3q_*\), the last Bernstein coefficient is
\[
 c_0+c_1 q_*+c_2 q_*^2=c_0+\tfrac23c_2+\tfrac12\upsilon q_* .
\]
Multiply by \(180\). The first two terms become \(30(6c_0+4c_2)\). The coefficient of \(\upsilon\) is \(90q_*\in(99,100)\), so its lower bound uses the smaller of the two products.}

\clearpage
\CFwhere{D\enspace / \enspace Coefficient counts}
\normaltext
\resumetext{Each polynomial coefficient must pass all three inequalities. To retain strictness at \(t=0\) we also count the strictly positive constant groups in \(t\).}
Each pair in the table gives the total number of nonzero groups and the number with \(t\)-degree zero passing all three checks strictly.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
$(\gamma,\eta)$ & Order one & Order two & Order three\\
\midrule
$(0,1)$ & $193/193$ & $687/687$ & $1419/1409$\\
$(1,0)$ & $184/184$ & $669/669$ & $1339/1329$\\
$(1,t)$ & $762/184$ & $4791/669$ & $14086/1329$\\
\bottomrule
\end{tabular}
\end{center}
The script calls $Q$ \texttt{S} and $(c_0,c_1,c_2)$ \texttt{(A0,B0,E0)}.
It stores the coefficient of $a^i b^j t^k q^\ell$ at index
$i+100j+100^2 k+100^3\ell$.
Form the six entries by convolution, then $D_2=\mathsf M_{11}\mathsf M_{22}-\mathsf M_{12}^2$,
then $\mathsf M_{33}D_2-\mathsf M_{23}(\mathsf M_{11}\mathsf M_{23}-\mathsf M_{12}\mathsf M_{13})
+\mathsf M_{13}(\mathsf M_{12}\mathsf M_{23}-\mathsf M_{13}\mathsf M_{22})$.
The entry degrees in $(a,b)$ together, $t$, and $q$ are bounded by
$20,3,2$, so no carries occur. Group by the remainder modulo $100^3$,
check that all quotients are at most two and apply the three tests.
The positive groups at $t^0$ imply strict positivity of every minor
also at $t=0$. Sylvester's criterion finishes the construction.

\vfill\back{mix:B}{the quadratic form}

\clearpage
\CFwhere{E\enspace / \enspace Rational correction}
\normaltext
\section{Subdivision of the ordered triangle}\label{app:triangle}
\resumetext{For Lemma~\ref{rat:certificate} we test \(27\) polynomials at each of six orders. A common positive scaling at the three interpolation points keeps the interpolation identity intact.}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:31}
\CFproofhead{cf:item:31}{Lemma~\ref*{cf:item:31}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:appendices:407}
For each of the six orders, \CFprog{9} verifies the 27 signs on closed subtriangles. Adjacent subtriangles share their edges.
\begingroup
To account for boundary zeros, use \texttt{anc/rational/verify.py}.
In gap coordinates
\[
 X=x_1,\qquad Y=x_2-x_1,\qquad Z=x_3-x_2
\]
all polynomials are homogeneous. The required set is $X>0$, $Y,Z\ge0$,
$Y+Z>0$. By homogeneity take $X+Y+Z=1$. The computational degrees for
$B_0,C_0,E_0$ are $10,20,22+m$, respectively. The affine tests have
degree $24+m$ in the gaps, while $U_k,\Delta_k$ have degrees
$70+4m,92+6m$. In particular the maximal degree is $128$.

Represent each polynomial of degree $\ell$ by the coefficients of
$X^{\ell-i-j}Y^i Z^j$. The implementation indexes this coefficient by
$256i+j$, so polynomial multiplication adds keys without a carry.
The derivatives in the three original variables are
$\partial_X-\partial_Y$, $\partial_Y-\partial_Z$, $\partial_Z$.
The divisions for $J_{ij}$ and $Y_{ij}$ use $-Y,-Z,-(Y+Z)$, with the
quotient checked by multiplication. Writing $\underline s_m=a_0/b_0$ in lowest terms, the
program multiplies both the column in \eqref{rat:grad} and each matrix
in \eqref{rat:entries} by $2b_0$ at \emph{all three} interpolation points.
Thus the $U_k$ and $\Delta_k$ are multiplied by $(2b_0)^3$ and $(2b_0)^4$
respectively, preserving interpolation. Only integer operations are
needed to construct the polynomials.

\route{A denominator at the midpoint}{For \(m=1\), interpolation uses \(1\), \(9/4\) and \(7/2\). The common multiplier \(2b_0=4\) clears the degree parameter at all three points. For \(m=2,\ldots,6\) the analogous values are \(1\), \(53/20\) and \(43/10\), with multiplier \(20\). Scaling just one of these values would change the middle interpolation coefficient.}

\clearpage
\CFwhere{E\enspace / \enspace Support tests and subdivision}
\compacttext
\resumetext{Use \(X+Y+Z=1\) and include the two double-curvature sides when checking signs. The picture is Figure~\ref{fig:triangles}.}
Start each test with the identity matrix of vertices $V=(\mathbf e_1,\mathbf e_2,\mathbf e_3)$.
At depth $h$ the actual vertices are the columns of $2^{-h}V$. For a
polynomial $f$ examine the coefficients in $f(Vz)$, where $z$ is the
vector of barycentric coordinates.
\begin{enumerate}[label=\arabic*.]
 \item If all coefficients are nonnegative, examine the seven nonempty
 supports $I$ of $z$. A support meets the required domain precisely when
 some vertex in $I$ has $X>0$ and some vertex in $I$ has $Y+Z>0$.
 For each such $I$, require a positive monomial whose variables all have
 indices in $I$. On the relative interior of that face this monomial is
 strictly positive. This test includes double eigenvalues.
 \item Otherwise choose the longest edge, breaking ties in lexicographic
 order of the increasing index pairs. For its two orientations $(i,j)$
 keep $V_i+V_j$ in column $j$ and double the other two columns. Recurse
 on each child. In the current polynomial the substitution is
 $z_i\mapsto2z_i+z_j$, $z_j\mapsto z_j$ and $z_k\mapsto2z_k$ for
 $k\notin\{i,j\}$. This follows by matrix multiplication.
\end{enumerate}
These two children cover the parent triangle. The common powers of two
omit only a positive factor. Each terminal triangle passes the support
test. For each polynomial the sum of $2^{-h}$ over the terminal triangles
is also checked to be one. The following table lists all tests needing
subdivision. Entries in the three central columns are pairs
$(\text{number of leaves},\text{maximum depth})$. A dash means that the
root passed. Totals include one leaf per unsplit test.
\begin{center}
\begin{tabular}{cccccr}
\toprule
$m$ & $\underline s_m$ & $C_0$ & $\Delta_2(\underline s_m)$ & $\Delta_3(\underline s_m)$ & Total leaves\\
\midrule
1 & $7/2$ & $(5,4)$ & $(19,10)$ & $(19,8)$ & 67\\
2 & $43/10$ & $(5,4)$ & --- & $(11,6)$ & 41\\
3 & $43/10$ & $(5,4)$ & --- & $(7,4)$ & 37\\
4 & $43/10$ & $(5,4)$ & --- & $(6,3)$ & 36\\
5 & $43/10$ & $(5,4)$ & --- & $(6,3)$ & 36\\
6 & $43/10$ & $(5,4)$ & --- & $(6,3)$ & 36\\
\bottomrule
\end{tabular}
\end{center}
The full run therefore has $162$ polynomial tests and $253$ terminal
triangles, counting repetitions. Run \texttt{python3 verify.py} in
\texttt{anc/rational} with Python~3.9 or later and assertions enabled.
The expected per-test output is in \texttt{verification.log}.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\vfill\back{rat:certificate}{the 27 tests}

\clearpage
\CFwhere{F\enspace / \enspace The cubic determinant}
\normaltext
\section{Three checks of the cubic determinant}\label{app:cubic}
\resumetext{For the direct proof in Section~\ref{sec:small}, take \(f=\widehat\Delta_2\) in gap variables \((X,Y,Z)\). The determinant has degree 66. Section~\ref{cubicdet} lists the nine negative coefficients.}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:app:cubic}

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:appendices:490}
The middle determinant at order one admits three decompositions. The separate calculation in \CFprog{11} compares them after exact changes of coordinates.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item \emph{Multiplication.}
 For $c=X+Y+Z$ the negative coefficient counts in $c^j f$ for
 $j=0,\ldots,5$ are $9,6,6,3,2,0$. The polynomial $c^5 f$ has
 $2336$ positive terms including $hX^{69}Y^2$ and $hX^{69}Z^2$.
 \item \emph{Subdivision.}
 On $Y\ge Z$ set $(Y,Z)=(u+v,v)$ and on $Z\ge Y$ set
 $(Y,Z)=(u,u+v)$ with $u,v\ge0$. There are $2013$ and $2007$ positive
 terms and no negative ones. The coefficients at $X^{64}u^2,X^{64}v^2$
 are $(h,2h)$ and $(2h,h)$.
 \item \emph{Weighted squares.}
 For each negative term $-nX^rY^i Z^j$ with $n>0$ subtract
 \[
  nX^rY^{i-3}Z^{j-3}(Y^3-Z^3)^2
 \]
 from $2f$. The cross term cancels the negative coefficient. The
 neighbouring pairs $(i-3,j+3)$ and $(i+3,j-3)$ for all nine subtractions
 are distinct, and the original coefficients there exceed $2n$.
 The remainder has $1997$ positive terms, including
 $2hX^{64}Y^2$ and $2hX^{64}Z^2$, and no negative ones.
\end{enumerate}
The independent implementation \texttt{anc/rational/cubic.py} uses
three-index integer coefficient arrays, exact polynomial division and
direct cofactor expansion. Running \texttt{python3 cubic.py} reproduces
the counts in \texttt{cubic.log} and records the negative index pairs
in \texttt{cubic.json}.

\vfill\back{cubicdet}{the restricted determinants}

%% file: checks.tex
\clearpage\CFwhere{G\enspace / \enspace Verification programs}\normaltext
\section{From inequalities to programs}\label{app:checks}
Run \texttt{python3 anc/verify.py} from the source directory with assertions enabled (\CFprog{1}). Paths below are relative to \texttt{anc/}. Each linked proof gives the domain, the positive factors removed and the use of the resulting signs.

\begingroup\fontsize{10.7}{13.5}\selectfont
\renewcommand{\arraystretch}{1.13}
\setlength{\tabcolsep}{4pt}
\newcommand{\checkrow}[4]{\hyperref[#1]{#2} & #3 & #4\\[4pt]}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xl@{}}
\toprule
\textbf{Proof} & \textbf{Quantity checked} & \textbf{Program}\\\midrule
\checkrow{pr:upper}{§\ref*{orderone}}{Order one at \(4\) and \(3.7662\). Positivity of the two barrier polynomials and the endpoint comparison.}{\CFprog{2}}
\checkrow{eq:displaybound}{§\ref*{sec:finite}}{Six rational upper bounds and the square-root enclosure at \(m=1/2\).}{\CFprog{3}}
\checkrow{app:fixed}{App.~B}{Fixed \(w_{\rm fix}\) in \eqref{uniform:profile}. Two mixed polynomials and 22 determinants for the gradient blocks.}{\CFprog{4}}
\midrule
\checkrow{gau:bern}{§\ref*{gau:cert}}{\(L_E\ge12\) and the signs of \(-b_1,b_3,\mathcal T_i,\mathcal Z_i\) via the Bernstein coefficients of Appendix~\ref{app:gauss}.}{\CFprog{5}}
\checkrow{app:gauss}{App.~C}{Reconstruction by interpolation. The driver compares all \(10\,068\) power coefficients exactly.}{\CFprog{6}}
\checkrow{app:gauss}{App.~C}{Check of the coordinate change at selected rational triples and critical vectors.}{\CFprog{7}}
\midrule
\checkrow{app:mix}{App.~D}{Three leading principal minors of the extension in \eqref{mix:B}, including the endpoint speeds.}{\CFprog{8}}
\checkrow{app:triangle}{App.~E}{For Theorem~\ref{rat:thm}, 162 polynomial tests on subdivisions of the ordered triangle for six orders.}{\CFprog{9}}
\checkrow{sec:small}{§\ref*{sec:small}}{The lower-degree pair at order one, using the same triangle test.}{\CFprog{10}}
\checkrow{app:cubic}{App.~F}{Three certificates for the middle determinant at \(H^3\).}{\CFprog{11}}
\checkrow{app:pairs}{App.~I}{Six critical-plane polynomials for the sum over three pairs at \(|A|^2\).}{\CFprog{20}}
\bottomrule
\end{tabularx}
\endgroup

\subhead{Reading the output}
The driver prints each test and its elapsed time. The fixed-profile calculation reports progress after each determinant. In one run it took about four minutes of a seven-minute total. A different machine can take considerably longer. The last line of a successful run is \texttt{All exact checks passed.}

The selected triples check the implementation. The sign proof on the full domain uses the coefficient tables. The exploratory grid in \hyperref[sec:explore]{§\ref*{sec:explore}} plays no part in these tests.
An additional check on the slow profile is \CFprog{12}. The exploratory integrations use \CFprog{13}, \CFprog{14} and \CFprog{15}, with a numerical comparison in \CFprog{16}. For the plotted curves and diagrams see \CFprog{17}, \CFprog{18} and \CFprog{19}.
\vfill\trail{\jump{credits}{Review status}\qquad\jump{sec:legend}{Notation}}

%% file: details.tex
\clearpage
\CFwhere{H\enspace / \enspace Continuation in Theorem E}
\section{Continuation at a finite time}\label{detail}
\noindent Here is a separate argument for the existence step of \CFuse{E}{Theorem E} in \S\ref{sec:exp}. Work up to a hypothetical finite endpoint in the unrescaled time $\tau$. Write $g$ for the round metric on the unit three-sphere, $x_i=1/\lambda_i$ for the radii, $h$ for support and $S=M_{-\xi}(x)^s=M_\xi(\lambda)^{-s}$ for the outward speed, $0<s\le1$. The computations giving \eqref{sl:spheres} and \eqref{sl:speed} use only the smooth part of the solution. Both $h$ and $S$ therefore have positive upper and lower bounds on this interval.

\CFstep{1}{Nonnegative order $\xi$}
For \(\xi\ge0\), work in the principal radii so that concavity acts on the variables to be bounded.
The mean of order $-\xi\le0$ is concave, as is its increasing power of degree $s$. In Gauss coordinates let $B_0=\nabla^2 h+hg$ and $L=\operatorname{tr}_g B_0$. Differentiate $h_\tau=S(B_0)$ twice. Commuting derivatives as in \eqref{eq:Bnormalized} and omitting the rescaling term gives
\[
 (\partial_\tau-\dot S^{ij}\nabla_i\nabla_j)L
 =3(1+s)S-(\operatorname{tr}\dot S)L+
 \sum_{i=1}^3 D^2S[\nabla_i B_0,\nabla_i B_0]\le 3(1+s)\max S .
\]
Thus $L$ is bounded above at finite time. For $\xi>0$, $S^{1/s}\le3^{1/\xi}\min_i x_i$. At $\xi=0$ use $\prod_i x_i=S^{3/s}$ and the upper bound for $L$.

\CFstep{2}{Negative order $\xi$}
For \(\xi<0\), switch to principal curvatures. In these variables the required concavity is available directly.
The inward speed $F=-M_\xi^{-s}$ is increasing and concave since $z\mapsto-z^{-s}$ has both properties. At a spatial maximum $c=\lambda_k$ of the largest curvature, the gradient term in the shape operator equation is $D^2F[\nabla_k A,\nabla_k A]\le0$, with $A$ the shape operator. The reaction is bounded by
\[
 c\sum_i F_i\lambda_i^2+(1+s)Fc^2
 \le c^2\sum_i F_i\lambda_i-(1+s)Sc^2=-Sc^2 .
\]
Indeed $\sum_i F_i\lambda_i=-sF$. To test a first contact with a constant upper barrier, extend a maximizing unit vector locally with vanishing covariant derivative at the point. Its Rayleigh quotient touches from below. Terms differentiating the vector twice or in time cancel in the quotient at an eigenvector, including at a repeated root. Thus $c$ is bounded above. Now $S^{-1/s}=M_\xi\le 3^{-1/\xi}\min_i\lambda_i$ supplies the other bound.

\clearpage
\CFwhere{H\enspace / \enspace Regularity and sharpness}
\noindent{\sffamily\bfseries\color{Navy}Appendix H \enspace / \enspace From curvature bounds to a smooth limit}\par
\CFstep{3}{Choosing the scalar equation}
In either case we choose a scalar equation whose dependence on the second derivatives has a definite convexity sign.
For $\xi\ge0$ use the support equation directly. For $\xi<0$ parametrize by the radial graph $X(n)=e^{v(n)}n$. In a round orthonormal frame set $G=I+Dv\otimes Dv$ and $w=(1+|Dv|^2)^{1/2}$. The induced metric and second form are $e^{2v}G$ and $e^v(G-\nabla^2 v)/w$. Consequently
\[
 A=\frac{e^{-v}}{w}(I-G^{-1/2}\nabla^2 v\,G^{-1/2}),
 \qquad v_\tau=-e^{-v}w F(A).
\]
Here $A$ denotes a symmetric representative. The support bounds sandwich the body between two fixed concentric balls and $w=e^v/h$. This bounds $v,Dv$ and then $\nabla^2 v$ by the formula for $A$. The two minus signs give ellipticity, and the negative multiple of the concave function gives convexity. In each equation compactness of the spectral range gives strictly positive uniform ellipticity constants.

\CFstep{4}{Restarting}
The interior estimates can be applied on time strips of fixed length as the endpoint approaches.
The time derivative and the spatial Hessian are bounded. Spatial differences at distance $\sqrt{|\Delta\tau|}$ thus give a time modulus $C\sqrt{|\Delta\tau|}$ for the gradient. We spell out the inputs of Chu~\cite[Theorem 5.1]{Chu} to obtain a uniform interior estimate. In support coordinates take $U=h$ with operator $S(B_0)$. In the radial case put $U=-v$ and $q=e^{-v}w$. Homogeneity of degree $-s$ gives
\[
 U_\tau=qF(A)=F(q^{-1/s}A).
\]
Thus in either case $U_\tau=\Phi(E+J^\T D^2 U J)$ in local coordinates. Here $D^2$ is the coordinate Hessian. The lower order terms, including the Christoffel symbols, are in $E$. The frame change, the positive factors and, in the radial case, $G^{-1/2}$ give $J$. Both $E$ and $J$ are uniformly parabolically Hölder continuous by the preceding gradient bound, and $J,J^{-1}$ are bounded. The spectral argument stays between two fixed positive multiples of the identity. On this compact convex set $\Phi$ is smooth, concave and uniformly elliptic.

For the literal even dimension in that theorem extend $U$ constantly in one auxiliary coordinate. Take $\operatorname{diag}(E,1)$, $\operatorname{diag}(J,1)$ and the operator $\Phi(M_{1:3,1:3})+M_{44}-1$ on four-dimensional matrices. This retains concavity and ellipticity. Congruence preserves positivity and has two-sided norm bounds, verifying hypotheses H1--H3 there with zero forcing. Work on fixed smaller cylinders after parabolic rescaling.

We obtain a uniform Hölder estimate on $D^2U$ and $U_\tau$. Schauder iteration now gives all derivatives in the interior. Compactness and the time derivative bound give a unique smooth strictly convex limit and short-time existence restarts the equation. This excludes a finite endpoint. The radial or Gauss parametrization differs from normal motion only by a smooth tangential field, removed by its time-dependent flow on the sphere.

\smallskip
\noindent\textbf{Why the leading mode survives.}
In the notation of \S\ref{sec:exp}, the absolute value of the correction to $\varepsilon$ inside the integrating factor formula for the projection $z$ is at most
$C\varepsilon^2 e^{C\varepsilon}\int_0^\infty e^{-\kappa v}\,dv=C\varepsilon^2 e^{C\varepsilon}/\kappa$.
Choose $\varepsilon$ so that this is below $\varepsilon/2$. This choice is uniform in time for each fixed order and degree. It does not assert uniformity as the degree tends to zero. \hfill$\square$

%% file: pairproof.tex
\clearpage\CFwhere{I\enspace / \enspace The three-pair test}\compacttext
\section{The critical planes for the three-pair function}\label{app:pairs}
Verify the MPF assertion in \CFuse{pr:pairs}{Proposition~\ref*{pr:pairs}} for \(F=|A|^2\). The three blocks share one formula. The projection used below works even when the middle derivative vanishes.
\CFstep{1}{The scalar signs}
Write \(\lambda=(a,b,c)>0\), \(F=\sum_i\lambda_i^2\) and \(T_1=\sum_i\lambda_i^{-1}\). We begin with the signs that require no restriction to a critical plane.
Expanding each pair gives \(\lambda_i^2/\lambda_j+\lambda_j^2/\lambda_i-\lambda_i-\lambda_j\). Hence \(w=w_{\rm pair}=FT_1-3H\). The pair sum has degree one, is nonnegative and vanishes exactly at equality of all curvatures. Put \(g=Dw\). Then
\[
 g_i=2\lambda_i T_1-F/\lambda_i^2-3
 =\sum_{j\ne i} p(\lambda_i/\lambda_j),\qquad p(t)=2t-1-t^{-2}.
\]
Since \(p(1)=0\) and \(p'>0\), we have \(g_1<0<g_3\) for \(a\le b\le c,\ a<c\).
With \(U_3=\sum_i\lambda_i^3\) we get \(\sum_i\lambda_i^2 g_i=2T_1 U_3-6F\). Thus
\[
 C=2wU_3-F(2T_1 U_3-6F)
 =6(F^2-HU_3)=-6\sum_{i<j}\lambda_i\lambda_j(\lambda_i-\lambda_j)^2 .
\]
For \(i\ne j\), \(F[i,j]=2\) and \(w[i,j]=2T_1+F(\lambda_i+\lambda_j)/(\lambda_i^2\lambda_j^2)\), also at a tie. Every term in \(E/2\) is strictly negative since
\[
 L_{k;ij}:=2g_k-2\lambda_k w[i,j]
 =-2\left(3+\frac F{\lambda_k^2}
 +\frac{\lambda_k F(\lambda_i+\lambda_j)}{\lambda_i^2\lambda_j^2}\right)<0 .
\]

\CFstep{2}{Restrict a symmetric form}
For each \(k\), restrict the form in \eqref{def:G} to the critical plane before computing its two invariants.
Write \(v^\T B_kv=-G_k(v)/2\). Direct differentiation gives
\[
 \begin{aligned}
 w_{ij}&=2\delta_{ij}(T_1+F/\lambda_i^3)
          -2\lambda_i/\lambda_j^2-2\lambda_j/\lambda_i^2,\\
 B_k&=\lambda_k D^2w-g_k I-\sum_{i\ne k}L_{k;ik}\,\mathbf e_i\mathbf e_i^\T .
 \end{aligned}
\]
Here \(\mathbf e_i\) is the \(i\)-th coordinate vector and \(\delta_{ij}\) the Kronecker delta. Away from the diagonal \(g\ne0\). Complete \(g/|g|\) to an orthonormal basis with this vector last. For the upper \(2\times2\) block of \(B_k\) in this basis, the trace and determinant multiplied by \(|g|^2\) are
\[
 t_k=|g|^2\tr B_k-g^\T B_k g,\qquad d_k=g^\T\adj(B_k)g .
\]
Indeed the determinant is the last diagonal cofactor. This identity holds for singular matrices too, by polynomial continuity.

\clearpage\CFwhere{I\enspace / \enspace Exact integer coefficients}\normaltext
\CFstep{3}{Clear only positive factors}
With \(K=abc\) and \(h=\lambda_k\), the two signs reduce to homogeneous polynomials of degrees 14 and 16.
Set \(P_k=K^4 h^2t_k,\ Q_k=K^4 h^4d_k\). To see the cancellations without expanding a determinant, put \(D=\diag(\lambda_1^2,\lambda_2^2,\lambda_3^2)\), \(z=Dg\) and \(M=h^2 DB_kD\). The displayed entries show that \(z\) and \(M\) are polynomial. For example, the \(i\)-th diagonal correction contains \(h^2\lambda_i^4 L_{k;ik}\), with no negative powers left. Then
\[
 \begin{aligned}
 P_k&=\sum_{i<j}\lambda_\ell^4
 \big(z_j^2 M_{ii}+z_i^2 M_{jj}-2z_i z_j M_{ij}\big),
 \qquad \{\ell\}=\{1,2,3\}\setminus\{i,j\},\\
 Q_k&=z^\T\adj(M)z .
 \end{aligned}
\]
The first formula groups the trace by pairs. The second follows from \(\det D=K^2\) and the adjugate of a congruence. Since \(g\) and \(B_k\) have degree zero, the degrees follow.

\CFstep{4}{Inspect the coefficients}
The coefficient check in \CFprog{20} must give strict positivity away from the diagonal even when one gap is zero.
Set \(a=1,\ b=1+u,\ c=1+u+v\) by scaling and ordering. Each monomial \(a^i b^j c^\ell\) contributes \(\binom{\ell}{t}\binom{j+\ell-t}{r}\) to the coefficient of \(u^rv^t\) before multiplication by its original coefficient. This follows by choosing the \(v\)'s first. Here \(u,v\ge0\). The table gives the number of nonzero coefficients, their minimum and the complete quadratic part.
\begin{center}\small
\begin{tabular}{@{}crrrrrr@{}}
\toprule
Block & Degree & Count & Minimum & \(u^2\) & \(uv\) & \(v^2\)\\\midrule
\(P_1\)&14&107&6&4992&4992&3840\\
\(Q_1\)&16&140&9&55296&55296&27648\\
\(P_2\)&14&107&6&3840&2688&3840\\
\(Q_2\)&16&139&9&27648&0&27648\\
\(P_3\)&14&116&2&3840&4992&4992\\
\(Q_3\)&16&149&20&27648&55296&55296\\
\bottomrule
\end{tabular}
\end{center}
The program differentiates \(FT_1-3H\) as a Laurent polynomial over the integers and checks the exponents before substitution. Run \texttt{python3 anc/pairs.py -{}-csv out.csv} and compare with \texttt{anc/pairs.csv}. All six constant terms vanish. The pure squares suffice even when \(u=0\) or \(v=0\), unless both vanish. Positive trace and determinant give positive definiteness on \(g^\perp\). At \(u=v=0\), \(g=0\) and \(D^2w\ge0\) by minimality, so \(G_k\le0\) on the entire space. This completes the MPF test. \hfill\(\square\)
\vfill\trail{\jump{pr:pairs}{Pair estimate}\qquad\jump{app:checks}{Verification programs}}

%% file: glossary.tex
\clearpage
\CFwhere{Glossary\enspace / \enspace Atlas to Hölder mean}
\normaltext
\setlength{\parskip}{1pt}\CFglossary\label{glossary}
\newcommand{\term}[3]{\par\addvspace{6pt}{\sffamily\bfseries\color{Navy}#1\hfill\hyperref[#2]{p.\,\pageref*{#2}}\par}\nobreak #3\par}
\term{Atlas}{sec:setup}{The set \(\Atlas\) of order--degree pairs admitting a global MPF. A vertical slice fixes the mean and varies its signed power. A mark for a restricted cone records a different property.}
\term{Bernstein certificate}{app:gauss}{An expansion in basis polynomials that are nonnegative on a square or interval. Nonnegative coefficients give a weak sign. For a strict sign the proof also identifies positive terms that survive on the required faces.}
\term{Critical plane}{def:G}{At a nonumbilic point, the vectors satisfying \(Dw\cdot v=0\) form a plane. Each \(G_k\) must be nonpositive there. At an umbilic all vectors are critical.}
\term{Curvature triangle}{shapes}{The simplex obtained by dividing the three positive curvatures by \(H\). Permuting the coordinates gives six equivalent chambers. Two equal curvatures define a median.}
\term{Divided difference}{sec:test}{For distinct curvatures, \(f[i,j]=(f_i-f_j)/(\lambda_i-\lambda_j)\). Its continuous value at a tie is \(f_{ii}-f_{ij}\). This term is needed when differentiating a function of eigenvalues.}
\term{Dual speeds}{eq:coordinates}{The points \((m,s)\) and \((-m,-s)\) correspond to contraction in curvatures and expansion described in radii. Reciprocation identifies their gradient tests. Each reaction still needs a proof.}
\term{Ellipticity}{sec:test}{Strict positivity of all speed derivatives \(F_i\) on the positive cone. It gives the sign of the diffusion term at a spatial maximum.}
\term{Global maximum-principle function (MPF)}{def:mpf}{A symmetric \(C^2\) test satisfying all four conditions of Definition~\ref{def:mpf} on the whole positive cone. Its spatial maximum cannot increase. A pinching assumption can restrict a test to a much smaller set.}
\term{Hölder mean}{eq:normalized}{The normalized power mean \(M_\xi\) takes the value one at \(\one\) and equals the geometric mean at order zero. The unnormalized convention gives \(f_1=H\) and \(f_2=|A|\).}

\clearpage
\CFwhere{Glossary\enspace / \enspace Homogeneity to umbilic}
\normaltext
\fontsize{11.65}{14.8}\selectfont\heading{Glossary of key concepts}
\term{Homogeneity}{def:mpf}{A function of degree \(d\) gains a factor \(r^d\) when all its arguments are multiplied by \(r>0\). The degrees of \(F\) and \(w\) have the same sign in curvature variables.}
\term{Mixed term}{def:E}{The part of the gradient expression multiplying \(T_{123}^2\). It accounts for the symmetric tensor component with three different indices, which does not occur for surfaces in \(\R^3\).}
\term{Pinching}{shapes}{A bound on the spread of curvatures, here often \(c/a\le r\). Two-pinching cuts out precisely one tenth of the area of the normalized triangle.}
\term{Point extinction}{pr:round}{The hypersurfaces contract to a single point at a finite time. This is the geometric hypothesis used to turn an additive curvature estimate into a ratio tending to one.}
\term{Pair sum}{pr:pairs}{Twice the sum of Schnürer's test over the three pairs. Its extreme pair controls the gap \(c-a\) under the \(|A|^2\) flow.}
\term{Profile}{sec:mixture}{The function prescribing the shape dependence of a candidate after scale is separated. A profile depending only on \(\mathcal P\) identifies two branches of shapes. This limits the attainable degree in Theorem~\ref{D}.}
\term{Reaction}{def:C}{The part of \(\LL_F w\) free of covariant derivatives of curvature. Its sign alone excludes every positive degree up to and including one.}
\term{Round point}{pr:round}{After recentering at the extinction point and dividing by the shrinking spherical radius, the hypersurfaces converge smoothly to the unit sphere.}
\term{Slow expansion}{sl:thm}{Expansion of signed degree \(-1\le\sigma<0\). The normalized comparison radius solves \(R'=R^s\), \(R(0)=1\) with \(s=-\sigma\).}
\term{Spectral gap}{sl:gap}{The positive lower bound on the energy of the trace-free radii after removing modes that do not change their differences. Spherical harmonics of degree two realize the first effective mode.}
\term{Support function}{sl:support}{The scalar \(h=\langle X,\nu\rangle\) relative to a chosen interior origin. In normal coordinates the eigenvalues of \(\nabla^2 h+hg\) are the principal radii.}
\term{Umbilic}{def:mpf}{A point where all three principal curvatures agree. Here \(w=0\), \(Dw=0\) and \(D^2w\) is nonnegative.}

%% file: notation.tex
\clearpage
\CFwhere{Notation\enspace / \enspace Coordinates and tests}
\normaltext
\CFnotation\label{sec:legend}
On the map $\sigma$ is signed. For example, $(1,3)$ and $(-1,-3)$ have
the same $m=1$ and $s=3$. Their speeds are $H^3$ and
$-(1/a+1/b+1/c)^3$. The triple $x$ consists of curvatures at the first
point and of radii at the second.\par
\begingroup\fontsize{10.35}{12.0}\selectfont
\renewcommand{\arraystretch}{1.035}
\newcommand{\nr}[3]{$#1$ & #2 & #3\\[.4pt]}
\newcommand{\grouphead}[1]{\addlinespace[3pt]\multicolumn{3}{@{}l}{\sffamily\bfseries\color{Blue}#1}\\[3pt]}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.221\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.202\linewidth}@{}}
\toprule
\textbf{Symbol}&\textbf{Meaning and scope}&\textbf{First definition}\\
\midrule
\grouphead{The map and its coordinates}
\nr{\lambda=(a,b,c),\ \Ga}{Principal curvatures and their cone $(0,\infty)^3$}{§§\ref{sec:setup}--\ref{sec:test}}
\nr{H,\ K,\ |A|^2}{Sum, product and sum of squares of $a,b,c$}{§\ref{sec:setup}}
\nr{\xi,\ \sigma,\ \delta,\ s}{Order, signed degree, sign $\delta=\sgn(\sigma)$ and magnitude $s=|\sigma|$}{\eqref{eq:coordinates}}
\nr{\zeta,\ m}{Reflected order $\zeta=\delta\xi$, written $m$ when nonnegative}{\eqref{eq:coordinates}}
\nr{f_\xi,\ \Fmap}{H\"older mean up to scale and signed speed}{\eqref{eq:atlas}}
\nr{M_\xi,\ \Fbar}{Mean normalized at $\one=(1,1,1)$ and corresponding speed}{\eqref{eq:normalized}}
\nr{\Atlas,\ \Atlas_\xi}{Admissible points and signed degrees at order $\xi$}{§§\ref{sec:setup}, \ref{sec:read}}
\nr{I_+(m),\ I_-(m)}{Magnitudes $s>1$ admitted at $(m,s)$ and $(-m,-s)$, respectively}{\eqref{eq:sets}}
\grouphead{Flow and maximum principle}
\nr{\Sigma_\tau,\ \nu,\ \tau,\ \tau_{\rm e}}{Hypersurface, outer normal, time and extinction time}{§§\ref{sec:test}, \ref{sec:round}}
\nr{h_\Sigma,\ A,\ T_{ijk}}{Second fundamental form, shape operator and $\nabla_k h_{ij}$}{§\ref{evl}}
\nr{w,\ \chi,\ W(\tau)}{Global MPF, degree of $w$ and $\max_{\Sigma_\tau}w$}{Def.~\ref{def:mpf}, \eqref{sl:decay}}
\nr{x_i,\ S,\ u,\ d}{Variables $\lambda_i^\delta$, magnitude $|F|$, profile $u(x)=w(\lambda)$ and $d=\deg u=|\chi|$}{§\ref{sec:inversion}}
\nr{f_i,\ f_{ij},\ f[i,j]}{Partial derivatives and divided difference of first derivatives, continued at ties}{§\ref{sec:test}}
\nr{\LL_F,\ \mathcal Q}{Parabolic operator and full gradient contribution}{\eqref{eq:split}}
\nr{C_w,\ C_+,\ C_-}{Reaction in curvatures and for each sign in $x$}{\eqref{def:C}, \eqref{eq:plus}--\eqref{eq:minus}}
\nr{E_w,\ G_{w,k}}{Coefficient of $T_{123}^2$ and quadratic form tested on $Dw^\perp$}{\eqref{def:E}--\eqref{def:G}}

\nr{\widehat f,\ \dot F^{ij}}{Spectral lift to symmetric matrices and derivative in a matrix entry}{§\ref{evl}}
\nr{D,\ \nabla,\ {}^\top}{Ordinary derivative, covariant derivative and transpose. A subscript on \(T\) can fix one of its three indices.}{§\ref{evl}}
\nr{v^{(k)},\ T_k}{Vector \((T_{iik})_i\) and matrix \((T_{ijk})_{ij}\)}{§\ref{evl}}
\bottomrule
\end{tabularx}\par\endgroup

\clearpage
\CFwhere{Notation\enspace / \enspace Profiles and geometric scales}
\normaltext
\heading{Index of notation}
\begingroup\fontsize{10.35}{12.0}\selectfont
\renewcommand{\arraystretch}{1.035}
\newcommand{\nr}[3]{$#1$ & #2 & #3\\[.4pt]}
\newcommand{\grouphead}[1]{\addlinespace[3pt]\multicolumn{3}{@{}l}{\sffamily\bfseries\color{Blue}#1}\\[3pt]}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.221\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.202\linewidth}@{}}
\toprule
\textbf{Symbol}&\textbf{Meaning and scope}&\textbf{First definition}\\
\midrule
\grouphead{Obstructions and profiles}
\nr{\ell,\ q}{On $(r,r,1)$, $\ell=\log r$ and $q=-2ru_1/u_3$}{\eqref{eq:ode}}
\nr{x,\ \beta,\ k}{In §3.3, the median coordinate, derivative quotient and \(s-1\)}{§\ref{orderone}}
\nr{\overline s,\ B,\ B_{16}}{Strict upper bounds for $m>0$}{§\ref{sec:finite}}
\nr{\mathcal U_j,\ \varepsilon}{Power sum $\sum_i x_i^j$ and difference $s-\zeta$ in slow expansion}{\eqref{sl:profile}}
\nr{V,\ e_2,\ w_{\rm fix}}{Sum of squared curvature differences, $ab+bc+ca$, and the fixed MPF}{\eqref{uniform:profile}}
\nr{\theta_i,\ \omega_i}{Weights $\lambda_i^\xi/\sum_j\lambda_j^\xi$ and logarithmic derivatives $\lambda_i w_i/w$}{§\ref{sl:uniform}}
\nr{\alpha,\ \beta,\ h,\ z_i}{On the Gauss line, $\alpha=\sigma/3$, $\beta=|\alpha|$, $h=2\beta$, $z_i=1/x_i$}{§\ref{sec:gauss}}
\nr{\mathcal P,\ \rho,\ q}{Scalar coordinate $H\sum_i1/\lambda_i$, shape ratio $|A|^2/H^2$ and $q=\sigma-1$ in §6}{\eqref{eq:P}, §\ref{sec:mixture}}
\nr{H_x,\ e_2(x),\ K_x}{Elementary symmetric polynomials of $x$ in increasing degree}{§\ref{sec:rational}}
\nr{\underline s_m}{Certified endpoint for the rational construction}{Thm.~\ref{rat:thm}}
\nr{\Psi,\ P,\ Q,\ N,\ \den}{Correction $\Psi=\sum_i1/x_i-P/Q=N/\den$, with $\den=K_x Q$}{\eqref{rat:profile}, \eqref{rat:short}}
\grouphead{Geometric scales}
\nr{\rho_F,\ \mathcal R}{Shrinking radius and maximum of $c/a-1$}{§\ref{sec:round}}
\nr{w_{\rm pair},\,T_1,\,C_0}{Three-pair test, sum of radii, initial maximum}{§\ref{sec:pairs}}
\nr{R}{Expanding comparison radius}{Thm.~\ref{E}, p.\,\pageref{E}}
\nr{h}{Support function in §10}{p.\,\pageref{def:hsupport}}
\nr{\theta,\ \bar h}{Logarithmic time $\log R$ and normalized support function $h/R$}{§\ref{supportcoords}, p.\,\pageref{supportcoords}}
\nr{B,\ Z,\ \dot S,\ \Theta}{Normalized radii tensor, trace-free part, $DS(B)$ and its trace}{\eqref{eq:Bnormalized}}
\nr{D_*,\ \kappa}{Maximum of $\log(c/a)$ and sharp decay exponent $1+5s/3$}{\eqref{sl:sharp}}

\grouphead{Local conventions and accents}
\nr{R_\varepsilon,\ \mathcal D_\varepsilon}{Primitive of \(t^{\varepsilon-1}\) and its divided difference in §4 and Appendix A}{§\ref{slowext}}
\nr{B,\ T,\ g}{In §4.5, logarithmic derivative matrix, normalized mixed term and normal to the critical plane}{§\ref{sl:uniform}}
\nr{f_0,\ \Delta}{In §5, the quadratic part of the Gauss profile and spread \(z_1-z_3\)}{\eqref{gau:shape}, \eqref{gau:spread}}
\nr{\ell,\ Q,\ N}{In §6, the positive outer exponent, quadratic mixture and \(\mathcal P-f/f'\). Primes denote ordinary derivatives.}{Thm.~\ref{D}, §\ref{sec:mixture}}
\nr{X,Y,Z}{In §§7--8 and Appendices E--F, \(x_1,x_2-x_1,x_3-x_2\)}{§\ref{gapvars}, App.~\ref{app:triangle}}
\nr{\widehat N,\ \widehat g,\ \widehat{\mathsf M}_k}{Cubic numerator, scaled gradient and block matrix in §8}{§\ref{cubcalc}, \eqref{rat:hatM}}
\nr{g,\ Z,\ Y}{In §10, round metric, trace-free part of \(B\) and a degree-two harmonic}{§§\ref{supportcoords}, \ref{attain}}
\bottomrule
\end{tabularx}\par\endgroup

%% file: references.tex
\clearpage\CFwhere{References\enspace / \enspace Literature}
\phantomsection\label{refs}\addcontentsline{toc}{section}{References}
\providecommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begingroup\fontsize{10.8}{13.35}\selectfont

\endgroup

%% file: programs.tex
\clearpage\CFwhere{Program sources}\CFnormal
\phantomsection\section*{Program sources}\label{sources:prog}\addcontentsline{toc}{section}{Program sources}
\noindent Paths refer to the source archive accompanying this edition. The runtime baseline is Python 3.12.16 with assertions enabled. Use a copy for scripts that write files. Unless specified, inputs are constants and formulas in the source, arithmetic in proof scripts is exact, and output is written to the terminal. Records are relative to \texttt{anc/} unless a figure is named. See \texttt{anc/README.yaml} for details.
\par\CFtag{Reading the roles.} Only entries marked \emph{Part of the proof} can supply a required finite calculation. Independent checks are supplementary. Illustrations and explorations use approximate values where appropriate. A driver runs other tests.
\par Run the driver from the project root. For individual scripts, change into the directory containing the file first. The driver reproduces [Prog 2] through [Prog 11] and [Prog 20].
\begingroup\setlength{\parskip}{3pt}\raggedright
\CFprogram{1}{verify.py}{Driver}{Run eleven tasks in a temporary copy. Compare logs, polynomial coefficients, the Gauss summary and cubic data. The driver reports elapsed times.}{\texttt{python3 anc/verify.py}\par Record\enspace \texttt{replay.log}\enspace $\cdot$\enspace\CFuse{app:checks}{See the calculation}}
\CFprogram{2}{barrier.py}{Part of the proof}{Exact coefficients of the order-one barrier polynomials and the comparison at the endpoint establish the obstruction at 3.7662.}{\texttt{python3 anc/barrier.py}\par Record\enspace \texttt{barrier.log}\enspace $\cdot$\enspace\CFuse{pr:upper}{See the calculation}}
\CFprogram{3}{explore/bounds.py}{Part of the proof}{Six rational upper bounds and an integer square-root enclosure at half order. Plot coordinates are ancillary.}{\texttt{python3 bounds.py}\par Record\enspace \texttt{explore/bounds.log}\enspace $\cdot$\enspace\CFuse{sec:finite}{See the calculation}}
\CFprogram{4}{uniform.py}{Part of the proof}{Compute the two mixed signs and 22 determinants with integer coefficients for the fixed function on the bounded strip.}{\texttt{python3 anc/uniform.py}\par Record\enspace \texttt{uniform.log}\enspace $\cdot$\enspace\CFuse{app:fixed}{See the calculation}}
\CFprogram{5}{gauss/verify\_all.py}{Part of the proof}{Convert the Gauss polynomials to integer coefficient tables and certify the signs after subdivision. Outputs include data/powers.csv and data/bernstein.csv.}{\texttt{python3 verify\_all.py}\par Record\enspace \texttt{gauss/verify.log}\enspace $\cdot$\enspace\CFuse{gau:bern}{See the calculation}}
\CFprogram{6}{gauss/independent.py}{Independent check}{Recover 10,068 power coefficients by exact interpolation. The driver compares the CSV tables coefficient by coefficient.}{\texttt{python3 independent.py --csv other.csv}\par Record\enspace \texttt{gauss/independent.log}\enspace $\cdot$\enspace\CFuse{app:gauss}{See the calculation}}
\CFprogram{7}{gauss/crosscheck\_all.py}{Independent check}{Compare coordinate formulas at selected rational triples and tangent vectors. This finite sample does not certify the full domain.}{\texttt{python3 crosscheck\_all.py}\par Record\enspace \texttt{gauss/crosscheck.log}\enspace $\cdot$\enspace\CFuse{app:gauss}{See the calculation}}
\CFprogram{8}{mixture/check.py}{Part of the proof}{Verify the three principal minors of the extended quadratic form by exact polynomial expansion, including the endpoint speeds.}{\texttt{python3 check.py}\par Record\enspace \texttt{mixture/check.log}\enspace $\cdot$\enspace\CFuse{app:mix}{See the calculation}}
\CFprogram{9}{rational/verify.py}{Part of the proof}{Subdivide the ordered triangle for six orders. Check all 162 polynomial signs in exact arithmetic.}{\texttt{python3 verify.py}\par Record\enspace \texttt{rational/verification.log}\enspace $\cdot$\enspace\CFuse{app:triangle}{See the calculation}}
\CFprogram{10}{rational/short.py}{Part of the proof}{Test the shorter order-one correction on the same triangle through degree 3.17 with exact coefficients.}{\texttt{python3 short.py}\par Record\enspace \texttt{rational/short.log}\enspace $\cdot$\enspace\CFuse{sec:small}{See the calculation}}
\CFprogram{11}{rational/cubic.py}{Independent check}{Record three exact checks of the middle determinant at degree three. The driver compares the JSON with cubic.json.}{\texttt{python3 cubic.py new-cubic.json}\par Record\enspace \texttt{rational/cubic.log}\enspace $\cdot$\enspace\CFuse{app:cubic}{See the calculation}}
\CFprogram{12}{slow\_check.py}{Independent check}{Compare curvature and radius derivatives at selected points by decimal arithmetic, including limiting cases.}{\texttt{python3 anc/slow\_check.py}\par Record\enspace \texttt{slow\_check.log}\enspace $\cdot$\enspace\CFuse{sec:slow}{See the calculation}}
\CFprogram{13}{explore/ode.py}{Exploration}{Numerical shooting and bisection on two equal radii. Stopping locations are approximate.}{\texttt{python3 ode.py}\par Record\enspace \texttt{explore/ode.csv}\enspace $\cdot$\enspace\CFuse{sec:explore}{Numerical context}}
\CFprogram{14}{explore/refine.py}{Exploration}{Recompute selected rows from ode.csv with an earlier start and a smaller step. Print numerical differences.}{\texttt{python3 refine.py}\par Record\enspace \texttt{explore/refine.log}\enspace $\cdot$\enspace\CFuse{sec:explore}{Numerical context}}
\CFprogram{15}{explore/raster.py}{Exploration}{Sample the fixed-profile signs on a finite grid with NumPy. No claim is made between points.}{\texttt{python3 raster.py}\par Record\enspace \texttt{explore/raster.csv}\enspace $\cdot$\enspace\CFuse{sec:explore}{Numerical context}}
\CFprogram{16}{explore/crosscheck.py}{Independent check}{Compare numerical derivative evaluations at sample points with NumPy. This is a check on the grid implementation.}{\texttt{python3 crosscheck.py}\par Record\enspace \texttt{explore/crosscheck.log}\enspace $\cdot$\enspace\CFuse{sec:explore}{See the calculation}}
\CFprogram{17}{explore/curves.py}{Illustration}{Convert computed numerical boundaries into plotting coordinates.}{\texttt{python3 curves.py}\par Record\enspace \texttt{explore/curves.tex}\enspace $\cdot$\enspace\CFuse{sec:explore}{Figure context}}
\CFprogram{18}{explore/draw.py}{Illustration}{Render the numerical map with TikZ, pdfLaTeX and pypdf. The proved atlas uses the shared manuscript frame.}{\texttt{python3 draw.py}\par Record\enspace \texttt{numerical.pdf}\enspace $\cdot$\enspace\CFuse{fig:conj}{Figure context}}
\CFprogram{19}{plates/plates.py}{Illustration}{Generate eight drawings from the formulas and triangles.json with NumPy, TikZ and pdfLaTeX. The drawings have no role in the sign tests.}{\texttt{python3 plates.py}\par Record\enspace \texttt{figures/}\enspace $\cdot$\enspace\CFuse{sec:rational}{Figure context}}
\CFprogram{20}{pairs.py}{Part of the proof}{Expand the two critical-plane invariants for each curvature direction in integer arithmetic. Check all coefficients and the two edges.}{\texttt{python3 pairs.py -{}-csv out.csv}\par Record\enspace \texttt{pairs.log, pairs.csv}\enspace $\cdot$\enspace\CFuse{app:pairs}{See the calculation}}
\endgroup